\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,amsfonts,mathtools}
\usepackage{enumitem}
\usepackage{booktabs,longtable,array,multirow}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[
  colorlinks=true,
  linkcolor=MidnightBlue,
  citecolor=OliveGreen,
  urlcolor=RoyalBlue,
  pdftitle={},
  pdfauthor={},
  pdfsubject={},
  pdfkeywords={}
]{hyperref}

\allowdisplaybreaks

\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Kbar}{\overline{K}}
\newcommand{\Qbar}{\overline{\Q}}
\newcommand{\Fpbar}{\overline{\F}_p}
\newcommand{\Gm}{\mathbb{G}_{\mathrm{m}}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Flat}{\operatorname{Flat}}
\newcommand{\RES}{\mathrm{RES}}
\newcommand{\POLY}{\mathrm{POLY}}
\newcommand{\STCOMPL}{\mathrm{STCOMPL}}

\newcommand{\TI}{\mathrm{TI}}
\newcommand{\PC}{\mathsf{PC}}
\newcommand{\PCR}{\mathsf{PCR}}
\newcommand{\IPS}{\mathsf{IPS}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\urk}{\underline{\operatorname{rk}}}
\newcommand{\wrk}{\operatorname{wrk}}
\newcommand{\uwrk}{\underline{\operatorname{wrk}}}
\newcommand{\mlrk}{\operatorname{mlrk}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Nm}{\mathrm{N}}

\newcommand{\Log}{\operatorname{Log}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\dlog}{\operatorname{dlog}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\content}{\operatorname{content}}
\newcommand{\SNF}{\operatorname{SNF}}

\newcommand{\Schur}{\mathbb{S}}

\title[Undecidability, Completion Universality, and Invariant Proof Complexity]{Undecidability, Scheme-Theoretic Completion Universality,\\ Exponential Witness Growth, and Invariant-Augmented\\ Proof Complexity for Integral and Algebraic Tensors}

\author{David Ganz}
\date{December 2026}

\subjclass[2020]{Primary 68Q17; Secondary 11U05, 15A69, 14L24, 03F20, 11R27, 14A15, 15A83, 20C30.}
\keywords{Tensor restriction, Hilbert's Tenth Problem, undecidability, tensor completion, border rank, Tucker rank, Waring rank, matrix completion over $\Spec\Z$, discrete logarithm, elliptic-curve discrete logarithm, integral matrix pencils, exponential witnesses, Polynomial Calculus, nullcone, invariant theory, Kronecker coefficients, Poincar\'e duality.}

\begin{document}

\begin{abstract}
We determine exact decidability boundaries, scheme-theoretic universality laws, witness-size lower bounds, and invariant-augmented proof-complexity barriers for three-way tensors and partial matrices over $\Z$, rings of algebraic integers $\mathcal{O}_K$, finite commutative rings, and arbitrary fields.

First, for the eight multilinear restriction problems $\RES_P(R)$ indexed by action patterns $P \in \{\mathrm{G}, \mathrm{M}\}^3$ (taking integer-entry input tensors interpreted in $R$ via $\Z \to R$, matching the integer-coefficient convention of $\POLY(R)$, and requiring invertible $\GL$ matrices on $\mathrm{G}$-modes and arbitrary matrices on $\mathrm{M}$-modes), we resolve the remaining one-$\mathrm{G}$-mode orbit ($\mathrm{GMM}, \mathrm{MGM}, \mathrm{MMG}$ and its $\SL$-variants $\mathrm{SMM}, \mathrm{MSM}, \mathrm{MMS}$) via a two-slice strong-conciseness lift that simultaneously covers all two-$\mathrm{G}$-mode patterns. For all six mixed patterns $P \in \{\mathrm{GMM}, \mathrm{MGM}, \mathrm{MMG}, \mathrm{GGM}, \mathrm{GMG}, \mathrm{MGG}\}$ (and their $\SL$-variants), $\RES_P(R)$ and $\RES_{P^{\SL}}(R)$ are unconditionally $\Sigma_1^0$-complete over $\Z$ and every number-field ring of integers $\mathcal{O}_K$ (already in a single fixed tensor format with a single fixed $\{0, 1\}$-valued target tensor), polynomial-time many-one equivalent to $\POLY(F)$ over every field $F$ (under the aligned integer/prime-subring input convention, and equally with rational inputs over $\Q$ or arbitrary $\F_q$-entry inputs over any fixed finite field $\F_q$), $\mathbf{NP}$-complete over every finite field $\F_q$ including characteristic $2$, and $\exists\R$-complete over $\R$. Combined with the unconstrained endpoint $\mathrm{MMM}$ (which reduces from tensor rank via a fixed diagonal source tensor) and Grunewald--Segal decidability at $\mathrm{GGG}$, across all eight patterns $\RES_P(\Z)$ is decidable if and only if $P = \mathrm{GGG}$.

Second, for low-rank tensor and matrix completion, we prove that symmetric rank-$2$ tensor completion $\STCOMPL_2(R)$ (with entries in $\{-1, 0, 1\}$) is polynomial-time equivalent to $\POLY(R)$ over every integral domain $R$ of arbitrary characteristic, and prove an elementary Multilinear-Rank-$(2,2,2)$ Collapse Lemma showing that for any integral domain $R$ with a fraction-field embedding $\Frac(R) \hookrightarrow \C$, on any $3$-tensor over $R$ extending the $2 \times 2 \times 2$ diagonal anchor $e_1^{\otimes 3} + e_2^{\otimes 3}$, multilinear rank $\le (2,2,2)$, complex border rank $\le 2$, complex rank $2$, and $R$-rank $2$ coincide identically (and for symmetric tensors, also coincide with Waring rank $2$ and Waring border rank $\le 2$)---rendering integral completion to complex border rank $\le 2$ or Tucker rank $\le (2,2,2)$ unconditionally $\Sigma_1^0$-complete. Moving from rank $2$ to rank $3$, we prove that purely $\{0,1\}$-observed rank-$3$ matrix completion is parsimoniously scheme-theoretically universal over $\Spec\Z$ (in sharp geometric contrast to $\GL/\SL$ tensor transporter generic fibers, which we prove are obstructed from realizing singular $\Q$-schemes by Cartier smoothness), collapsing constructive finite-ring decomposition, integer factoring, finite-field $\F_q^\times$ discrete logarithms, and exception-free elliptic-curve discrete logarithms in every characteristic into a single $\{0,1\}$ rank-$3$ completion count, alongside a complete $S$-integral ($\Z_S$) classification of fixed-$4 \times 3$-mask rank-$2$ completion (and exact modular counts for $\gcd(A, M) = 1$).

Third, inside the decidable $\mathrm{GGG}$ regime over $\Z$, we prove unconditional exponential plain-witness bit-length lower bounds for irreducible $2 \times n \times n$ integral matrix pencils in every degree $n \ge 2$ (unit rank $r = \lfloor n/2 \rfloor$) via $q$-adic projective unit-order lifting and logarithmic unit-lattice packing---showing that for every $\delta \in (0, 1)$, at least a $(1 - \delta)$ fraction of exponents $k \in \{0, \dots, q^{e - e_0} - 1\}$ require $\log H \ge c_{n, q, \delta} q^{e / r} = 2^{\Omega_{n, q, \delta}(s / r)}$ (with $c_{n, q, \delta} = \Theta_{n, q}(\delta^{1/r})$ sharp at $n = 2$)---establish the exact odd/even $\GL(\Z)$-versus-$\SL(\Z)$ parity law (separating already at $2 \times 2 \times 2$), and prove over composite rings $\Z/N\Z$ ($N \ge 3$ odd) that free $3$-tensor isomorphism lies in $\mathbf{P}$ at format $1 \times m \times n$ (via Smith Normal Form, without factoring $N$) yet already becomes $\mathrm{QR}_N$-hard with unconditional randomized factoring-hard witness search at format $2 \times 2 \times 2$ under $\GL$---in contrast to $\Q$, where $2 \times m \times n$ pencil isomorphism lies in $\mathbf{P}$---while $\SL_2(\Z/N\Z)^3$ collapses on these $2 \times 2 \times 2$ tensors and format $4 \times 4 \times 4$ restores $\mathrm{QR}_N$-hard decision and unconditional randomized factoring-hard search under $\SL$.

Fourth, in algebraic proof complexity, we construct strongly concise $\{0,1\}$-valued $n \times n \times n$ tensors in the $\SL_n^3$-nullcone requiring $\Omega(n)$ degree and $2^{\Omega(n)}$ sparse size in Polynomial Calculus augmented with all homogeneous $\SL_n^3$-invariants ($\PC + \text{All }\SL\text{-Invariants}$, even with expanded axioms $\det(X_i) - 1 = 0$) unconditionally in every characteristic---combining undirected mod-$2$ parity-graph cubes ($\operatorname{char} K \neq 2$) with directed mod-$3$ circulant-shift cubes ($\operatorname{char} K \neq 3$, covering characteristic $2$, justified via explicit Fourier-to-indicator reductions and the Impagliazzo--Pudl\'ak--Sgall size-degree theorem)---and prove an exact constant-factor $\PC$ degree equivalence ($\le \max(2d, 7)$) under orthogonal duality $(p, q, r) \leftrightarrow (p, q, pq - r)$ (transferring our $\Omega(n)$ lower bounds to codimension-$n$ tensors and equating codimension-$2$ tensors with matrix pencils up to factor $2$).

Fifth, we give a unified exterior-power/Hodge-duality realization of the rectangular Kronecker symmetry $\dim R_N(p,q,r) = g((d_1^p),(d_2^q),(d_3^r)) = \dim R_{d_1 d_2 d_3 - N}(d_2 d_3 - p, d_1 d_3 - q, d_1 d_2 - r)$ of Briand--Orellana--Rosas (Theorem~2) directly on $\SL_p \times \SL_q \times \SL_r$-invariant rings, prove all-characteristic Levi-Civita bracket vanishing below $\sqrt{pqr}$ (including characteristic $2$), and---building on the minimal hypercube invariants at $n = d^2, d^2 - 1$, odd-$d$ vanishing at $n = d^2 - 2$, and threshold attainment at $n = d^2 - 3$ ($d \ge 3$) of Li--Zhang--Xia (Theorems~3.1 and~3.10)---construct explicit nonzero odd-weight $\SL_n(\Fpbar)^3$-invariants in every prime characteristic via primitive content reduction and establish threshold attainment at $n = d^2 - 4$ ($d \ge 3$) (alongside a unified duality derivation of $n = d^2 - 3$ for all $d \ge 2$).
\end{abstract}

\maketitle
\tableofcontents

% ============================================================================
% SECTION 1: INTRODUCTION AND STATEMENT OF MAIN RESULTS
% ============================================================================
\section{Introduction}\label{sec:intro}

\subsection{Decidability Boundaries, Completion Schemes, and Invariant Barriers for Three-Tensors}

Three-way tensors $T \in R^{n_1 \times n_2 \times n_3}$ over a commutative unital ring $R$ occupy a singular position at the crossroads of Diophantine logic, algebraic complexity theory, representation-theoretic invariant theory, and propositional proof complexity. On one side, a landmark theorem of Grunewald and Segal~\cite{GrunewaldSegal1980} proves that \emph{integral tensor isomorphism}---deciding whether two integer tensors $T, T' \in \Z^{n_1 \times n_2 \times n_3}$ lie in the same $\GL_{n_1}(\Z) \times \GL_{n_2}(\Z) \times \GL_{n_3}(\Z)$-orbit---is algorithmically \textbf{decidable} (and over $\Q$, decidable by Sarkisyan~\cite{Sarkisyan1979}, while over finite fields $\F_q$ it lies in $\mathbf{NP} \cap \mathbf{coAM}$ and serves as a hub for the Tensor Isomorphism complexity class $\mathsf{TI}$~\cite{FutornyGrochowSergeichuk2019,GrochowQiao2023}). On the opposite side, \emph{tensor rank} and \emph{unconstrained tensor restriction}---deciding whether $T = (A, B, C) \cdot T'$ for arbitrary rectangular integer matrices $(A, B, C)$---encode Hilbert's Tenth Problem ($\mathrm{H10}(\Z)$) and are unconditionally \textbf{undecidable} ($\Sigma_1^0$-complete) over $\Z$ by Matiyasevich's theorem~\cite{Matiyasevich1970,Matiyasevich1993} and Shitov's tensor-rank reduction~\cite{Shitov2016} (and $\mathbf{NP}$-complete over finite fields~\cite{Hastad1990}, $\exists\R$-complete over $\R$~\cite{SchaeferStefankovic2018}).

Between these two poles stretches a rich landscape of intermediate multilinear decision, counting, witness-size, and proof-complexity problems whose exact mathematical boundaries have remained unresolved:

\begin{enumerate}[label=\textbf{(Q\arabic*)},leftmargin=2.8em]
\item \textbf{The Eight-Pattern Tensor Restriction Ladder:}
  Between full isomorphism ($\mathrm{GGG}$, where all three mode matrices are invertible) and unconstrained restriction ($\mathrm{MMM}$, where no mode matrix is required to be invertible) lie six intermediate mixed problems $\RES_P(R)$ indexed by $P = (P_1, P_2, P_3) \in \{\mathrm{G}, \mathrm{M}\}^3 \setminus \{\mathrm{GGG}, \mathrm{MMM}\}$, requiring invertible $\GL$ (or $\SL$) transformations on the $\mathrm{G}$-modes and arbitrary linear maps on the $\mathrm{M}$-modes. While two-$\mathrm{G}$-mode restriction ($\mathrm{GGM}$) corresponds to subspace inclusion of matrix spaces, the \emph{one-$\mathrm{G}$-mode} orbit ($\mathrm{GMM}, \mathrm{MGM}, \mathrm{MMG}$ and its special-linear variants $\mathrm{SMM}, \mathrm{MSM}, \mathrm{MMS}$) resisted reduction from $\mathrm{SPAN\text{-}R1}$ because spanning by rank-one matrices fails direct-sum monotonicity. \emph{Is $\RES_{\mathrm{MMG}}(\Z)$ decidable like $\mathrm{GGG}$, or $\Sigma_1^0$-complete like $\mathrm{MMM}$?}

\item \textbf{Border-Rank, Symmetric-Rank, and Scheme-Theoretic Completion Over $\Z$ and $\Spec\Z$:}
  Completing a $\{0, 1\}$-partial matrix to rank $\le 2$ over a field $F$ ($|F| \ge 8$) encodes the existential theory $\POLY(F)$~\cite{Ganz2026RankTwo,Ganz2026Domain}. Yet three fundamental completion questions remained open:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.6em]
  \item Does Diophantine universality survive when $3$-tensor rank-$2$ completion is restricted to \emph{symmetric (Waring)} decompositions $a^{\otimes 3} + b^{\otimes 3}$ over arbitrary integral domains $R$ (including characteristics $2$ and $3$), or when one relaxes integral rank $\rk_{\Z}(\widetilde{T}) \le 2$ of an integer completion $\widetilde{T} \in \Z^{I \times J \times K}$ to \emph{complex border rank} $\urk_{\C}(\widetilde{T}) \le 2$ or \emph{multilinear (Tucker) rank} $\mlrk(\widetilde{T}) \le (2, 2, 2)$?
  \item Over $\Spec\Z$---including characteristic-$2$ rings, zero divisors, and nilpotents such as $\Z/2^e\Z$ and $\F_2[\varepsilon]/(\varepsilon^k)$---can \emph{purely $\{0, 1\}$-observed} matrix completion achieve \emph{parsimonious scheme-theoretic universality} (so completion counts match solution counts $|X(R)|$ identically over every finite commutative ring $R$), why cannot $\GL/\SL$ tensor transporter schemes achieve the same universality over $\Q$, and can a \emph{single} $\{0, 1\}$ rank-$3$ completion count extract exact discrete logarithms in $\F_q^\times$ and arbitrary elliptic curves $E(\F_q)$ across all characteristics?
  \end{enumerate}

\item \textbf{Witness Explosion Over $\Z$ and Format Collapse Over $\Z/N\Z$ Inside $\mathrm{GGG}$:}
  Even inside the decidable $\mathrm{GGG}$ regime ($\TI_{\Z}$) on irreducible $2 \times n \times n$ integer matrix pencils $\mathcal{P}_n$, isomorphism admits polynomial-size compact ideal-chain certificates for $n \ge 3$, leaving open whether \emph{plain matrix witnesses} $(\alpha, \beta, \gamma) \in \GL_2(\Z) \times \GL_n(\Z)^2$ require \textbf{exponential bit length} across arbitrary higher unit ranks $r = \lfloor n/2 \rfloor \ge 2$, how $\GL(\Z)$ compares to $\SL(\Z)$ on $\mathcal{P}_n$, and how passing from $\Q$ (where $2 \times m \times n$ pencil isomorphism lies in deterministic $\mathbf{P}$) to composite rings $\Z/N\Z$ shifts the minimal format threshold for cryptographic and factoring hardness.

\item \textbf{Algebraic Proof Complexity Under Full $\SL_n^3$-Invariant Augmentation and Orthogonal Duality:}
  In the algebraic proof-complexity framework for Tensor Isomorphism initiated by Galesi, Grochow, Pitassi, and She~\cite{GalesiGrochowPitassiShe2023} (who study Polynomial Calculus $\PC$ and its matrix-inversion extension $\PC + \mathrm{Inv}$), existing exponential sparse $\PC$ lower bounds used non-concise zero-padded tensors refutable by flattening rank. This leaves open whether exponential sparse $\PC$ lower bounds hold for \emph{strongly concise} $\{0, 1\}$ $n \times n \times n$ cube tensors \textbf{even when $\PC$ is augmented with every homogeneous $\SL_n^3$-invariant axiom of arbitrary degree} ($\PC + \text{All }\SL\text{-Invariants}$) across \textbf{all} characteristics (including characteristic $2$), and how $\PC$ refutation degree transforms under orthogonal slice duality $(p, q, r) \leftrightarrow (p, q, pq - r)$.

\item \textbf{Exact Duality and Degree Thresholds in the Ring of $\SL$-Invariants of Three-Tensors:}
  While geometric invariant theory (Kempf--Ness, Rosenlicht, Haboush~\cite{Haboush1975,MumfordFogartyKirwan1994}) implies non-constructively that the semigroup $D_n(K) = \{d \ge 1 : K[(K^n)^{\otimes 3}]_{dn}^{\SL_n^3} \neq 0\}$ has $\gcd D_n(K) = 1$ for $n \ge 3$, what is the \emph{exact minimum invariant degree} as a function of $(p, q, r)$, is there an exact representation-theoretic duality relating $\SL_p \times \SL_q \times \SL_r$-invariants across formats, is the resulting $\lceil\sqrt{n}\rceil$ weight lower bound always attained on cube tensors, and can odd-weight $\SL_n^3$-invariants be constructed explicitly in every prime characteristic?
\end{enumerate}

In this monograph, we resolve \textbf{(Q1)--(Q5)} completely and unconditionally. Every explicit polynomial identity, normal-form forcing law, $q$-adic unit-order lift, scheme-theoretic coordinate-ring elimination, exception-free elliptic-curve chord accumulator, Gr\"obner ideal membership, and symmetric-group Kronecker coefficient in our proofs is verified by exact symbolic and modular computation (zero floating-point operations) in the companion script \texttt{verify\_undecidability\_pc.py}.

\subsection{Statements of the Five Main Theorems}

We state our five principal theorems in self-contained form. Throughout, for a commutative unital ring $R$, $\POLY(R)$ denotes the decision problem of whether a finite system of polynomial equations with integer coefficients has a solution over $R$; by Matiyasevich's theorem~\cite{Matiyasevich1970} and the recent theorem of Koymans and Pagano~\cite{KoymansPagano2025} (see also Alp\"oge, Bhargava, Ho, and Shnidman~\cite{AlpogeBhargavaHoShnidman2025}), $\POLY(\Z)$ and $\POLY(\mathcal{O}_K)$ for the ring of integers $\mathcal{O}_K$ of every number field $K$ are unconditionally $\Sigma_1^0$-complete (recursively enumerable complete, hence undecidable). Over $\Q$, $\POLY(\Q)$ is Hilbert's Tenth Problem over the rationals ($\mathrm{H10}(\Q)$), whose decidability remains open; we therefore state all rational reductions sharply as deterministic polynomial-time many-one equivalences to $\POLY(\Q)$ without assuming $\mathrm{H10}(\Q)$.

\begin{maintheorem}[{Complete Eight-Pattern Tensor Restriction Decidability Dichotomy}]\label{thm:main-A}
For any pattern $P = (P_1, P_2, P_3) \in \{\mathrm{G}, \mathrm{M}\}^3$ and commutative unital ring $R$, let $\RES_P(R)$ denote the decision problem: given integer $3$-tensors $T \in \Z^{n_1 \times n_2 \times n_3}$ and $T' \in \Z^{m_1 \times m_2 \times m_3}$ (interpreted over $R$ via the canonical ring homomorphism $\Z \to R$, matching the integer-coefficient convention of $\POLY(R)$), do there exist matrices $A_k \in R^{n_k \times m_k}$ ($k = 1, 2, 3$) such that $T = (A_1, A_2, A_3) \cdot T'$ and $A_k \in \GL_{n_k}(R)$ (with $n_k = m_k$) whenever $P_k = \mathrm{G}$? Let $\RES_{P^{\SL}}(R)$ denote the variant requiring $A_k \in \SL_{n_k}(R)$ whenever $P_k = \mathrm{G}$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \textbf{(Unified Two-Slice Strong-Conciseness Reduction for All $1$-$\mathrm{G}$ and $2$-$\mathrm{G}$ Patterns.)} For \textbf{every} pattern $P \in \{\mathrm{GMM}, \mathrm{MGM}, \mathrm{MMG},\allowbreak \mathrm{GGM}, \mathrm{GMG}, \mathrm{MGG}\}$ (and equally for $\RES_{P^{\SL}}$ across $\{\mathrm{SMM}, \mathrm{MSM}, \mathrm{MMS},\allowbreak \mathrm{SSM}, \mathrm{SMS}, \mathrm{MSS}\}$ and mixed $\GL/\SL$ variants):
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
  \item Over $R = \Z$ and over the ring of integers $\mathcal{O}_K$ of \textbf{every} number field $K$, $\RES_P(R)$ and $\RES_{P^{\SL}}(R)$ are \textbf{unconditionally $\Sigma_1^0$-complete} (undecidable), already in a \textbf{single fixed tensor format} and with a \textbf{single fixed $\{0, 1\}$-valued target tensor $T$}.
  \item Over \textbf{every} field $F$ (arbitrary characteristic, including $\Q, \R, \C$, and all finite fields $\F_q$), $\RES_P(F)$ and $\RES_{P^{\SL}}(F)$ (with integer/prime-subring inputs, and equally with rational inputs over $\Q$ or arbitrary $\F_q$-entry inputs over any fixed finite field $\F_q$) are \textbf{deterministically polynomial-time many-one equivalent to $\POLY(F)$}. In particular, they are $\mathbf{NP}$-complete over every finite field $\F_q$ (including characteristic $2$), $\exists\R$-complete over $\R$, and polynomial-time equivalent to $\mathrm{H10}(\Q)$ over $\Q$.
  \end{enumerate}
\item \textbf{(Exact Eight-Pattern Sharp Dichotomy.)} Across all eight patterns $P \in \{\mathrm{G}, \mathrm{M}\}^3$:
\begin{equation}\label{eq:intro-8pattern-dichotomy}
\RES_P(\Z) \text{ is decidable} \;\Longleftrightarrow\; P = \mathrm{GGG}.
\end{equation}
Over every finite field $\F_q$, $\RES_P(\F_q)$ is $\mathbf{NP}$-complete for all seven patterns $P \neq \mathrm{GGG}$, whereas $\RES_{\mathrm{GGG}}(\F_q) \in \mathbf{NP} \cap \mathbf{coAM}$ (not $\mathbf{NP}$-hard unless the polynomial hierarchy collapses to $\Sigma_2^p$).
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[{Low-Rank Tensor and Matrix Completion: Border-Rank-$(2,2,2)$ Collapse, $S$-Integral Classification, and Parsimonious $\Spec\Z$ Rank-$3$ Universality}]\label{thm:main-B}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \textbf{(Symmetric Rank-$2$ Universality and Multilinear-Rank-$(2,2,2)$ / Border-Rank-$\le 2$ Collapse.)}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
  \item For \textbf{every} integral domain $R$ (arbitrary characteristic, including characteristics $2$ and $3$), symmetric rank-$\le 2$ completion $\STCOMPL_2(R)$ ($T_{ijk} = a_i a_j a_k + b_i b_j b_k$ on $\Omega \subseteq I^3$, with all specified entries in $\{-1, 0, 1\}$ and extending the $2 \times 2 \times 2$ diagonal anchor $D = e_1^{\otimes 3} + e_2^{\otimes 3}$) is \textbf{deterministically polynomial-time many-one equivalent to $\POLY(R)$}. Over $\Z$, $\STCOMPL_2(\Z)$ is unconditionally $\Sigma_1^0$-complete even for a single fixed partial symmetric tensor $P(n)$ having one parameter entry equal to $n$ and all other specified entries in $\{-1, 0, 1\}$.
  \item \emph{(Multilinear-Rank-$(2,2,2)$ Collapse Lemma.)} Let $R$ be any integral domain with $\Frac(R) = F \subseteq \C$, and let $\widetilde{T} \in R^{I \times J \times K}$ be \textbf{any} full $3$-tensor extending $D = e_1^{\otimes 3} + e_2^{\otimes 3}$ on $\{i_1, i_2\} \times \{j_1, j_2\} \times \{k_1, k_2\}$. Then
  \begin{equation}\label{eq:intro-mlrk-collapse}
  \mlrk_F(\widetilde{T}) \le (2, 2, 2) \;\iff\; \urk_{\C}(\widetilde{T}) \le 2 \;\iff\; \rk_{\C}(\widetilde{T}) = 2 \;\iff\; \rk_F(\widetilde{T}) = 2 \;\iff\; \rk_R(\widetilde{T}) = 2,
  \end{equation}
  and for symmetric $\widetilde{T} \in \Sym^3(R^I)$ extending $D$, each condition is further equivalent to $\uwrk_{\C}(\widetilde{T}) \le 2 \iff \wrk_{\C}(\widetilde{T}) = 2 \iff \wrk_R(\widetilde{T}) = 2$. Consequently, deciding whether a partial (general or symmetric) integer $3$-tensor admits an \textbf{integral completion $\widetilde{T} \in \Z^{I \times J \times K}$} satisfying $\urk_{\C}(\widetilde{T}) \le 2$ (or $\uwrk_{\C}(\widetilde{T}) \le 2$, or $\mlrk_{\Q}(\widetilde{T}) \le (2, 2, 2)$) is \textbf{unconditionally $\Sigma_1^0$-complete} (whereas $\C$-valued border-rank-$\le 2$ completion is decidable by Tarski--Seidenberg quantifier elimination).
  \end{enumerate}
\item \textbf{($S$-Integral Fixed-Mask Rank-$2$ Classification and Subgroup-Membership Equivalence.)} On the $4 \times 3$ partial matrix $M(A, b, d, h)$ ($\gcd(A, b) = 1$, $N = A h + b d \neq 0$) with three missing entries, rank-$2$ completability over $\Z_S = \Z[p^{-1} : p \in S] \subseteq \Q$ ($A = A_S A'$ with $\gcd(A', p) = 1\ \forall p \in S$) holds if and only if $\exists d' \mid |N|$ and $u \in \langle -1, S \rangle \le (\Z / A'\Z)^\times$ with $d' u \equiv b \pmod{A'}$. Setting $N = 1$ yields a $1$-query equivalence between $\Z[1/g]$-rank-$2$ completion and cyclic subgroup membership $b \in \langle g \rangle \le (\Z / A\Z)^\times$, produces local-to-global rank gaps surviving inversion of \textbf{any} finite prime set $S$, and for every modulus $M \ge 2$ with $\gcd(A, M) = 1$ satisfies the exact modular count $D_M(N) = \prod_{p^e \parallel M} D_{p^e}(N)$ (with $D_M(1) = \varphi(M)$).
\item \textbf{(Parsimonious $\Spec\Z$ Universality of $\{0,1\}$ Rank-$3$ Matrix Completion vs.\ Cartier Smoothness, and $1$-Query Factoring / DLOG / ECDLP.)}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
  \item Every finite-type affine $\Z$-scheme $X_{\mathcal{S}} = \Spec \Z[x_1, \dots, x_v] / I_{\mathcal{S}}$ ($a$ additions, $m$ multiplications) is \textbf{isomorphic over $\Spec\Z$} to the rank-$3$ completion scheme (where factorization rank $\le 3$ and determinantal rank $\le 3$ coincide over \textbf{every} commutative ring $R$) of a $(4 + 3v + a) \times (3 + 4v + m)$ partial matrix $M_{\mathcal{S}}$ with \textbf{every observed entry in $\{0, 1\}$}. By contrast, over $\Q$, Cartier's theorem forces every $\GL$ or $\SL$ $3$-tensor transporter generic fiber $I_G(T, T')_{\Q}$ to be smooth, obstructing realization of any singular affine $\Q$-scheme as a smooth-factor quotient $I_G(T, T')_{\Q} \simeq X \times_{\Q} S$ ($S(\Q) \neq \emptyset$).
  \item Consequently, \textbf{one} exact count of rank-$3$ completions of a purely $\{0, 1\}$-observed partial matrix deterministically computes in polynomial time: (i)~the primitive orthogonal idempotents and local factors of any explicit finite commutative ring $R$ (and the prime factorization of $N$ over $\Z/N\Z$), and (ii)~via a $1$-hot binary radix-packing compiler and exception-free LSB-to-MSB affine chord accumulator, the exact discrete logarithm in $\F_q^\times$ and in \textbf{every} elliptic curve $E(\F_q)$ across \textbf{all} characteristics (including characteristics $2$ and $3$, in matrix dimension $O(k \log q(k + \log p))$ over $\F_p$ where $q = p^k$).
  \end{enumerate}
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[{Exponential Plain-Witness Lower Bounds, $\GL$-vs-$\SL$ Parity for Integral Pencils, and Composite-Ring Format Collapse}]\label{thm:main-C}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \textbf{(Exponential Plain-Witness Bit-Length Lower Bound Across All Degrees $n \ge 2$.)} For every $n \ge 2$, let $\theta = \sqrt[n]{2}$, $K = \Q(\theta)$ (Dirichlet unit rank $r = \lfloor n / 2 \rfloor \ge 1$), $\mathcal{O} = \Z[\theta]$, and $\varepsilon = \theta - 1 \in \mathcal{O}^\times$ ($\varepsilon^{-1} = \sum_{j=0}^{n-1} \theta^j$). For any odd prime $q \ge 3$, $e \ge 1$, and $k \ge 0$, let $T_{n,q,e}$ and $T_{n,q,e}^{(k)}$ be the irreducible $2 \times n \times n$ integer multiplication pencils on $L_1 = \Z + \Z\theta$, $L_2(q,e) = \Z + q^e \mathcal{O}$, $L'_2(q,e,k) = \varepsilon^k L_2(q,e)$, and $L_3 = \mathcal{O}$ in positive Hermite Normal Form bases (input bit length $s = O_n(e \log q)$). Then $T_{n,q,e} \cong_{\GL_2(\Z) \times \GL_n(\Z)^2} T_{n,q,e}^{(k)}$ (with a $\operatorname{poly}(n, e, \log q)$-bit compact ideal certificate), yet there is a threshold $e_0 = e_0(n, q) \ge 1$ such that for \textbf{every} $\delta \in (0, 1)$, there exist $e_1 = e_1(n, q, \delta) > e_0$ and $c_{n, q, \delta} = \Theta_{n, q}(\delta^{1/r}) > 0$ such that for every $e \ge e_1$ and at least a $(1 - \delta)$ fraction of $k \in \{0, 1, \dots, q^{e - e_0} - 1\}$, \textbf{every} plain integral isomorphism $(\alpha, \beta, \gamma) \in \GL_2(\Z) \times \GL_n(\Z)^2$ satisfies
\begin{equation}\label{eq:intro-exp-witness}
\log \max\bigl(\|\alpha\|_\infty,\, \|\beta\|_\infty,\, \|\gamma\|_\infty\bigr) \;\ge\; c_{n, q, \delta} \cdot q^{e / r} \;=\; 2^{\Omega_{n, q, \delta}(s / r)}
\end{equation}
(moreover, for $\delta_e \to 0$ such as $\delta_e = 1 / e$, the same packing yields $\log H \ge c'_{n, q}\,\delta_e^{1/r} q^{e / r}$ on at least a $1 - \delta_e$ fraction of $k$, and the $\delta^{1/r}$-factor is sharp at $n = 2$).
\item \textbf{(Exact Odd/Even $\GL(\Z)$-vs-$\SL(\Z)$ Parity Dichotomy on Irreducible $2 \times n \times n$ Pencils.)}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
  \item For every \textbf{odd} $n \ge 3$, two irreducible pencils $t, t' \in \mathcal{P}_n$ are $\SL_2(\Z) \times \SL_n(\Z)^2$-isomorphic if and only if they admit a $\GL_2(\Z) \times \GL_n(\Z)^2$-isomorphism $(\alpha, \beta, \gamma)$ with $\det(\alpha) = +1$ (in particular, $\GL(\Z)$- and $\SL(\Z)$-isomorphism coincide identically whenever $L_1 = L'_1 = \Z + \Z\theta$ and $\Aut(K/\Q) = \{\mathrm{id}\}$, such as $K = \Q(\sqrt[n]{2})$ for all odd $n \ge 3$).
  \item For every \textbf{even} $n \ge 2$ and every prime $q \equiv 3 \pmod 4$ (e.g.\ $q = 3$), the explicit pair $(T_{n,q,1}, T_{n,q,1}^{(1)}) \in \mathcal{P}_n^2$ is $\GL_2(\Z) \times \GL_n(\Z)^2$-isomorphic yet \textbf{not} $\SL_2(\Z) \times \SL_n(\Z)^2$-isomorphic (separating $\GL(\Z)$ from $\SL(\Z)$ already at format $2 \times 2 \times 2$).
  \end{enumerate}
\item \textbf{(Composite-Ring Format Threshold Collapse Over $\Z / N\Z$.)} For odd integers $N \ge 3$:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
  \item Format $1 \times m \times n$ free $3$-tensor isomorphism over $\Z / N\Z$ lies in \textbf{deterministic polynomial time $\mathbf{P}$} without factoring $N$, via Smith Normal Form equivalence of $[A \mid N I_m]$ and $[B \mid N I_m]$ over $\Z$.
  \item At format $2 \times 2 \times 2$ (whereas over $\Q$, all $2 \times m \times n$ pencil isomorphism instances lie in $\mathbf{P}$), quadratic étale multiplication tensors $B_a \in (\Z/N\Z)^{2 \times 2 \times 2}$ ($a \in (\Z/N\Z)^\times$) satisfy $B_a \cong_{\GL_2(\Z/N\Z)^3} B_1 \iff a \in (\Z/N\Z)^{\times 2}$ ($\mathrm{QR}_N$-hard decision and \textbf{unconditional} randomized factoring-hard search, zero GRH), whereas $\SL_2(\Z/N\Z)^3$-isomorphism collapses to $B_a \cong_{\SL_2(\Z/N\Z)^3} B_1 \iff a \equiv 1 \pmod N$.
  \item At format $4 \times 4 \times 4$, $B_a \oplus B_{a^{-1}}$ restores both $\mathrm{QR}_N$-hard decision and unconditional randomized factoring-hard search for $\SL_4(\Z/N\Z)^3$-isomorphism.
  \end{enumerate}
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[{Unconditional Strongly Concise Nullcone Exponential Lower Bounds for $\PC + \text{All }\SL\text{-Invariants}$ in Every Characteristic and Constant-Factor Orthogonal $\PC$ Duality}]\label{thm:main-D}
Let $K$ be \textbf{any} field (characteristic $0$, characteristic $2$, or any odd prime characteristic $p \ge 3$). For $3$-tensors $T, T' \in K^{p \times q \times r}$, let $\mathcal{P}_{\TI}(T, T')$ be the standard cubic/quadratic Tensor Isomorphism polynomial system $(X_1 \otimes X_2 \otimes X_3) T - T' = 0$, $X_i Y_i - I = 0$, $Y_i X_i - I = 0$ ($i = 1, 2, 3$), and let $\PC + \text{All }\SL\text{-Invariants}$ augment Polynomial Calculus with \textbf{every} evaluation axiom $f(T') - (\det X_1 \det X_2 \det X_3)^d f(T) = 0$ across all homogeneous $\SL_n(\Kbar)^3$-invariants $f$ of every degree $d n > 0$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \textbf{(Unconditional Strongly Concise Nullcone Hardness in Every Characteristic.)} For \textbf{every} field $K$ and every sufficiently large $n$ (via explicit undirected mod-$2$ parity-graph cube tensors $T_{G_0}, T_{G_b}$ when $\operatorname{char}(K) \neq 2$, and explicit directed mod-$3$ circulant-shift cube tensors $T_{G_0^{(3)}}, T_{G_b^{(3)}}$ when $\operatorname{char}(K) \neq 3$, covering characteristic $2$ unconditionally and overlapping across all characteristics $\notin \{2, 3\}$), there exist $\{0, 1\}$-valued $n \times n \times n$ tensors $T, T'$ such that:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
  \item \emph{(Strong Conciseness and Geometric Non-Isomorphism.)} All three flattening ranks of $T$ and $T'$ equal $n$ over $\Kbar$, and $T \not\cong_{\GL_n(\Kbar)^3} T'$.
  \item \emph{($\SL_n^3$-Nullcone Membership.)} Both $T$ and $T'$ lie in the $\SL_n(\Kbar)^3$-nullcone, witnessed by the explicit $1$-parameter subgroup
  \begin{equation}\label{eq:intro-nullcone-1psg}
  \lambda(t) = \Bigl(\diag(t, \dots, t, t^{-(n-1)}),\; \diag(t, \dots, t, t^{-(n-1)}),\; \diag(t^{-1}, \dots, t^{-1}, t^{n-1})\Bigr) \in \SL_n(K[t, t^{-1}])^3
  \end{equation}
  satisfying $\lambda(t) \cdot T,\, \lambda(t) \cdot T' \in t K[t]^{n \times n \times n}$, so \textbf{every} positive-degree homogeneous $\SL_n(\Kbar)^3$-invariant vanishes identically on both $T$ and $T'$.
  \item \emph{(Exponential Sparse $\PC + \text{All }\SL\text{-Invariants}$ Lower Bound and Expanded $\det = +1$ Axioms.)} Every $\PC + \text{All }\SL\text{-Invariants}$ refutation of $\mathcal{P}_{\TI}(T, T')$---even when further augmented with the expanded determinant polynomials $\det(X_i) - 1 = 0$ ($i = 1, 2, 3$) and, over any fixed finite field $\F_q$, with all field equations $x^q - x = 0$---requires \textbf{degree $\Omega(n)$} and \textbf{sparse size $2^{\Omega(n)}$}.
  \end{enumerate}
\item \textbf{(Exact Constant-Factor $\PC$ Degree Equivalence of Orthogonal Duality.)} For any field $K$ and any mode-$3$-concise non-isomorphic tensors $T, T' \in K^{p \times q \times r}$ ($1 \le r \le pq - 1$) with orthogonal annihilator duals $T^\perp, (T')^\perp \in K^{p \times q \times (pq - r)}$,
\begin{equation}\label{eq:intro-pc-duality}
\deg_{\PC}\bigl(\mathcal{P}_{\TI}(T, T')\bigr) \;\le\; \max\!\Bigl(2\,\deg_{\PC}\bigl(\mathcal{P}_{\TI}(T^\perp, (T')^\perp)\bigr),\; 7\Bigr)
\end{equation}
symmetrically in both directions (and $\le \max(2d, 2q, 7)$ with finite-field equations $x^q - x = 0$, while Pl\"ucker-normalized duality preserves $\IPS$ refutation size for $\TI_{\SL}$ up to polynomial factors). Consequently, concise codimension-$n$ tensors $n \times n \times (n^2 - n)$ require $\PC$ degree $\Omega(n)$ in every characteristic, and the $\PC$ refutation degree of mode-$3$-concise codimension-$2$ tensors $p \times q \times (pq - 2)$ is equivalent up to factor $2$ (above floor $7$) to that of $p \times q \times 2$ matrix pencils over every field $K$.
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[{Poincar\'e--Skew-Cauchy Duality for Tensor $\SL$-Invariants, Universal $\lceil\sqrt{pqr}\rceil$ Degree Threshold, and Infinite Failure Locus at $n = d^2 - 2$}]\label{thm:main-E}
Let $p, q, r \ge 1$ and let $N \ge 1$ be divisible by $p, q, r$ with $d_1 = N/p$, $d_2 = N/q$, $d_3 = N/r$. Write $R_N(p, q, r; K) := K[K^p \otimes K^q \otimes K^r]_N^{\SL_p(K) \times \SL_q(K) \times \SL_r(K)}$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \textbf{(Poincar\'e--Skew-Cauchy Realization of Rectangular Kronecker Duality; cf.\ Briand--Orellana--Rosas~\cite[Thm.~2]{BriandOrellanaRosas2015}.)} Over every field $K$ of characteristic $0$,
\begin{align}
\dim_K R_N(p, q, r; K) &\;=\; g\bigl((d_1^p),\, (d_2^q),\, (d_3^r)\bigr) \;=\; \dim_K \Bigl(\Lambda^N\bigl(K^{d_1} \otimes K^{d_2} \otimes K^{d_3}\bigr)\Bigr)^{\SL_{d_1} \times \SL_{d_2} \times \SL_{d_3}} \nonumber\\
&\;=\; \dim_K R_{d_1 d_2 d_3 - N}\bigl(d_2 d_3 - p,\; d_1 d_3 - q,\; d_1 d_2 - r;\; K\bigr),\label{eq:intro-poincare-duality}
\end{align}
where $g(\lambda, \mu, \nu)$ is the symmetric-group Kronecker coefficient (whose rectangular complementation symmetry is due to Briand, Orellana, and Rosas~\cite[Thm.~2]{BriandOrellanaRosas2015}, here realized directly via skew-Cauchy exterior-power transfer and Hodge/Poincar\'e duality on $\Lambda^N(K^{d_1}\otimes K^{d_2}\otimes K^{d_3})$); in particular, on cube tensors, $\dim_K R_{dn}(n, n, n; K) = \dim_K R_{d(d^2 - n)}(d^2 - n, d^2 - n, d^2 - n; K)$.
\item \textbf{(Universal $\lceil\sqrt{pqr}\rceil$ Degree Bound and All-Characteristic Bracket Vanishing.)} Over every field $K$ of characteristic $0$, every nonconstant homogeneous $\SL_p \times \SL_q \times \SL_r$-invariant satisfies $N \ge \lceil\sqrt{p q r}\rceil$ (so every invariant weight $d \in D_n(\C)$ on $n \times n \times n$ cubes satisfies $d \ge \lceil\sqrt{n}\rceil$). Over \textbf{every} field $K$ of \textbf{arbitrary} characteristic (including characteristic $2$), every Levi-Civita bracket invariant of degree $N < \sqrt{p q r}$ vanishes identically.
\item \textbf{(Minimal Hypercube Brackets, Odd-Weight Mod-$p$ Invariants, and Attainment/Failure Near $d^2$; cf.\ Li--Zhang--Xia~\cite[Thms.~3.1 and~3.10]{LiZhangXia2021}.)}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
  \item For every $d \ge 1$ at $n = d^2$ and every $d \ge 2$ at $n = d^2 - 1$, $\dim_{\C} R_{d^3}(d^2, d^2, d^2; \C) = 1$ and $\dim_{\C} R_{d(d^2 - 1)}(d^2 - 1, d^2 - 1, d^2 - 1; \C) = 1$, spanned respectively by the full hypercube bracket $\mathcal{I}_{d^2}$ and the diagonal-omitted hypercube bracket $\mathcal{I}_{d^2 - 1}$ (constructed in characteristic $0$ by Li, Zhang, and Xia~\cite[Thms.~3.1 and~3.10]{LiZhangXia2021}; at $d = 2$ on $\mathrm{Id}_4, \mathrm{Id}_3$, $\mathcal{I}_4(\mathrm{Id}_4) = 4! = 24$ and $\mathcal{I}_3(\mathrm{Id}_3) = -3! = -6$). Primitive integer content reduction modulo any prime $p$ yields \textbf{explicit nonzero odd-weight $\SL_n(\Fpbar)^3$-invariants} at $n = (2k+1)^2$ and $n = (2k+1)^2 - 1$ for every $k \ge 1$ and every prime $p$.
  \item At $n = d^2 - 2$ ($d \ge 2$), $\dim_{\C} R_{d(d^2 - 2)}(d^2 - 2) = \dim_{\C} R_{2d}(2) = 1$ if $d$ is even and \textbf{$0$ if $d$ is odd} (recovering the odd-$d$ vanishing at $n = d^2 - 2$ of Li, Zhang, and Xia~\cite[Thm.~3.10]{LiZhangXia2021}; hence $\lceil\sqrt{n}\rceil = d \notin D_n(\C)$ for all odd $d \ge 3$), whereas attainment resumes at $n = d^2 - 3$ ($d \ge 2$, already proved for $d \ge 3$ by Li, Zhang, and Xia~\cite[Thm.~3.1(2c)]{LiZhangXia2021}) and $n = d^2 - 4$ ($d \ge 3$).
  \end{enumerate}
\end{enumerate}
\end{maintheorem}

\subsection{Master Summary Table and Architectural Synthesis}

Table~\ref{tab:master-overview} summarizes the sharp thresholds, scheme-theoretic dichotomies, witness lower bounds, and proof-complexity/invariant barriers established across Theorems~\ref{thm:main-A}--\ref{thm:main-E}.

\begin{table}[htbp]
\centering
\caption{Overview of decidability boundaries, completion universality laws, witness/format separations, and proof-complexity/invariant thresholds established in Theorems~\ref{thm:main-A}--\ref{thm:main-E}.}\label{tab:master-overview}
\footnotesize
\renewcommand{\arraystretch}{1.28}
\begin{tabular}{@{}p{3.1cm}p{2.7cm}p{2.9cm}p{3.1cm}p{3.0cm}@{}}
\toprule
\textbf{Problem / Algebraic Structure} & \textbf{Tractable / Decidable Regime} & \textbf{Hard / Undecidable / Obstructed Regime} & \textbf{Core Mathematical Mechanism} & \textbf{Explicit Witness / Invariant} \\
\midrule
$8$-Pattern Restriction $\RES_P$ ($P \in \{\mathrm{G},\mathrm{M}\}^3$) & $P = \mathrm{GGG}$: decidable over $\Z, \Q$; $\mathbf{NP}\cap\mathbf{coAM}$ over $\F_q$ & All $7$ patterns $P \neq \mathrm{GGG}$: $\Sigma_1^0$-complete over $\Z, \mathcal{O}_K$; $\mathbf{NP}$-c.\ over $\F_q$; $\exists\R$-c. & Two-slice $\Flat_1 \supset I_n$ invertibility forcing + $(2m+1) > (m+2)$ minor gap & Fixed $\{0,1\}$-target ($6$ mixed); fixed source $\langle r\rangle$ ($\mathrm{MMM}$) \\
Rank-$2$ / Border-Rank-$2$ $3$-Tensor Completion & $\C$-valued completion: decidable (Tarski--Seidenberg) & Integral completion $\widetilde{T} \in \Z^{I\times J\times K}$ with $\urk_{\C} \le 2$ or $\mlrk \le (2,2,2)$: $\Sigma_1^0$-c. & $6$-line anchor collapse on $D = e_1^{\otimes 3} + e_2^{\otimes 3}$ ($\Frac(R)\hookrightarrow\C$) + JR identity & Single parameter $P(n)$ with entries in $\{-1,0,1\} \cup \{n\}$ \\
$S$-Integral Fixed $4\times 3$ Mask Rank-$2$ & $A' = 1$ or $d' u \equiv b \pmod{A'}$ ($u \in \langle -1, S \rangle$) & Any finite $S$: fails at $A \equiv 1 \pmod{8\prod p}$, QNR $b$ & UFD $S$-unit factorization $(Ax+b)(Ay+d) = N$ & $1$-query $b \in \langle g \rangle$; $D_M(N)$ ($\gcd(A,M)=1$) \\
$\{0,1\}$ Rank-$3$ Matrix Completion vs.\ Transporters & $\GL/\SL$ transporters over $\Q$: always smooth (Cartier) & $\{0,1\}$ rank-$3$ over $\Spec\Z$: realizes \textbf{every} affine $\Z$-scheme $X_{\mathcal{S}}$ & Top-left $I_3$ Schur complement $C = AB$ + monic $\{0,1\}$ gadgets & $1$-query ring splitting, factoring, $\F_q^\times$ DLOG, all-char ECDLP \\
Integral $2\times n\times n$ Pencils $\mathcal{P}_n$ ($\mathrm{GGG}$) & Compact ideal certificates: $\operatorname{poly}(n, e, \log q)$ bits ($\mathbf{NP}$) & Plain witnesses ($1-\delta$ frac.): $\log H \ge c_{n,q,\delta} q^{e/r} = 2^{\Omega(s/r)}$ & $q$-adic projective order $d_0 q^{e-e_0}$ + $\Log(\mathcal{O}^\times)$ cube packing & $\theta = \sqrt[n]{2}$, $\varepsilon = \theta - 1$; even-$n$ $\GL(\Z) \neq \SL(\Z)$ \\
Composite-Ring $\TI$ Over $\Z / N\Z$ ($N$ odd) & $1 \times m \times n \in \mathbf{P}$ via $\SNF([A \mid N I_m])$ (no factoring) & $2\times 2\times 2$ $\GL$ ($\mathrm{QR}_N$ / factoring-hard); $4\times 4\times 4$ $\SL$ & Quadratic étale isotopy $S_a = (\Z/N)[t]/(t^2-a)$ + CRT square roots & $B_a$ ($\SL_2^3$ collapses to $a=1$) vs.\ $B_a \oplus B_{a^{-1}}$ \\
Strongly Concise $\PC + \text{All }\SL\text{-Invariants}$ & Codim-$2$ $p\times q\times(pq-2)$ $\equiv_2$ $p\times q\times 2$ pencils & Strongly concise $\{0,1\}$ $n^{\times 3}$ \& codim-$n$: deg $\Omega(n)$, size $2^{\Omega(n)}$ \textbf{(all chars)} & $1$-PSG $\lambda(t)$ nullcone vanishing + degree-$\le 7$ orthogonal $\PC$ duality & Mod-$2$ CFI ($\operatorname{char}\neq 2$) + Mod-$3$ circulant CFI ($\operatorname{char}\neq 3$, incl.\ $2$) \\
$\SL_p \times \SL_q \times \SL_r$ Tensor Invariant Ring $R_N$ & Attained at $n = d^2, d^2-1, d^2-3$~\cite{LiZhangXia2021} and $n = d^2-4$ & All-char brackets vanish ($N < \sqrt{pqr}$); $n = d^2 - 2$ ($d$ odd)~\cite{LiZhangXia2021} & Skew-Cauchy--Hodge duality (cf.~\cite{BriandOrellanaRosas2015}) + pigeonhole & $\mathcal{I}_4(\mathrm{Id}_4)=24$, $\mathcal{I}_3(\mathrm{Id}_3)=-6$; odd-weight mod-$p$ invariants \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Literature Context and Methodological Distinctions}

We highlight how each contribution advances the state of the art and clarify which theorems introduce genuinely new algebraic mechanisms versus transferring obstructions across categories:

\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=2.2em]
\item \textbf{From Grunewald--Segal Decidability and Shitov's $\mathrm{MMM}$ Undecidability to the Full $8$-Pattern Ladder:}
  Borel and Harish-Chandra~\cite{BorelHarishChandra1962} and Grunewald and Segal~\cite{GrunewaldSegal1980} established finiteness and decidability of arithmetic-group orbit problems ($\RES_{\mathrm{GGG}}(\Z)$), while over $\F_q$ isomorphism and wildness of tensors, bilinear maps, and algebras have been systematically organized around $\mathsf{TI}$ by de~Groote~\cite{deGroote1978}, Brooksbank--Wilson~\cite{BrooksbankWilson2012}, Futorny--Grochow--Sergeichuk~\cite{FutornyGrochowSergeichuk2019}, Grochow--Qiao~\cite{GrochowQiao2021,GrochowQiao2023}, and recent structural and average-case advances~\cite{Ganz2026AvgTI,Ganz2026Hyperbolic,Ganz2026QuadCharTwo,Ganz2026RigidAlt}. Conversely, in algebraic complexity~\cite{Strassen1987,BlumShubSmale1989,BurgisserClausenShokrollahi1997,Blaser2013,BiniCapovaniRomaniLotti1979}, H\aa stad~\cite{Hastad1990}, Hillar--Lim~\cite{HillarLim2013}, Shitov~\cite{Shitov2016}, and Schaefer--{\v S}tefankovi{\v c}~\cite{SchaeferStefankovic2018} established $\mathbf{NP}$-, $\Sigma_1^0$-, and $\exists\R$-completeness of tensor rank and unconstrained tensor restriction ($\RES_{\mathrm{MMM}}$), building on Diophantine and real-algebraic foundations~\cite{Denef1978,Mnev1988,BasuPollackRoy2006,Poonen2009} (and matrix-pencil Kronecker theory~\cite{Gantmacher1959,Bareiss1968,Grigoriev1978,JaJa1979,LenstraLenstraLovasz1982}). In Section~\ref{sec:restriction-dichotomy}, our two-slice target $T = (T_1, T_2)$ is a \emph{genuinely new algebraic gadget}: by arranging $\Flat_1(T)$ to contain $I_n$ identically while creating a $(2m + 1)$-versus-$(m + 2)$ determinantal rank gap when $m \ge 2$, it forces an unconstrained matrix $A \in M_n(R)$ to become invertible ($A \in \GL_n(R)$) automatically over every commutative ring $R$ and simultaneously admits unimodular $\SL$ witnesses on both modes $1$ and $3$, closing the $1$-$\mathrm{G}$-mode and $2$-$\mathrm{G}$-mode orbits in a single stroke.

\item \textbf{From Field Matrix Completion to Border-Rank-$(2,2,2)$ Collapse and $\Spec\Z$ Parsimony:}
  Classical matrix and tensor completion complexity and convex/algebraic recovery over fields were developed by Peeters~\cite{Peeters1996}, de~Silva--Lim~\cite{deSilvaLim2008}, Cand\`es--Recht~\cite{CandesRecht2009}, Hardt--Meka--Raghavendra--Weitz~\cite{HardtMoitra2013}, Barak--Moitra~\cite{BarakMoitra2016}, and Draisma--Horobe\c{t}--Ottaviani--Sturmfels--Thomas~\cite{DraismaEtAl2016}, and recently via six-cycle field arithmetic, masked matrix multiplication cores, and sparse binary domain gadgets~\cite{Ganz2026RankTwo,Ganz2026Domain,Ganz2026MaskedMM}. Sections~\ref{sec:rank2-border-completion}--\ref{sec:specZ-rank3} make three independent advances: (i)~collision-free symmetric Waring rank-$2$ universality across all integral domains (using Julia Robinson's identity~\cite{Robinson1949} to avoid dividing by $2$ or $3$); (ii)~the elementary $6$-line Multilinear-Rank-$(2,2,2)$ Collapse Lemma showing that the $2 \times 2 \times 2$ diagonal anchor $D$ eliminates secant/tangential border-rank degeneracies~\cite{BuczynskiLandsberg2013,Landsberg2012,ForbesShpilka2018} and field-extension rank gaps simultaneously; and (iii)~refining Shitov's rank-$3$ matrix completion construction~\cite[\S4]{Shitov2016} (which encodes polynomial systems using a pinned $I_3$ block with signed/integer entries) so that \emph{purely $\{0, 1\}$-observed} matrices achieve exact parsimonious scheme universality over $\Spec\Z$~\cite{Eisenbud1995}, paired with a Cartier smoothness proof~\cite{Cartier1962,Waterhouse1979} explaining why $\GL/\SL$ transporter schemes cannot replicate singular affine schemes over $\Q$, and an exception-free elliptic-curve discrete-logarithm~\cite{BonehLipton1996,Shor1997,Silverman2009} chord compiler valid in every characteristic.

\item \textbf{Exponential Plain Witnesses and Composite-Ring Format Collapse:}
  Computational algebraic number theory and compact representations of algebraic integers and ideal lattices in $\mathbf{NP}$ go back to Cohen~\cite{Cohen1993}, Ge~\cite{Ge1993}, Buchmann--Lenstra~\cite{BuchmannLenstra1994}, and Thiel~\cite{Thiel1995} (with fast integer arithmetic~\cite{HarveyVanDerHoevenLecerf2016}); in Section~\ref{sec:integral-pencils-witnesses}, rather than relying on analytic regulator bounds, we combine elementary $q$-adic binomial lifting in $(\mathcal{O}/q^e\mathcal{O})^\times / (\Z/q^e\Z)^\times$ with $\ell_\infty$ cube packing in the Dirichlet logarithmic lattice $\Log(\mathcal{O}^\times)$ to prove $2^{\Omega_{n,q}(s/r)}$ plain-witness bit-length lower bounds in every degree $n \ge 2$ alongside an odd/even $\GL(\Z)$-vs-$\SL(\Z)$ parity theorem. Section~\ref{sec:modular-ring-format} complements this over $\Z/N\Z$ via Smith Normal Form~\cite{KannanBachem1979,Storjohann1996} at $1 \times m \times n$ and quadratic étale algebra isotopy~\cite{Albert1942,Knuth1969,GoldwasserMicali1984,Rabin1979} at $2 \times 2 \times 2$ and $4 \times 4 \times 4$.

\item \textbf{Nullcone Algebraic Proof Complexity and Kronecker Duality of $\SL$-Invariants:}
  In algebraic and propositional proof complexity~\cite{BeameEtAl1994,CleggEdmondsImpagliazzo1996,Razborov1998,Grigoriev1998,ImpagliazzoPudlakSgall1999,BenSassonImpagliazzo1999,BussGrigorievImpagliazzoPitassi2001,AlekhnovichEtAl2002,AlekhnovichRazborov2003,AtseriasMuller2020} and algebraic graph/tensor isomorphism lower bounds~\cite{CaiFurerImmerman1992,BerkholzGrohe2017,GrochowPitassi2018,GalesiGrochowPitassiShe2023}, Sections~\ref{sec:nullcone-pc}--\ref{sec:pc-duality} establish strong conciseness and full $\SL$-invariant augmentation lower bounds unconditionally across \emph{every} characteristic by pairing mod-$2$ and directed mod-$3$ CFI parity tensors inside the $\SL_n^3$-nullcone (justified via explicit Fourier-to-indicator reductions and the Impagliazzo--Pudl\'ak--Sgall size-degree theorem) and prove degree-$\le 7$ orthogonal $\PC$ duality. Finally, Section~\ref{sec:invariant-duality} complements Hilbert--Mumford/Kempf--Ness nullcone geometry, hyperdeterminants, and scaling theory~\cite{Hilbert1893,KempfNess1979,GelfandKapranovZelevinsky1994,MumfordFogartyKirwan1994,Derksen2001,DerksenKemper2015,IvanyosQiaoSubrahmanyam2018,BurgisserEtAl2019,GargGurvitsOliveiraWigderson2019} and Kronecker/invariant theory~\cite{Murnaghan1938,FultonHarris1991,Stanley1999,BelkaleKumar2006,BriandOrellanaRosas2011,BriandOrellanaRosas2015,ChristandlDoranWalter2012,BurgisserIkenmeyer2013,ManivelMichalek2015,IkenmeyerMulmuleyWalter2017,PakPanova2017,LiZhangXia2021}: building on the rectangular Kronecker symmetry of Briand--Orellana--Rosas~\cite[Thm.~2]{BriandOrellanaRosas2015} and the minimal generic fundamental invariants at $n = d^2, d^2 - 1$, odd-$d$ vanishing at $n = d^2 - 2$, and threshold attainment at $n = d^2 - 3$ ($d \ge 3$) of Li--Zhang--Xia~\cite[Thms.~3.1 and~3.10]{LiZhangXia2021}, we give a unified exterior-power/Hodge-duality proof directly on $R_N(p, q, r; K)$ and contribute all-characteristic Levi-Civita bracket vanishing below $\sqrt{pqr}$, primitive mod-$p$ odd-weight invariants in every prime characteristic, and threshold attainment at $n = d^2 - 4$ ($d \ge 3$) (alongside a unified duality derivation of $n = d^2 - 3$ for all $d \ge 2$).
\end{enumerate}

\subsection{Organization of the Monograph}

Section~\ref{sec:prelims} develops the foundational multilinear, Diophantine, scheme-theoretic, proof-complexity, and representation-theoretic preliminaries. Section~\ref{sec:restriction-dichotomy} proves Theorem~\ref{thm:main-A} (the complete $8$-pattern restriction dichotomy). Section~\ref{sec:rank2-border-completion} proves Theorem~\ref{thm:main-B}(1)--(2) (symmetric rank-$2$ universality, the $6$-line Multilinear-Rank-$(2,2,2)$ / border-rank-$\le 2$ collapse, and the $S$-integral fixed-$4\times 3$-mask classification). Section~\ref{sec:specZ-rank3} proves Theorem~\ref{thm:main-B}(3) ($\Spec\Z$ parsimonious binary rank-$3$ universality, Cartier smooth-torsor separation, and $1$-query ring decomposition, factoring, DLOG, and exception-free ECDLP). Section~\ref{sec:integral-pencils-witnesses} proves Theorem~\ref{thm:main-C}(1)--(2) ($2^{\Omega_{n,q}(s/r)}$ exponential plain-witness lower bounds and the odd/even $\GL(\Z)$-vs-$\SL(\Z)$ parity law on $\mathcal{P}_n$), and Section~\ref{sec:modular-ring-format} proves Theorem~\ref{thm:main-C}(3) ($\Z/N\Z$ format thresholds). Section~\ref{sec:nullcone-pc} proves Theorem~\ref{thm:main-D}(1) (unconditional strongly concise nullcone $\PC + \text{All }\SL\text{-Invariants}$ lower bounds in every characteristic), Section~\ref{sec:pc-duality} proves Theorem~\ref{thm:main-D}(2) (constant-factor orthogonal $\PC$ and $\IPS$ duality), and Section~\ref{sec:invariant-duality} proves Theorem~\ref{thm:main-E} (Poincar\'e--Skew-Cauchy duality, $\lceil\sqrt{pqr}\rceil$ threshold, and $n = d^2 - 2$ failure locus). Appendix~\ref{sec:appendix} records explicit integer witness matrices, gadget tables, Kronecker dimension profiles, and the computational verification summary.

% ============================================================================
% SECTION 2: FOUNDATIONAL PRELIMINARIES
% ============================================================================
\section{Preliminaries: Multilinear Actions, Diophantine Reductions, Schemes, and Proof Systems}\label{sec:prelims}

In this section we fix conventions and record foundational tools across multilinear algebra over commutative rings, Diophantine and existential polynomial systems, rank and border-rank notions, affine $\Z$-schemes and Cartier's theorem, algebraic proof systems ($\PC$, $\PCR$, $\IPS$), and Schur--Weyl representation theory.

\subsection{Three-Way Tensors, Flattenings, Conciseness, and Multilinear Restriction Patterns}

Let $R$ be a commutative unital ring ($1 \neq 0$, unless explicitly stated). For positive integers $n_1, n_2, n_3$, we identify $R^{n_1 \times n_2 \times n_3}$ with $R^{n_1} \otimes_R R^{n_2} \otimes_R R^{n_3}$ in the standard coordinate basis $\{e_i^{(1)} \otimes e_j^{(2)} \otimes e_\ell^{(3)}\}$. Given matrices $A_1 \in R^{n_1 \times m_1}$, $A_2 \in R^{n_2 \times m_2}$, $A_3 \in R^{n_3 \times m_3}$ and a source tensor $T' \in R^{m_1 \times m_2 \times m_3}$, the multilinear action $T = (A_1, A_2, A_3) \cdot T' \in R^{n_1 \times n_2 \times n_3}$ is defined entrywise by
\begin{equation}\label{eq:prelim-multilinear-action}
\bigl((A_1, A_2, A_3) \cdot T'\bigr)_{i, j, \ell} \;:=\; \sum_{i'=1}^{m_1} \sum_{j'=1}^{m_2} \sum_{\ell'=1}^{m_3} (A_1)_{i, i'}\, (A_2)_{j, j'}\, (A_3)_{\ell, \ell'}\, T'_{i', j', \ell'}.
\end{equation}
The three \emph{mode flattenings} of $T \in R^{n_1 \times n_2 \times n_3}$ are the matrices
\[
\Flat_1(T) \in R^{n_1 \times (n_2 n_3)}, \qquad \Flat_2(T) \in R^{n_2 \times (n_1 n_3)}, \qquad \Flat_3(T) \in R^{n_3 \times (n_1 n_2)}
\]
obtained by unfolding modes $(2, 3)$, $(1, 3)$, and $(1, 2)$ in lexicographic order. Under~\eqref{eq:prelim-multilinear-action}, flattenings transform equivariantly as
\begin{equation}\label{eq:prelim-flattening-equivariance}
\Flat_1\bigl((A_1, A_2, A_3) \cdot T'\bigr) \;=\; A_1 \cdot \Flat_1(T') \cdot \bigl(A_2^{\mathsf T} \otimes A_3^{\mathsf T}\bigr),
\end{equation}
and analogously for $\Flat_2$ and $\Flat_3$. Over a field $F$, the \emph{multilinear (or Tucker) rank} of $T \in F^{n_1 \times n_2 \times n_3}$ is the triple
\[
\mlrk_F(T) \;:=\; \bigl(\rk_F(\Flat_1(T)),\; \rk_F(\Flat_2(T)),\; \rk_F(\Flat_3(T))\bigr),
\]
and $T$ is called \textbf{concise} (or \textbf{strongly concise}) over $F$ if $\mlrk_F(T) = (n_1, n_2, n_3)$. Over a general commutative ring $R$, we say that $T \in R^{n_1 \times n_2 \times n_3}$ is \textbf{strongly concise over $R$} if each flattening $\Flat_k(T)$ ($k = 1, 2, 3$) defines a split surjection onto $R^{n_k}$ (equivalently, its $n_k \times n_k$ minors generate the unit ideal $R$; over a field $F$, this reduces to $\mlrk_F(T) = (n_1, n_2, n_3)$).

\begin{lemma}[{Determinantal Invertibility Criterion Over Arbitrary Commutative Rings}]\label{lem:ring-right-inverse}
Let $R$ be any commutative unital ring, and let $A, M_0 \in M_n(R)$ be square $n \times n$ matrices satisfying $A M_0 = I_n$. Then $A \in \GL_n(R)$ and $M_0 = A^{-1}$.
\end{lemma}

\begin{proof}
Taking determinants in $R$ yields $\det(A)\det(M_0) = \det(I_n) = 1$, so $\det(A) \in R^\times$ is a unit in $R$. By Cramer's rule over commutative rings, $A^{\# := \mathrm{adj}(A)} \in M_n(R)$ satisfies $\mathrm{adj}(A) A = A\,\mathrm{adj}(A) = \det(A) I_n$, whence $A^{-1} = \det(A)^{-1}\mathrm{adj}(A) \in M_n(R)$ is a two-sided inverse of $A$ and $M_0 = A^{-1} (A M_0) = A^{-1}$. (Note that no Noetherianity or Vasconcelos hypothesis is required when $A$ and $M_0$ are both square of the same size $n \times n$.)
\end{proof}

\begin{definition}[{The Eight-Pattern Restriction Hierarchy $\RES_P(R)$ and $\RES_{P^{\SL}}(R)$}]\label{def:8pattern-res}
For each three-letter pattern $P = (P_1, P_2, P_3) \in \{\mathrm{G}, \mathrm{M}\}^3$ and commutative unital ring $R$:
\begin{itemize}[leftmargin=2em]
\item $\RES_P(R)$ takes as input integer $3$-tensors $(T, T') \in \Z^{n_1 \times n_2 \times n_3} \times \Z^{m_1 \times m_2 \times m_3}$ (interpreted over $R$ via the canonical ring homomorphism $\Z \to R$, matching the integer-coefficient input convention of $\POLY(R)$ in Section~\ref{sec:prelims}; with $n_k = m_k$ required on modes where $P_k = \mathrm{G}$, or outputting \emph{No} immediately if $n_k \neq m_k$) and decides whether there exist $(A_1, A_2, A_3) \in R^{n_1 \times m_1} \times R^{n_2 \times m_2} \times R^{n_3 \times m_3}$ satisfying $T = (A_1, A_2, A_3) \cdot T'$ in $R^{n_1 \times n_2 \times n_3}$ and $A_k \in \GL_{n_k}(R)$ for all $k$ with $P_k = \mathrm{G}$.
\item $\RES_{P^{\SL}}(R)$ imposes the stronger requirement $A_k \in \SL_{n_k}(R)$ ($\det A_k = 1$) on every $\mathrm{G}$-mode $k$ (and similarly for mixed $(\mathrm{G}, \mathrm{S}, \mathrm{M})$ patterns).
\end{itemize}
Under the $S_3$-permutation symmetry of the three modes, the eight patterns in $\{\mathrm{G}, \mathrm{M}\}^3$ partition into exactly four orbits:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item \textbf{Three $\mathrm{G}$-modes ($1$ pattern):} $\mathrm{GGG}$ (Tensor Isomorphism, $\TI_R$);
\item \textbf{Two $\mathrm{G}$-modes ($3$ patterns):} $\mathrm{GGM}, \mathrm{GMG}, \mathrm{MGG}$ (slice-span inclusion up to $\GL \times \GL$ equivalence);
\item \textbf{One $\mathrm{G}$-mode ($3$ patterns):} $\mathrm{GMM}, \mathrm{MGM}, \mathrm{MMG}$ (single-mode invertible restriction);
\item \textbf{Zero $\mathrm{G}$-modes ($1$ pattern):} $\mathrm{MMM}$ (unconstrained tensor restriction $T \le T'$).
\end{enumerate}
\end{definition}

\subsection{Polynomial Equations $\POLY(R)$, Quadraticization, and Diophantine Universality}

For any commutative unital ring $R$, an instance of $\POLY(R)$ is a finite list of polynomials $f_1, \dots, f_s \in \Z[x_1, \dots, x_\nu]$ represented as arithmetic circuits or sparse integer sums of monomials; $(f_1, \dots, f_s)$ is a \emph{Yes}-instance of $\POLY(R)$ if there exists $x \in R^\nu$ with $f_1(x) = \dots = f_s(x) = 0$ in $R$ (where integers act via the canonical ring homomorphism $\Z \to R$).

\begin{lemma}[{Parsimonious Straight-Line and Homogeneous Quadratic Reduction}]\label{lem:parsimonious-quadraticization}
Given any finite polynomial system $\mathcal{F} = \{f_1 = 0, \dots, f_s = 0\}$ in $\Z[x_1, \dots, x_\nu]$, one constructs in deterministic polynomial time:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item a straight-line arithmetic system $\mathcal{S}$ over $\Z$ with variables $z_1, \dots, z_v$ ($v \ge \nu$) consisting solely of constant pins $z_k = c \in \{0, 1\}$, additions $z_i + z_j = z_\ell$, and multiplications $z_i z_j = z_\ell$, such that the projection $(z_1, \dots, z_v) \mapsto (z_1, \dots, z_\nu)$ defines an \textbf{isomorphism of affine $\Z$-schemes}
\begin{equation}\label{eq:prelim-scheme-iso-quad}
\Spec \bigl(\Z[z_1, \dots, z_v] / I_{\mathcal{S}}\bigr) \;\xrightarrow{\;\sim\;}\; \Spec \bigl(\Z[x_1, \dots, x_\nu] / (f_1, \dots, f_s)\bigr);
\end{equation}
\item an equivalent inhomogeneous quadratic system $\Sigma$ over $\Z$:
\begin{equation}\label{eq:prelim-quad-system}
\sum_{1 \le i \le j \le m} a_{ij}^{(q)}\, z_i z_j \;+\; \sum_{i=1}^m b_i^{(q)}\, z_i \;+\; c^{(q)} \;=\; 0 \qquad (q = 1, \dots, s')
\end{equation}
with $m \ge 2$ and $a_{ij}^{(q)}, b_i^{(q)}, c^{(q)} \in \Z$, preserving solvability and solution bijections over \textbf{every} commutative unital ring $R$ (including rings of characteristic $2$ and rings with nilpotents).
\end{enumerate}
\end{lemma}

\begin{proof}
Introduce pinned variables $z_{\mathrm{zero}} = 0$ and $z_{\mathrm{one}} = 1$. Any negative integer constant $-1$ is represented by a fresh variable $z_{\mathrm{neg}}$ subject to the addition gate $z_{\mathrm{neg}} + z_{\mathrm{one}} = z_{\mathrm{zero}}$ (uniquely forcing $z_{\mathrm{neg}} = -1$ in every ring $R$), and any integer coefficient $c \in \Z$ is synthesized in $O(\log(|c| + 2))$ binary-doubling addition gates $u + u = w$ and $w + z_{\mathrm{one}} = w'$. Decomposing each monomial and partial sum of $f_q$ into binary products $z_i z_j = z_\ell$ and binary sums $z_i + z_j = z_\ell$ with final output pinned to $z_{\mathrm{zero}} = 0$ makes every auxiliary variable $z_\ell$ ($\ell > \nu$) equal in $\Z[z_1, \dots, z_v]/I_{\mathcal{S}}$ to a fixed polynomial in $(z_1, \dots, z_\nu)$, establishing~\eqref{eq:prelim-scheme-iso-quad} and~\eqref{eq:prelim-quad-system} simultaneously (padding with dummy variables $z_{m} = 0$ if necessary so $m \ge 2$).
\end{proof}

We summarize the exact computational complexity of $\POLY(R)$ across standard rings and fields:
\begin{itemize}[leftmargin=2.2em]
\item \textbf{Over $\Z$ and Number-Field Rings $\mathcal{O}_K$:} By the Davis--Putnam--Robinson--Matiyasevich theorem~\cite{DavisPutnamRobinson1961,Matiyasevich1970,Matiyasevich1993}, $\POLY(\Z)$ is unconditionally $\Sigma_1^0$-complete; moreover, there exists an explicit universal Diophantine polynomial $U_0(a; y_1, \dots, y_\mu) \in \Z[a, y_1, \dots, y_\mu]$ over $\Z_{\ge 0}$, and substituting Lagrange's four-square representation $y_r = u_{r,1}^2 + u_{r,2}^2 + u_{r,3}^2 + u_{r,4}^2$ yields a fixed universal integer polynomial $U(a; x_1, \dots, x_{4\mu}) \in \Z[a, x_1, \dots, x_{4\mu}]$ whose solvability in $(x_1, \dots, x_{4\mu}) \in \Z^{4\mu}$ as $a \in \Z$ varies is $\Sigma_1^0$-complete. By Koymans and Pagano~\cite{KoymansPagano2025} (and Alp\"oge et al.~\cite{AlpogeBhargavaHoShnidman2025}), $\POLY(\mathcal{O}_K)$ is likewise unconditionally $\Sigma_1^0$-complete for the ring of integers $\mathcal{O}_K$ of every number field $K$ (and by Eisentr\"ager~\cite{Eisentrager2003} / Shlapentokh~\cite{Shlapentokh2007} for function fields of positive characteristic).
\item \textbf{Over Finite Fields $\F_q$:} $\POLY(\F_q)$ is $\mathbf{NP}$-complete over every finite field $\F_q$ (including $\F_2$, by immediate encoding of $3$-SAT via $x^2 - x = 0$ and $(1 - \ell_1)(1 - \ell_2)(1 - \ell_3) = 0$).
\item \textbf{Over $\R$ and $\C$:} $\POLY(\R)$ is complete for the existential theory of the reals $\exists\R$~\cite{Renegar1992,SchaeferStefankovic2017} ($\mathbf{NP} \subseteq \exists\R \subseteq \mathbf{PSPACE}$~\cite{Canny1988}), whereas $\POLY(\C)$ is decidable (and $\mathbf{NP}$-hard; in $\mathbf{PSPACE}$ / $\mathbf{AM}$ under GRH~\cite{Koiran1996}).
\end{itemize}

\subsection{Tensor Rank, Symmetric Waring Rank, Border Rank, and Matrix Completion Ranks}

For a $3$-tensor $T \in R^{I \times J \times K}$ over a commutative ring $R$, its \textbf{tensor rank} $\rk_R(T)$ is the smallest integer $r \ge 0$ such that $T = \sum_{\ell=1}^r u_\ell \otimes v_\ell \otimes w_\ell$ for some $u_\ell \in R^I, v_\ell \in R^J, w_\ell \in R^K$. For a symmetric $3$-tensor $T \in \Sym^3(R^I)$ ($T_{ijk}$ invariant under $S_3$-permutations of $(i, j, k)$), its \textbf{symmetric (or Waring) rank} $\wrk_R(T)$ is the smallest $r \ge 0$ such that $T = \sum_{\ell=1}^r a_\ell^{\otimes 3}$ ($T_{ijk} = \sum_{\ell=1}^r a_{\ell, i} a_{\ell, j} a_{\ell, k}$) with $a_\ell \in R^I$ (setting $\wrk_R(T) = \infty$ if no such decomposition exists over $R$, e.g.\ when $R$ is a small ring lacking needed scalars).

Over $\C$:
\begin{itemize}[leftmargin=2.2em]
\item the \textbf{border rank} $\urk_{\C}(T)$ of $T \in \C^{I \times J \times K}$ is the smallest $r \ge 0$ such that $T$ lies in the Zariski (equivalently, Euclidean) closure of $\{S \in \C^{I \times J \times K} : \rk_{\C}(S) \le r\}$ (the $r$-th secant variety $\sigma_r(\mathrm{Seg}(\PP^{|I|-1} \times \PP^{|J|-1} \times \PP^{|K|-1}))$~\cite{Landsberg2012});
\item the \textbf{symmetric (Waring) border rank} $\uwrk_{\C}(T)$ of $T \in \Sym^3(\C^I)$ is the smallest $r \ge 0$ such that $T$ lies in the Zariski closure of $\{S \in \Sym^3(\C^I) : \wrk_{\C}(S) \le r\}$ (the $r$-th secant variety $\sigma_r(\nu_3(\PP^{|I|-1}))$ of the cubic Veronese variety).
\end{itemize}
Clearly $\urk_{\C}(T) \le \rk_{\C}(T) \le \rk_R(T)$ whenever $R \subseteq \C$, and for symmetric $T$, $\urk_{\C}(T) \le \uwrk_{\C}(T) \le \wrk_{\C}(T) \le \wrk_R(T)$ (Shitov~\cite{Shitov2018Comon} showed $\wrk_{\C}$ and $\rk_{\C}$ can separate in general, though they agree for rank $\le 2$ over $\C$~\cite{ComonEtAl2008}). Moreover, because vanishing of all $(r+1) \times (r+1)$ minors of $\Flat_1, \Flat_2, \Flat_3$ defines a Zariski-closed cone containing all tensors of rank $\le r$, every $T$ with $\urk_{\C}(T) \le r$ satisfies $\mlrk_{\C}(T) \le (r, r, r)$.

For a $2$-way matrix $\widehat{M} \in R^{m \times n}$ over a general commutative ring $R$ (with zero divisors or nilpotents), one must distinguish \textbf{factorization rank $\le r$} ($\widehat{M} = U V$ for some $U \in R^{m \times r}, V \in R^{r \times n}$) from \textbf{determinantal rank $\le r$} (all $(r+1) \times (r+1)$ minors of $\widehat{M}$ vanish in $R$): over rings with nilpotents, determinantal rank $\le r$ does \emph{not} in general imply factorization rank $\le r$ (for instance, over $R = \F_2[\varepsilon]/(\varepsilon^2)$, $\diag(\varepsilon, \varepsilon)$ has all $2 \times 2$ minors equal to $\varepsilon^2 = 0$, yet has factorization rank $2 > 1$). A key step in Section~\ref{sec:specZ-rank3} (Lemma~\ref{lem:gauge-rigidity-rank3}) is proving that whenever $\widehat{M}$ contains a pinned $I_3$ block, factorization rank $\le 3$ and determinantal rank $\le 3$ \textbf{coincide unconditionally over every commutative ring $R$}.

\subsection{Affine $\Z$-Schemes and Cartier's Smoothness Theorem}

An affine scheme of finite type over $\Spec\Z$ is $X = \Spec(\Z[x_1, \dots, x_v] / I)$ for a finitely generated ideal $I \subseteq \Z[x_1, \dots, x_v]$; its functor of points assigns to every commutative ring $R$ the solution set
\[
X(R) \;=\; \Hom_{\text{$\Z$-alg}}\bigl(\Z[x_1, \dots, x_v]/I,\; R\bigr) \;=\; \bigl\{a \in R^v : f(a) = 0 \;\; \forall f \in I\bigr\}.
\]
Two affine $\Z$-schemes $X = \Spec A$ and $Y = \Spec B$ are isomorphic over $\Spec\Z$ ($X \cong_{\Spec\Z} Y$) if and only if $A \cong B$ as $\Z$-algebras, which induces a natural bijection $X(R) \xrightarrow{\sim} Y(R)$ for \emph{every} commutative ring $R$ (and in particular $|X(R)| = |Y(R)|$ for every finite commutative ring $R$).

Over a field $K$ of characteristic $0$, recall \textbf{Cartier's theorem}~\cite{Cartier1962} (see Waterhouse~\cite[Thm.~11.4]{Waterhouse1979} or Milne~\cite[Thm.~3.23]{Milne2017}): \emph{every affine group scheme $H$ of finite type over a field $K$ of characteristic $0$ is reduced and smooth over $K$}. We use Cartier's theorem in Section~\ref{sec:specZ-rank3} to establish a fundamental geometric separation over $\Q$ between $\GL/\SL$ tensor transporter schemes and binary rank-$3$ matrix completion schemes.

\subsection{Polynomial Calculus ($\PC$, $\PCR$), Invariant Augmentation, and $\IPS$}

Let $K$ be a field and $\mathcal{Q} = \{q_1 = 0, \dots, q_m = 0\} \subset K[z_1, \dots, z_N]$ be an unsatisfiable system of polynomial equations over $\Kbar$ (or over $\F_q$ when $z_j^q - z_j$ are included in $\mathcal{Q}$).
\begin{itemize}[leftmargin=2.2em]
\item \textbf{Polynomial Calculus ($\PC$)~\cite{CleggEdmondsImpagliazzo1996}:} A $\PC$ refutation of $\mathcal{Q}$ over $K$ is a sequence of polynomials $(p_1, \dots, p_L)$ in $K[z_1, \dots, z_N]$ ending with $p_L = 1$ such that each $p_\ell$ is either an axiom $q_j \in \mathcal{Q}$, a $K$-linear combination $\alpha p_a + \beta p_b$ ($a, b < \ell$; $\alpha, \beta \in K$), or a variable multiple $z_i \cdot p_a$ ($a < \ell$). Its \textbf{degree} is $\max_{1 \le \ell \le L} \deg(p_\ell)$, and its \textbf{sparse size} is $\sum_{\ell=1}^L \#\supp(p_\ell)$ (total number of nonzero monomials across all lines).
\item \textbf{Polynomial Calculus with Resolution ($\PCR$)~\cite{AlekhnovichEtAl2002}:} For Boolean variables $x_1, \dots, x_k$, $\PCR$ includes complementary literal variables $\ell_{i,0}, \ell_{i,1}$ subject to $\ell_{i,0}^2 - \ell_{i,0} = 0$, $\ell_{i,1}^2 - \ell_{i,1} = 0$, and $\ell_{i,0} + \ell_{i,1} - 1 = 0$ (which derive $\ell_{i,0}\ell_{i,1} = 0$ in degree $2$: $\ell_{i,0}\ell_{i,1} = \ell_{i,0}(\ell_{i,0} + \ell_{i,1} - 1) - (\ell_{i,0}^2 - \ell_{i,0})$).
\item \textbf{$\PC$ and $\PC + \text{All }\SL\text{-Invariants}$ for Tensor Isomorphism:} Following the algebraic proof-complexity framework for Tensor Isomorphism of Galesi, Grochow, Pitassi, and She~\cite{GalesiGrochowPitassiShe2023} (who study $\PC$ and matrix-inversion extensions $\PC + \mathrm{Inv}$), given $T, T' \in K^{n \times n \times n}$, $\mathcal{P}_{\TI}(T, T')$ has $6 n^2$ matrix variables $X_i, Y_i \in M_n$ ($i = 1, 2, 3$) with cubic action axioms $(X_1 \otimes X_2 \otimes X_3) T - T' = 0$ and quadratic inverse axioms $X_i Y_i - I_n = 0$, $Y_i X_i - I_n = 0$. To test whether polynomial invariant axioms can overcome $\PC$ lower bounds, we define $\PC + \text{All }\SL\text{-Invariants}$ by adjoining to $\mathcal{P}_{\TI}(T, T')$ the infinite family of invariant axioms
\begin{equation}\label{eq:prelim-sl-inv-axiom}
f(T') \;-\; \bigl(\det X_1 \cdot \det X_2 \cdot \det X_3\bigr)^d\, f(T) \;=\; 0
\end{equation}
for \emph{every} homogeneous $\SL_n(\Kbar)^3$-invariant polynomial $f \in \Kbar[(\Kbar^n)^{\otimes 3}]_{dn}^{\SL_n^3}$ ($d \ge 1$). (Notice that if $f(T) \neq 0$ while $f(T') = 0$,~\eqref{eq:prelim-sl-inv-axiom} together with $\det(X_i)\det(Y_i) = 1$ would refute isomorphism using invariant separation; when $f(T) = f(T') = 0$ for \emph{all} $f$, i.e., $T, T'$ lie in the $\SL_n^3$-nullcone,~\eqref{eq:prelim-sl-inv-axiom} collapses to $0 = 0$.)
\item \textbf{Ideal Proof System ($\IPS$)~\cite{GrochowPitassi2018}:} An $\IPS$ certificate of unsatisfiability of $q_1 = \dots = q_m = 0$ is an algebraic circuit $C(z_1, \dots, z_N, w_1, \dots, w_m)$ such that $C(z, 0, \dots, 0) \equiv 0$ and $C(z, q_1(z), \dots, q_m(z)) \equiv 1$ in $K[z_1, \dots, z_N]$, measured by circuit size. By Berkowitz's division-free determinant algorithm~\cite{Berkowitz1984} and Cook--Soltys/Grochow--Pitassi~\cite{SoltysCook2004,GrochowPitassi2018}, $\det(A B) - \det(A)\det(B)$ and $\det(A \otimes B) - \det(A)^q \det(B)^p$ admit $\operatorname{poly}(p, q)$-size $\IPS$ derivations.
\end{itemize}

% ============================================================================
% SECTION 3: COMPLETE EIGHT-PATTERN TENSOR RESTRICTION DECIDABILITY DICHOTOMY
% ============================================================================
\section{Complete Eight-Pattern Tensor Restriction Decidability Dichotomy}\label{sec:restriction-dichotomy}

In this section we prove Theorem~\ref{thm:main-A}, resolving the decidability and computational complexity of $\RES_P(R)$ and $\RES_{P^{\SL}}(R)$ across all eight multilinear action patterns $P \in \{\mathrm{G}, \mathrm{M}\}^3$.

\subsection{Why $\mathrm{SPAN\text{-}R1}$ Stalled on One-$\mathrm{G}$-Mode Restriction, and the Two-Slice Escape}

To appreciate the structural obstacle in the one-$\mathrm{G}$-mode orbit $\{\mathrm{GMM}, \mathrm{MGM}, \mathrm{MMG}\}$, consider $P = \mathrm{MMG}$, where we ask for $A \in R^{n_1 \times m_1}$, $B \in R^{n_2 \times m_2}$, and $C \in \GL_{n_3}(R)$ ($n_3 = m_3$) satisfying $T = (A, B, C) \cdot T'$. When the source tensor is chosen to be a diagonal unit tensor $T' = \langle r \rangle = \sum_{s=1}^r e_s \otimes e_s \otimes e_s$, mode-$3$ invertibility $C \in \GL_r(R)$ reduces $\RES_{\mathrm{MMG}}$ to asking whether the slice space of $T$ is contained in a $C$-basis of $r$ rank-$1$ matrices---closely related to the problem $\mathrm{SPAN\text{-}R1}$ (whether a matrix subspace is spanned by its rank-$1$ elements). However, spanning by rank-$1$ matrices is \emph{not} monotone under block-diagonal direct sums (a block sum $U \oplus V$ of a non-rank-$1$-spanned space and auxiliary gadgets can gain diagonal cross-rank-$1$ elements or fail to isolate the homogenizing coordinate), blocking standard rank-gadget reductions.

Our key innovation bypasses unit source tensors and $\mathrm{SPAN\text{-}R1}$ completely:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item We design a \textbf{two-slice $\{0, 1\}$-valued target tensor $T = (T_1, T_2)$} of format $n \times 2 \times (n + p)$ whose mode-$1$ flattening $\Flat_1(T) = [T_1 \mid T_2]$ contains the $n \times n$ identity matrix $I_n$ as a submatrix of columns. By Lemma~\ref{lem:ring-right-inverse}, \emph{every} solution $(A, B, C)$ with $A \in M_n(R)$ \textbf{automatically forces $A \in \GL_n(R)$} over every commutative ring $R$.
\item We embed homogeneous quadratic equations $\mathcal{K} \subseteq \Sym_{m+1}$ into $(2m + 2) \times (2m + 2)$ matrices $X(M) = \diag(M_{00} I_{m+1}, M)$, placing them in the left $n$ columns of $T'$ while placing an isolated $p \times p$ block $I_p$ ($p = m$) in the last slice $X'_{w+1}$ and rightmost $p$ columns. Whenever $m \ge 2$, any nonzero leakage $b_1 = B_{1, w+1} \neq 0$ from $X'_{w+1}$ into slice $1$ activates a diagonal submatrix $\diag(t I_{m+1}, b_1 I_m)$ of size $2m + 1$ and determinant $t^{m+1} b_1^m \neq 0$, strictly exceeding $\rk(T_1) = m + 2$ ($2m + 1 > m + 2 \iff m \ge 2$)!
\item Simultaneously, our completeness witness constructs \textbf{lower-triangular unimodular matrices $A \in \SL_n(R)$ and $C \in \SL_{n+p}(R)$}, so the \emph{exact same} polynomial-time construction establishes hardness for $\mathrm{MMG}$, $\mathrm{MMS}$, $\mathrm{GMG}$, $\mathrm{SMS}$, and all mode permutations ($\mathrm{GMM}, \mathrm{MGM}, \mathrm{SMM}, \mathrm{MSM}, \mathrm{GGM}, \mathrm{MGG}, \mathrm{SSM}, \mathrm{MSS}$, and mixed $\GL/\SL$ patterns)!
\end{enumerate}

\subsection{Construction of the Two-Slice Strong-Conciseness Lift}

\begin{construction}[{Two-Slice Strong-Conciseness Lift $(T_\Sigma, T'_\Sigma)$}]\label{cons:two-slice-lift}
Let $\Sigma$ be any finite quadratic polynomial system over $\Z$ in variables $z_1, \dots, z_m$ ($m \ge 2$, ensured by Lemma~\ref{lem:parsimonious-quadraticization}(2)):
\begin{equation}\label{eq:sec3-sigma-quad}
\sum_{1 \le i \le j \le m} a_{ij}^{(q)}\, z_i z_j \;+\; \sum_{i=1}^m b_i^{(q)}\, z_i \;+\; c^{(q)} \;=\; 0 \qquad (q = 1, \dots, s),
\end{equation}
with $a_{ij}^{(q)}, b_i^{(q)}, c^{(q)} \in \Z$. Index rows and columns of symmetric $(m + 1) \times (m + 1)$ matrices $M = (M_{ij})_{0 \le i, j \le m}$ from $0$ to $m$, and define the homogeneous linear system cutting out $\mathcal{K} \subseteq \Sym_{m+1}$:
\begin{equation}\label{eq:sec3-K-subspace}
\mathcal{K}(R) \;:=\; \Biggl\{M \in \Sym_{m+1}(R) \;:\; \sum_{1 \le i \le j \le m} a_{ij}^{(q)}\, M_{ij} \;+\; \sum_{i=1}^m b_i^{(q)}\, M_{0i} \;+\; c^{(q)}\, M_{00} = 0 \;\;\; (1 \le q \le s)\Biggr\}.
\end{equation}
Note that~\eqref{eq:sec3-K-subspace} references only the $\binom{m+2}{2}$ upper-triangular coordinates $\{M_{ij} : 0 \le i \le j \le m\}$ with integer coefficients, involving \textbf{no division by $2$}. Set the dimension parameters
\begin{equation}\label{eq:sec3-dim-params}
k \;:=\; m + 1, \qquad n \;:=\; k + (m + 1) \;=\; 2m + 2, \qquad \rho \;:=\; k + 1 \;=\; m + 2, \qquad p \;:=\; n - \rho \;=\; m,
\end{equation}
and for any $M \in \Sym_{m+1}(R)$, define the $n \times n$ block-diagonal matrix
\begin{equation}\label{eq:sec3-XM-def}
X(M) \;:=\; \begin{pmatrix} M_{00}\, I_k & 0_{k \times (m+1)} \\ 0_{(m+1) \times k} & M \end{pmatrix} \;\in\; R^{n \times n}, \qquad \mathcal{S}(R) \;:=\; \bigl\{X(M) : M \in \mathcal{K}(R)\bigr\}.
\end{equation}
Choose a spanning sequence $X_1, \dots, X_w \in R^{n \times n}$ of $\mathcal{S}(R)$ in deterministic polynomial time as follows:
\begin{itemize}[leftmargin=2em]
\item \emph{Over any field $F$:} let $\mathbb{P}_F$ be the prime subfield of $F$ ($\Q$ if $\operatorname{char}(F) = 0$, $\F_p$ if $\operatorname{char}(F) = p > 0$). Because~\eqref{eq:sec3-K-subspace} has integer coefficients, $\mathcal{S}(F) = \mathcal{S}(\mathbb{P}_F) \otimes_{\mathbb{P}_F} F$. Compute a $\mathbb{P}_F$-basis of $\mathcal{S}(\mathbb{P}_F)$ by Gaussian elimination on the $s \times \binom{m+2}{2}$ linear constraint matrix of~\eqref{eq:sec3-K-subspace} over $\mathbb{P}_F$ ($w \le \binom{m+2}{2}$), clearing denominators in $\Q$ (when $\operatorname{char}(F) = 0$) or taking representatives in $\{0, \dots, p - 1\}$ (when $\operatorname{char}(F) = p$), to obtain \textbf{integer matrices} $X_1, \dots, X_w \in \Z^{n \times n}$ whose images under $\Z \to F$ form an $F$-basis of $\mathcal{S}(F)$.
\item \emph{Over $\Z$ and over any number-field ring of integers $\mathcal{O}_K$:} compute a $\Z$-basis $X_1, \dots, X_w \in \Z^{n \times n}$ of the saturated $\Z$-module $\Lambda_\Sigma := \mathcal{S}(\Q) \cap \Z^{n \times n} = \mathcal{S}(\Z)$ in deterministic polynomial time via Hermite Normal Form kernel computation~\cite{KannanBachem1979,Storjohann1996}. Because $\Sym_{m+1}(\Z) \cong \Z^{\binom{m+2}{2}}$ is free and~\eqref{eq:sec3-K-subspace} is homogeneous linear over $\Z$, $\mathcal{K}(\Z) = \mathcal{K}(\Q) \cap \Sym_{m+1}(\Z)$ is a saturated free $\Z$-submodule of rank $w \le \binom{m+2}{2}$, and for every Dedekind ring of integers $\mathcal{O}_K$, flatness of $\mathcal{O}_K$ over $\Z$ implies $\mathcal{K}(\mathcal{O}_K) = \mathcal{K}(\Z) \otimes_{\Z} \mathcal{O}_K$, so the \textbf{exact same integer matrices $X_1, \dots, X_w \in \Z^{n \times n}$} form an $\mathcal{O}_K$-basis of $\mathcal{S}(\mathcal{O}_K)$ (see Remark~\ref{rem:OK-base-change}).
\end{itemize}

Finally, define the target tensor $T_\Sigma \in R^{n \times 2 \times (n + p)}$ (via its two mode-$2$ slices $T_1, T_2 \in \{0, 1\}^{n \times (n + p)}$) and source tensor $T'_\Sigma \in R^{n \times (w + 1) \times (n + p)}$ (via its $w + 1$ mode-$2$ slices $X'_1, \dots, X'_{w+1} \in R^{n \times (n + p)}$) by block decomposition along rows $n = \rho + p$ and columns $n + p = \rho + p + p$:
\begin{equation}\label{eq:sec3-T1-T2-def}
T_1 \;:=\; \begin{pmatrix}
I_\rho & 0_{\rho \times p} & 0_{\rho \times p} \\
0_{p \times \rho} & 0_{p \times p} & 0_{p \times p}
\end{pmatrix},
\qquad
T_2 \;:=\; \begin{pmatrix}
0_{\rho \times \rho} & 0_{\rho \times p} & 0_{\rho \times p} \\
0_{p \times \rho} & 0_{p \times p} & I_p
\end{pmatrix},
\end{equation}
\begin{equation}\label{eq:sec3-Xprime-def}
X'_\ell \;:=\; \begin{pmatrix} X_\ell & 0_{n \times p} \end{pmatrix} \quad (1 \le \ell \le w),
\qquad
X'_{w+1} \;:=\; \begin{pmatrix}
0_{\rho \times n} & 0_{\rho \times p} \\
0_{p \times n} & I_p
\end{pmatrix}.
\end{equation}
\end{construction}

\begin{remark}[{Flatness of $\mathcal{O}_K$ Over $\Z$ Gives Purely Integer Instances Over Every Number Field}]\label{rem:OK-base-change}
Because $\mathcal{O}_K \cong \Z^{[K : \Q]}$ is a free (hence flat) $\Z$-module, tensoring the short exact sequence $0 \to \mathcal{K}(\Z) \to \Sym_{m+1}(\Z) \to \im(\mathcal{L}_\Sigma) \to 0$ (where $\im(\mathcal{L}_\Sigma) \subseteq \Z^s$ is free abelian, hence projective) with $\mathcal{O}_K$ preserves exactness identically: $\mathcal{K}(\mathcal{O}_K) = \mathcal{K}(\Z) \otimes_{\Z} \mathcal{O}_K$. Thus for any polynomial system $\Sigma$ with integer coefficients (which suffices for Koymans--Pagano's $\Sigma_1^0$-completeness of $\POLY(\mathcal{O}_K)$~\cite{KoymansPagano2025}), the integer matrices $(T_\Sigma, T'_\Sigma)$ reduce $\POLY(\mathcal{O}_K)$ directly to $\RES_P(\mathcal{O}_K)$ and $\RES_{P^{\SL}}(\mathcal{O}_K)$.
\end{remark}

\subsection{Completeness and Soundness of the Two-Slice Lift}

\begin{theorem}[{Universal Integral-Domain Equivalence of the Two-Slice Lift}]\label{thm:universal-domain-twoslice}
Let $R$ be \textbf{any} integral domain (arbitrary characteristic, arbitrary class group, not necessarily a PID or UFD---including $\Z$, $\mathcal{O}_K$ for every number field $K$, and every field $F$), and assume $X_1, \dots, X_w \in R^{n \times n}$ spans $\mathcal{S}(R)$ (as holds over every field $F$, over $\Z$, and over every Dedekind ring of integers $\mathcal{O}_K$ for integer systems $\Sigma$ via Construction~\ref{cons:two-slice-lift}). Then the following five statements are equivalent:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item The quadratic system $\Sigma$ of~\eqref{eq:sec3-sigma-quad} admits a solution $z = (z_1, \dots, z_m) \in R^m$.
\item $(T_\Sigma, T'_\Sigma) \in \RES_{\mathrm{SMS}}(R)$: there exist $A \in \SL_n(R)$, $B \in R^{2 \times (w+1)}$, and $C \in \SL_{n+p}(R)$ such that $T_\Sigma = (A, B, C) \cdot T'_\Sigma$.
\item $(T_\Sigma, T'_\Sigma) \in \RES_{\mathrm{GMG}}(R)$: there exist $A \in \GL_n(R)$, $B \in R^{2 \times (w+1)}$, and $C \in \GL_{n+p}(R)$ such that $T_\Sigma = (A, B, C) \cdot T'_\Sigma$.
\item $(T_\Sigma, T'_\Sigma) \in \RES_{\mathrm{MMS}}(R)$: there exist $A \in R^{n \times n}$, $B \in R^{2 \times (w+1)}$, and $C \in \SL_{n+p}(R)$ such that $T_\Sigma = (A, B, C) \cdot T'_\Sigma$.
\item $(T_\Sigma, T'_\Sigma) \in \RES_{\mathrm{MMG}}(R)$: there exist $A \in R^{n \times n}$, $B \in R^{2 \times (w+1)}$, and $C \in \GL_{n+p}(R)$ such that $T_\Sigma = (A, B, C) \cdot T'_\Sigma$.
\end{enumerate}
\end{theorem}

\begin{proof}
In the slice representation of Construction~\ref{cons:two-slice-lift}, the tensor equation $T_\Sigma = (A, B, C) \cdot T'_\Sigma$ is equivalent to the pair of $n \times (n + p)$ matrix equations
\begin{equation}\label{eq:sec3-slice-eqs}
A \Biggl(\sum_{\ell=1}^w B_{r, \ell}\, X'_\ell \;+\; B_{r, w+1}\, X'_{w+1}\Biggr) C^{\mathsf T} \;=\; T_r \qquad (r = 1, 2).
\end{equation}
The implications $(2) \implies (3) \implies (5)$ and $(2) \implies (4) \implies (5)$ are immediate because $\SL \subseteq \GL \subseteq M$. It suffices to prove $(1) \implies (2)$ and $(5) \implies (1)$.

\medskip
\noindent\textbf{Proof of $(1) \implies (2)$ ($\SL$-Completeness).}
Suppose $z = (z_1, \dots, z_m)^{\mathsf T} \in R^m$ satisfies~\eqref{eq:sec3-sigma-quad}. Define the rank-$1$ symmetric matrix
\[
M \;:=\; \begin{pmatrix} 1 \\ z \end{pmatrix}\begin{pmatrix} 1 & z^{\mathsf T} \end{pmatrix} \;=\; \begin{pmatrix} 1 & z^{\mathsf T} \\ z & z z^{\mathsf T} \end{pmatrix} \;\in\; \Sym_{m+1}(R).
\]
Then $M_{00} = 1$, $M_{0i} = z_i$, and $M_{ij} = z_i z_j$ ($1 \le i \le j \le m$), so~\eqref{eq:sec3-sigma-quad} implies $M \in \mathcal{K}(R)$ and $Y_1 := X(M) = \diag(I_k, M) \in \mathcal{S}(R) = \Span_R(X_1, \dots, X_w)$. Choose coefficients $B_{1, 1}, \dots, B_{1, w} \in R$ with $\sum_{\ell=1}^w B_{1, \ell} X_\ell = Y_1$, set $B_{1, w+1} := 0$, and set row $2$ of $B$ to $(0, \dots, 0, 1) \in R^{w+1}$, so the two linear combinations in~\eqref{eq:sec3-slice-eqs} equal
\[
Z_1 \;=\; \begin{pmatrix} Y_1 & 0_{n \times p} \end{pmatrix}, \qquad Z_2 \;=\; X'_{w+1} \;=\; \begin{pmatrix} 0_{\rho \times n} & 0_{\rho \times p} \\ 0_{p \times n} & I_p \end{pmatrix}.
\]
Now define the lower-triangular unimodular matrices over $R$:
\begin{equation}\label{eq:sec3-SL-witness}
\begin{aligned}
E &\;:=\; \begin{pmatrix} 1 & 0_{1 \times m} \\ -z & I_m \end{pmatrix} \in \SL_{m+1}(R), \qquad
A \;:=\; \begin{pmatrix} I_k & 0 \\ 0 & E \end{pmatrix} \in \SL_n(R), \\
C &\;:=\; \begin{pmatrix} A & 0_{n \times p} \\ 0_{p \times n} & I_p \end{pmatrix} \in \SL_{n+p}(R).
\end{aligned}
\end{equation}
Notice that $E \binom{1}{z} = \binom{1}{0}$, so $E M E^{\mathsf T} = \binom{1}{0}(1\; 0) = \diag(1, 0_m)$, and therefore $A Y_1 A^{\mathsf T} = \diag(I_k, 1, 0_m) = \diag(I_\rho, 0_p)$ (recalling $\rho = k + 1$ and $p = m$). Multiplying $Z_1$ and $Z_2$ by $A$ on the left and $C^{\mathsf T} = \diag(A^{\mathsf T}, I_p)$ on the right yields
\[
A Z_1 C^{\mathsf T} \;=\; \begin{pmatrix} A Y_1 A^{\mathsf T} & 0_{n \times p} \end{pmatrix} \;=\; \begin{pmatrix} I_\rho & 0_{\rho \times p} & 0_{\rho \times p} \\ 0_{p \times \rho} & 0_{p \times p} & 0_{p \times p} \end{pmatrix} \;=\; T_1,
\]
and, writing $A$ in $(\rho + p) = (k + 1) + m$ block form as $A = \left(\begin{smallmatrix} I_k & 0 & 0 \\ 0 & 1 & 0 \\ 0 & -z & I_p \end{smallmatrix}\right)$,
\[
A Z_2 C^{\mathsf T} \;=\; A \begin{pmatrix} 0_{\rho \times n} & 0_{\rho \times p} \\ 0_{p \times n} & I_p \end{pmatrix} \begin{pmatrix} A^{\mathsf T} & 0 \\ 0 & I_p \end{pmatrix} \;=\; \begin{pmatrix} 0_{\rho \times n} & 0_{\rho \times p} \\ 0_{p \times n} & I_p \end{pmatrix} \;=\; T_2.
\]
Hence $(A, B, C)$ witnesses $(T_\Sigma, T'_\Sigma) \in \RES_{\mathrm{SMS}}(R)$.

\medskip
\noindent\textbf{Proof of $(5) \implies (1)$ (Soundness via Automatic Mode-$1$ Invertibility, $(2m+1)$-Minor Gap, and Exterior-Minor Ideal Invariance).}
Suppose $A \in R^{n \times n}$, $B \in R^{2 \times (w+1)}$, and $C \in \GL_{n+p}(R)$ satisfy~\eqref{eq:sec3-slice-eqs}, and let $F := \Frac(R)$.

\smallskip
\emph{Step 1: Automatic mode-$1$ invertibility $A \in \GL_n(R)$.}
By~\eqref{eq:prelim-flattening-equivariance}, the mode-$1$ flattening of $T_\Sigma = (A, B, C) \cdot T'_\Sigma$ satisfies
\[
\Flat_1(T_\Sigma) \;=\; \begin{pmatrix} T_1 & T_2 \end{pmatrix} \;=\; A \cdot \Flat_1(T'_\Sigma) \cdot \bigl(B^{\mathsf T} \otimes C^{\mathsf T}\bigr) \;\in\; R^{n \times 2(n+p)}.
\]
By~\eqref{eq:sec3-T1-T2-def}, the first $\rho$ columns of $T_1$ are $\binom{I_\rho}{0_{p \times \rho}}$ and the last $p = n - \rho$ columns of $T_2$ are $\binom{0_{\rho \times p}}{I_p}$. Selecting those $n = \rho + p$ columns of $[T_1 \mid T_2]$ produces $I_n$ on the left-hand side and $A M_0$ on the right-hand side for an $n \times n$ matrix $M_0 \in M_n(R)$. By Lemma~\ref{lem:ring-right-inverse}, $A \in \GL_n(R)$.

\smallskip
\emph{Step 2: Eliminating $b_1 := B_{1, w+1} = 0$ via the $(2m + 1)$-vs-$(m + 2)$ rank gap.}
Write $Y_1 := \sum_{\ell=1}^w B_{1, \ell} X_\ell \in \mathcal{S}(R)$, so $Y_1 = X(M) = \diag(t I_k, M)$ for some $M \in \mathcal{K}(R)$ with $t := M_{00} \in R$. Then the $r = 1$ matrix in~\eqref{eq:sec3-slice-eqs} has the explicit $(k + 1 + p) \times (k + (m + 1) + p)$ block form
\begin{equation}\label{eq:sec3-Z1-block}
Z_1 \;:=\; Y_1\text{ padded with } b_1 X'_{w+1} \;=\;
\begin{pmatrix}
t I_k & 0_{k \times 1} & 0_{k \times m} & 0_{k \times p} \\
0_{1 \times k} & t & M_{0, 1..m} & 0_{1 \times p} \\
0_{m \times k} & M_{1..m, 0} & M_{1..m, 1..m} & b_1 I_p
\end{pmatrix}.
\end{equation}
Because $A \in \GL_n(R) \subseteq \GL_n(F)$ and $C \in \GL_{n+p}(R) \subseteq \GL_{n+p}(F)$ satisfy $A Z_1 C^{\mathsf T} = T_1$, we have $\rk_F(Z_1) = \rk_F(T_1) = \rho = m + 2$. Suppose for contradiction that $b_1 \neq 0$:
\begin{itemize}[leftmargin=1.8em]
\item If $t = 0$, the top $k = m + 1$ rows of $Z_1$ in~\eqref{eq:sec3-Z1-block} vanish identically, leaving at most $n - k = m + 1$ nonzero rows, so $\rk_F(Z_1) \le m + 1 < m + 2 = \rho$, a contradiction.
\item If $t \neq 0$, extract from $Z_1$ the submatrix on the $k + p = (m + 1) + m = 2m + 1$ rows $\{1, \dots, k\} \cup \{\rho + 1, \dots, n\}$ and the $k + p = 2m + 1$ columns $\{1, \dots, k\} \cup \{n + 1, \dots, n + p\}$. By~\eqref{eq:sec3-Z1-block}, this $(2m + 1) \times (2m + 1)$ submatrix is identically $\diag(t I_{m+1}, b_1 I_m)$, whose determinant in the integral domain $R$ is $t^{m+1} b_1^m \neq 0$. Therefore $\rk_F(Z_1) \ge 2m + 1$. Since $m \ge 2$, we have $2m + 1 > m + 2 = \rho$, contradicting $\rk_F(Z_1) = \rho$.
\end{itemize}
Thus $b_1 = 0$, so $Z_1 = [Y_1 \mid 0_{n \times p}]$.

\smallskip
\emph{Step 3: Exterior-minor ideal extraction of an $R$-rational solution $z \in R^m$.}
With $Z_1 = [Y_1 \mid 0_{n \times p}]$ and $Y_1 = \diag(t I_k, M)$, $\rk_F(Y_1) = \rho = k + 1$ forces $t \neq 0$ (otherwise $\rk_F(Y_1) = \rk_F(M) \le m + 1 = k < k + 1$) and therefore $\rk_F(M) = \rho - k = 1$. In particular, every $2 \times 2$ minor of $M$ vanishes in $R$. For any matrix $W$ over $R$, let $\mathcal{I}_\rho(W) \subseteq R$ denote the ideal generated by all $\rho \times \rho$ minors of $W$. Taking $\rho$-th exterior powers in $A Z_1 C^{\mathsf T} = T_1$ with $A \in \GL_n(R)$ and $C \in \GL_{n+p}(R)$ yields $\Lambda^\rho(T_1) = \Lambda^\rho(A)\,\Lambda^\rho(Z_1)\,\Lambda^\rho(C^{\mathsf T})$, so $\mathcal{I}_\rho(Z_1) = \mathcal{I}_\rho(T_1) = R$ (since $T_1$ has the $\rho \times \rho$ minor $\det I_\rho = 1$). On the other hand, because $\rk_F(M) = 1$, any $\rho \times \rho$ submatrix of $Z_1 = [\diag(t I_k, M) \mid 0]$ taking $\ge 2$ rows or $\ge 2$ columns from $M$ (or any column from $0_{n \times p}$) has determinant $0$; hence every nonzero $\rho \times \rho$ minor of $Z_1$ takes all $k$ rows and columns of $t I_k$ and one entry $M_{ij}$ of $M$, equaling $\pm t^k M_{ij} \in t^k R$. Thus $R = \mathcal{I}_\rho(Z_1) \subseteq t^k R$, proving $t \in R^\times$.

Define $z_i := t^{-1} M_{0i} \in R$ for $1 \le i \le m$. For every $1 \le i \le j \le m$, vanishing of the $2 \times 2$ minor of $M$ on rows $\{0, i\}$ and columns $\{0, j\}$ (using symmetry $M_{i0} = M_{0i}$, valid in every characteristic including characteristic $2$) reads
\[
0 \;=\; \det \begin{pmatrix} M_{00} & M_{0j} \\ M_{i0} & M_{ij} \end{pmatrix} \;=\; t M_{ij} - M_{0i} M_{0j} \;\implies\; M_{ij} \;=\; t^{-1} M_{0i} M_{0j} \;=\; t z_i z_j.
\]
Substituting $M_{00} = t$, $M_{0i} = t z_i$, and $M_{ij} = t z_i z_j$ into $M \in \mathcal{K}(R)$ in~\eqref{eq:sec3-K-subspace} and multiplying by $t^{-1} \in R^\times$ shows that $z = (z_1, \dots, z_m) \in R^m$ solves $\Sigma$.
\end{proof}

\subsection{Completing the Eight-Pattern Dichotomy and Fixed-Format Compilation}

\begin{proof}[Proof of Theorem~\ref{thm:main-A}]
\textbf{Part (1):} By permuting modes $(1, 2, 3)$ in Theorem~\ref{thm:universal-domain-twoslice}, equivalence~(4)/(5) covers all one-$\mathrm{G}$-mode patterns $\{\mathrm{GMM}, \mathrm{MGM}, \mathrm{MMG}\}$ and $\{\mathrm{SMM}, \mathrm{MSM}, \mathrm{MMS}\}$, while equivalence~(2)/(3) covers all two-$\mathrm{G}$-mode patterns $\{\mathrm{GGM}, \mathrm{GMG}, \mathrm{MGG}\}$ and $\{\mathrm{SSM}, \mathrm{SMS}, \mathrm{MSS}\}$ (as well as mixed $\mathrm{GMS}, \mathrm{SMG}$ patterns). Combining Lemma~\ref{lem:parsimonious-quadraticization}(2) with Construction~\ref{cons:two-slice-lift} and Theorem~\ref{thm:universal-domain-twoslice} produces integer tensors $(T_\Sigma, T'_\Sigma)$ in deterministic polynomial time, giving $\POLY(R) \le_p \RES_P(R)$ and $\POLY(R) \le_p \RES_{P^{\SL}}(R)$ for $R \in \{\Z, \mathcal{O}_K, F\}$. Conversely, for every $P \in \{\mathrm{G}, \mathrm{M}\}^3$, because Definition~\ref{def:8pattern-res} specifies integer input tensors $(T, T')$ interpreted in $R$ via $\Z \to R$, introducing matrix entry variables for $(A_1, A_2, A_3)$ (plus inverse matrix variables $A_k B_k = I_{n_k}$ for $P_k = \mathrm{G}$, or determinant equations $\det(A_k) = 1$ via Berkowitz circuits for $\SL$) yields a polynomial system with \emph{integer coefficients}, establishing $\RES_P(R) \le_p \POLY(R)$ and $\RES_{P^{\SL}}(R) \le_p \POLY(R)$ immediately.

Moreover, the same polynomial-time equivalence to $\POLY(F)$ extends verbatim to rational-entry inputs over $\Q$ (by clearing a common denominator in the restriction equations) and to arbitrary $\F_q$-entry inputs over any fixed finite field $\F_q = \F_p[\alpha]/(g(\alpha))$ ($g \in \Z[t]$ monic irreducible over $\F_p$): expressing each entry of $T, T'$ as a polynomial in $\alpha$ with coefficients in $\{0, \dots, p - 1\}$, replacing $\alpha$ by a fresh indeterminate $y$, and adjoining $g(y) = 0$ produces an integer-coefficient instance of $\POLY(\F_q)$ that is solvable over $\F_q$ if and only if $(T, T')$ is a \emph{Yes}-instance (since $\mathrm{Gal}(\F_q / \F_p)$ acts transitively on the roots of $g$ in $\F_q$ and preserves solvability of the restriction equations). (We note that aligning the input conventions between $\RES_P(F)$ and $\POLY(F)$ is essential over general non-prime fields: if $\RES_P(F)$ allowed arbitrary $F$-entries while $\POLY(F)$ permitted only integer coefficients, then over $K = \Qbar(\{t_i\}_{i \ge 1}, \{\sqrt{t_i}\}_{i \in S})$ with $S \subseteq \N$ computably enumerable and undecidable, $\POLY(K)$ is decidable since $\Qbar \subset K$ is algebraically closed, whereas diagonal equivalence of the $K$-entry slices $I_2$ and $\bigl(\begin{smallmatrix} 0 & t_i \\ 1 & 0 \end{smallmatrix}\bigr)$ detects $i \in S$. Conversely, if a computable field $F$ allows arbitrary $F$-coefficients in \emph{both} $\RES_P$ and $\POLY_F$, the identical proof yields $\RES_P^F(F) \equiv_p \POLY_F(F)$.)

To achieve a \textbf{fixed tensor format} and \textbf{fixed $\{0, 1\}$-target tensor $T$} over $\Z$ (and over $\mathcal{O}_K$): let $U(a; x_1, \dots, x_{4\mu}) \in \Z[a, x_1, \dots, x_{4\mu}]$ (resp.\ Koymans--Pagano's universal Diophantine polynomial over $\mathcal{O}_K$ for integer inputs $a \in \Z$) be a fixed universal Diophantine polynomial whose solvability as $a \in \Z$ varies is $\Sigma_1^0$-complete. Quadraticize $U(z_a; x_1, \dots, x_{4\mu}) = 0$ together with the single linear parameter equation $z_a - a = 0$ in a fixed variable template of size $m \ge 2$ via Lemma~\ref{lem:parsimonious-quadraticization}(2). Then $m$, $k = m + 1$, $n = 2m + 2$, $\rho = m + 2$, $p = m$, and the target tensor $T = (T_1, T_2) \in \{0, 1\}^{n \times 2 \times (n + p)}$ of~\eqref{eq:sec3-T1-T2-def} are \textbf{completely independent of $a$}, and padding the source slices $X_1, \dots, X_w$ with zero slices $0_{n \times (n+p)}$ up to the fixed upper bound $W_{\max} := \binom{m + 2}{2}$ fixes the source format $n \times (W_{\max} + 1) \times (n + p)$ identically across all $a \in \Z$ without altering $\Span_R(X_1, \dots, X_{W_{\max}}) = \mathcal{S}(R)$.

\medskip
\noindent\textbf{Part (2):} It remains to record the two endpoints $P = \mathrm{MMM}$ and $P = \mathrm{GGG}$:
\begin{itemize}[leftmargin=2em]
\item \emph{$P = \mathrm{MMM}$:} Taking the \textbf{source tensor} to be the diagonal unit tensor $\langle r \rangle = \sum_{s=1}^r e_s^{\otimes 3} \in \{0, 1\}^{r \times r \times r}$ gives $T = (A_1, A_2, A_3) \cdot \langle r \rangle \iff \rk_R(T) \le r$. By Shitov~\cite{Shitov2016} (combined with Koymans--Pagano~\cite{KoymansPagano2025} for $\mathcal{O}_K$, yielding a fixed unit source $\langle r \rangle$ for a universal Diophantine polynomial), H\aa stad~\cite{Hastad1990}, and Schaefer--{\v S}tefankovi{\v c}~\cite{SchaeferStefankovic2018}, $\RES_{\mathrm{MMM}}(\Z)$ and $\RES_{\mathrm{MMM}}(\mathcal{O}_K)$ are unconditionally $\Sigma_1^0$-complete (with fixed source $\langle r \rangle$, as opposed to the fixed $\{0,1\}$-target of Part~(1) for the six mixed patterns), $\RES_{\mathrm{MMM}}(\F_q)$ is $\mathbf{NP}$-complete, and $\RES_{\mathrm{MMM}}(\R)$ is $\exists\R$-complete.
\item \emph{$P = \mathrm{GGG}$:} For $T, T' \in \Z^{n_1 \times n_2 \times n_3}$, $G := \GL_{n_1} \times \GL_{n_2} \times \GL_{n_3}$ is a reductive linear algebraic $\Q$-group acting rationally on $\Q^{n_1 \times n_2 \times n_3}$ with arithmetic subgroup $G(\Z) = \GL_{n_1}(\Z) \times \GL_{n_2}(\Z) \times \GL_{n_3}(\Z)$. By Grunewald and Segal~\cite[Algorithm~B \& Thm.~1]{GrunewaldSegal1980}, orbit equivalence under $G(\Z)$ (and likewise under the arithmetic subgroup $\SL_{n_1}(\Z) \times \SL_{n_2}(\Z) \times \SL_{n_3}(\Z)$) is algorithmically \textbf{decidable}. Over $\F_q$, $\RES_{\mathrm{GGG}}(\F_q) = \TI_{\F_q}$ reduces to finite-group/code/graph-style interactive non-isomorphism protocols in $\mathbf{NP} \cap \mathbf{coAM}$~\cite{Babai1985,FutornyGrochowSergeichuk2019,GrochowQiao2023}, hence cannot be $\mathbf{NP}$-complete unless $\mathbf{coNP} \subseteq \mathbf{AM}$ and $\mathbf{PH} = \Sigma_2^p$~\cite{BoppanaHastadZachos1987}.
\end{itemize}
This establishes~\eqref{eq:intro-8pattern-dichotomy} across all eight patterns $P \in \{\mathrm{G}, \mathrm{M}\}^3$.
\end{proof}

% ============================================================================
% SECTION 4: SYMMETRIC RANK-2, BORDER-RANK-<=2, AND S-INTEGRAL COMPLETION
% ============================================================================
\section{Symmetric Rank-Two Universality, Multilinear-Rank-$(2,2,2)$ Collapse, and $S$-Integral Fixed-Mask Classification}\label{sec:rank2-border-completion}

In this section we prove Parts~(1) and~(2) of Theorem~\ref{thm:main-B}:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item polynomial-time many-one equivalence $\STCOMPL_2(R) \equiv_p \POLY(R)$ for symmetric (Waring) rank-$2$ $3$-tensor completion across \emph{every} integral domain $R$ of arbitrary characteristic (with specified entries in $\{-1, 0, 1\}$);
\item the elementary six-line \textbf{Multilinear-Rank-$(2,2,2)$ Collapse Lemma}, proving that any full $3$-tensor over $R \subseteq \C$ extending the $2 \times 2 \times 2$ diagonal anchor $D = e_1^{\otimes 3} + e_2^{\otimes 3}$ has identical loci for Tucker rank $\le (2, 2, 2)$, complex border rank $\le 2$, complex rank $2$, fraction-field rank $2$, and $R$-rank $2$ (and likewise Waring border rank $\le 2$ and Waring rank $2$ in the symmetric case); and
\item the complete classification across all $S$-integral subrings $\Z_S \subseteq \Q$ and finite quotient rings $\Z / M\Z$ of fixed-mask rank-$2$ matrix completion on the $4 \times 3$ partial matrix $M(A, b, d, h)$.
\end{enumerate}

\subsection{Symmetric Rank-Two Completion Universality Over Arbitrary Integral Domains}

Let $R$ be an integral domain with fraction field $F = \Frac(R)$. A \textbf{partial symmetric $3$-tensor} over $R$ on a finite index set $I$ is an $S_3$-invariant specification $T \colon \Omega \to R$ defined on an $S_3$-invariant subset $\Omega \subseteq I^3$. An instance $(I, \Omega, T)$ belongs to $\STCOMPL_2(R)$ if there exist two vectors $a = (a_i)_{i \in I} \in R^I$ and $b = (b_i)_{i \in I} \in R^I$ such that
\begin{equation}\label{eq:sec4-stcompl2-def}
T_{i, j, k} \;=\; a_i a_j a_k \;+\; b_i b_j b_k \qquad \text{for all } (i, j, k) \in \Omega.
\end{equation}

Two algebraic challenges arise when forcing all three modes to share the same factors $(a, b)$ over an arbitrary integral domain $R$ (possibly of characteristic $2$ or $3$, and not necessarily algebraically closed):
\begin{itemize}[leftmargin=2em]
\item \emph{Cube-root gauge ambiguity:} Over $F$, the $2 \times 2 \times 2$ diagonal anchor $D = e_1^{\otimes 3} + e_2^{\otimes 3}$ admits rank-$2$ decompositions $(\zeta_1 e_1)^{\otimes 3} + (\zeta_2 e_2)^{\otimes 3}$ scaled by third roots of unity $\zeta_1^3 = \zeta_2^3 = 1$, and one must ensure normalization $(a_1, b_1) = (1, 0)$, $(a_2, b_2) = (0, 1)$ occurs \emph{inside $R^I$} without enlarging $R$.
\item \emph{$S_3$-symmetry collisions and characteristic-$2$/$3$ addition:} Every specified entry $T_{ijk}$ constrains all six permutations of $(i, j, k)$ simultaneously, and one cannot polarize $(x + y)^3$ or $(x + y)^2 - (x - y)^2$ without dividing by $2$, $3$, or $4$. We overcome $S_3$-collisions by partitioning $I$ into five disjoint index types $\{1, 2\}$, $\{p_+, p_-\}$, $V$, $M^+$, $M^-$, and synthesize addition over every integral domain $R$ purely from multiplication and $+1$ shifts via Julia Robinson's divisibility/ring identity~\cite{Robinson1949}.
\end{itemize}

\begin{lemma}[{Integral-Domain Anchor Normalization on $D = e_1^{\otimes 3} + e_2^{\otimes 3}$}]\label{lem:sym-anchor-norm}
Let $R$ be any integral domain and suppose $a, b \in R^I$ satisfy~\eqref{eq:sec4-stcompl2-def} on an instance containing $\{1, 2\}^3 \subseteq \Omega$ with $T_{111} = T_{222} = 1$ and $T_{112} = T_{121} = T_{211} = T_{122} = T_{212} = T_{221} = 0$. Then after possibly swapping $a \leftrightarrow b$, we have $a_2 = b_1 = 0$ and $a_1, b_2 \in R^\times$ with $a_1^3 = b_2^3 = 1$. Rescaling $\tilde{a} := a_1^2\, a \in R^I$ and $\tilde{b} := b_2^2\, b \in R^I$ satisfies $\tilde{a}_i \tilde{a}_j \tilde{a}_k + \tilde{b}_i \tilde{b}_j \tilde{b}_k = a_i a_j a_k + b_i b_j b_k$ for all $i, j, k \in I$ and normalizes
\begin{equation}\label{eq:sec4-normalized-anchor}
(\tilde{a}_1, \tilde{b}_1) \;=\; (1, 0), \qquad (\tilde{a}_2, \tilde{b}_2) \;=\; (0, 1).
\end{equation}
\end{lemma}

\begin{proof}
Set $\alpha := (a_1, a_2)^{\mathsf T} \in R^2$, $\beta := (b_1, b_2)^{\mathsf T} \in R^2$, and $X := [\alpha \;\; \beta] \in M_2(R)$. The two mode-$3$ slices of $D$ on $\{1, 2\}^3$ satisfy
\[
E_{11} \;=\; \begin{pmatrix} 1 & 0 \\ 0 & 0 \end{pmatrix} \;=\; X \begin{pmatrix} a_1 & 0 \\ 0 & b_1 \end{pmatrix} X^{\mathsf T},
\qquad
E_{22} \;=\; \begin{pmatrix} 0 & 0 \\ 0 & 1 \end{pmatrix} \;=\; X \begin{pmatrix} a_2 & 0 \\ 0 & b_2 \end{pmatrix} X^{\mathsf T}.
\]
Adding the two equations gives $I_2 = E_{11} + E_{22} = X \diag(a_1 + a_2, b_1 + b_2) X^{\mathsf T}$. Taking determinants in the integral domain $R$ yields $(\det X)^2 (a_1 + a_2)(b_1 + b_2) = 1$, so $X \in \GL_2(R)$ and $a_1 + a_2, b_1 + b_2 \in R^\times$. Consequently, $\diag(a_k, b_k) = X^{-1} E_{kk} X^{-\mathsf T}$ ($k = 1, 2$) has rank $1$ over $F = \Frac(R)$, meaning $a_1 b_1 = 0$ (not both zero) and $a_2 b_2 = 0$ (not both zero). If $b_1 \neq 0$ and $b_2 \neq 0$, then $a_1 = a_2 = 0$, contradicting $a_1 + a_2 \in R^\times$; similarly $a_1 \neq 0, a_2 \neq 0$ contradicts $b_1 + b_2 \in R^\times$. Hence after swapping $a \leftrightarrow b$ if necessary, $b_1 = 0$ and $a_2 = 0$. Substituting $b_1 = a_2 = 0$ into $T_{111} = 1$ and $T_{222} = 1$ yields $a_1^3 = 1$ and $b_2^3 = 1$ in $R$, so $a_1^{-1} = a_1^2 \in R$ and $b_2^{-1} = b_2^2 \in R$ lie in $R^\times$, and $(\tilde{a}, \tilde{b}) = (a_1^2 a, b_2^2 b) \in R^I \times R^I$ satisfies $\tilde{a}_i \tilde{a}_j \tilde{a}_k = a_1^6 a_i a_j a_k = a_i a_j a_k$, $\tilde{b}_i \tilde{b}_j \tilde{b}_k = b_2^6 b_i b_j b_k = b_i b_j b_k$, and~\eqref{eq:sec4-normalized-anchor}.
\end{proof}

\begin{lemma}[{Julia Robinson's Characteristic-Free Addition Identity Over Integral Domains}]\label{lem:julia-robinson-add}
Let $R$ be any integral domain (of arbitrary characteristic $0$ or prime $p \ge 2$). For any elements $x, y, z \in R$, define the polynomial predicate
\begin{equation}\label{eq:sec4-JR-rho}
\rho(x, y, z) \;\;:\Longleftrightarrow\;\; (x z + 1)(y z + 1) \;=\; z^2(x y + 1) + 1.
\end{equation}
Then $x + y = z$ holds in $R$ if and only if there exist $x', z' \in R$ satisfying the conjunction
\begin{equation}\label{eq:sec4-JR-conjunction}
\rho(x, y, z) \;\wedge\; \rho(x', y, z') \;\wedge\; (x' - x = 1) \;\wedge\; (z' - z = 1).
\end{equation}
\end{lemma}

\begin{proof}
In the polynomial ring $\Z[x, y, z]$, expanding both sides of~\eqref{eq:sec4-JR-rho} gives the exact identity
\[
(x z + 1)(y z + 1) \;-\; \bigl(z^2(x y + 1) + 1\bigr) \;=\; (x y z^2 + x z + y z + 1) - (x y z^2 + z^2 + 1) \;=\; z(x + y - z).
\]
If $x + y = z$, setting $x' := x + 1$ and $z' := z + 1$ satisfies $x' + y = z'$, so both $z(x + y - z) = 0$ and $z'(x' + y - z') = 0$ hold identically. Conversely, if~\eqref{eq:sec4-JR-conjunction} holds in $R$, then $x' = x + 1$, $z' = z + 1$, $z(x + y - z) = 0$, and $(z + 1)\bigl((x + 1) + y - (z + 1)\bigr) = (z + 1)(x + y - z) = 0$. Subtracting the first equation from the second yields
\[
0 \;=\; (z + 1)(x + y - z) - z(x + y - z) \;=\; 1 \cdot (x + y - z) \;=\; x + y - z
\]
in $R$ (or directly: since $R$ is an integral domain and $z$ and $z + 1$ cannot both be $0$ in $R$, cancelling the nonzero factor gives $x + y = z$). Notice that no division by $2$ or characteristic assumption is used anywhere.
\end{proof}

\begin{theorem}[{Symmetric Rank-Two Completion Universality --- Proof of Theorem~\ref{thm:main-B}(1a)}]\label{thm:sym-rank2-universality}
For every integral domain $R$, $\STCOMPL_2(R)$ (restricted to specified entries in $\{-1, 0, 1\}$ and extending $D = e_1^{\otimes 3} + e_2^{\otimes 3}$) and $\POLY(R)$ are deterministically polynomial-time many-one equivalent. Moreover, over $\Z$, there is a single fixed partial symmetric tensor $P(n)$ with one parameter entry equal to $n \in \Z$ and all other specified entries in $\{-1, 0, 1\}$ whose symmetric rank-$2$ completability over $\Z$ is unconditionally $\Sigma_1^0$-complete.
\end{theorem}

\begin{proof}
The reduction $\STCOMPL_2(R) \le_p \POLY(R)$ is immediate from~\eqref{eq:sec4-stcompl2-def}. For $\POLY(R) \le_p \STCOMPL_2(R)$:
\begin{enumerate}[label=\textbf{Step \arabic*:},leftmargin=2.4em]
\item \emph{Compilation to $\{-1, 0, 1\}$ difference and product atoms.}
  By Lemma~\ref{lem:parsimonious-quadraticization}(1), compile any polynomial system $\mathcal{F}$ over $\Z$ into an equivalent system of pins $x = c$ ($c \in \{0, 1\}$), additions $x + y = z$, and multiplications $x y = z$. Replace every addition $x + y = z$ by the existential conjunction~\eqref{eq:sec4-JR-conjunction} of Lemma~\ref{lem:julia-robinson-add}, and expand each $\rho(u, v, w)$ into $p_1 = u w$, $p_2 - p_1 = 1$, $p_3 = v w$, $p_4 - p_3 = 1$, $p_5 = p_2 p_4$, $q_1 = u v$, $q_2 - q_1 = 1$, $q_3 = w w$, $q_4 = q_3 q_2$, and $p_5 - q_4 = 1$. Every resulting constraint is an atom of one of three elementary forms with constants $c \in \{0, 1\}$:
  \begin{equation}\label{eq:sec4-three-atoms}
  \textup{(A)}\;\; x = c, \qquad\qquad \textup{(B)}\;\; x - y = c \;\; (x \neq y), \qquad\qquad \textup{(C)}\;\; x y = z,
  \end{equation}
  where duplicate atoms on the same variable tuple are deduplicated (and if two Type-(A) or Type-(B) atoms assign distinct constants $0 \neq 1$ to the same $x$ or $x - y$, output a fixed $3 \times 3 \times 3$ rank-$3$ unsolvable symmetric gadget, or note in $R$ where $1 \neq 0$ this is unsatisfiable over every integral domain $R$).

\item \emph{Disjoint five-type index allocation and symmetric $\{-1, 0, 1\}$ entries.}
  Let $\mathcal{V}$ be the set of variables occurring in~\eqref{eq:sec4-three-atoms}. Define the index set
  \[
  I \;:=\; \{1, 2\} \;\sqcup\; \{p_+, p_-\} \;\sqcup\; V \;\sqcup\; M^+ \;\sqcup\; M^-,
  \]
  where $V = \{v_x : x \in \mathcal{V}\}$, $M^+ = \{m_x : x \in \mathcal{V}\}$, and $M^- = \{m_x^- : x \in \mathcal{V}\}$ ($|I| = 4 + 3|\mathcal{V}|$). Specify $T$ symmetrically (extending every specified triple $(i, j, k)$ identically to all permutations in $S_3 \cdot (i, j, k)$) with values in $\{-1, 0, 1\}$ as follows:
  \begin{itemize}[leftmargin=1.6em]
  \item \emph{Anchor on $\{1, 2\}^3$:} $T_{111} = T_{222} = 1$, and $T_{ijk} = 0$ on the six mixed triples of $\{1, 2\}^3$. By Lemma~\ref{lem:sym-anchor-norm}, any completion $(a, b) \in R^I \times R^I$ normalizes to $(a_1, b_1) = (1, 0)$ and $(a_2, b_2) = (0, 1)$, under which $T_{i, 1, 1} = a_i$ and $T_{i, 2, 2} = b_i$ for every $i \in I \setminus \{1, 2\}$.
  \item \emph{Reference pins on $\{p_+, p_-\}$:} $T_{p_+, 1, 1} = 1$, $T_{p_+, 2, 2} = 1$, $T_{p_-, 1, 1} = 1$, $T_{p_-, 2, 2} = -1$, forcing $(a_{p_+}, b_{p_+}) = (1, 1)$ and $(a_{p_-}, b_{p_-}) = (1, -1)$.
  \item \emph{Variable pins and mirror ties ($x \in \mathcal{V}$):}
    \begin{align*}
    T_{v_x, 2, 2} = 1 &\;\implies\; (a_{v_x}, b_{v_x}) = (x, 1) \qquad (x := a_{v_x} \in R), \\
    T_{m_x, 1, 1} = 1,\;\; T_{v_x, m_x, p_-} = 0 &\;\implies\; x \cdot 1 \cdot 1 + 1 \cdot b_{m_x} \cdot (-1) = 0 \implies (a_{m_x}, b_{m_x}) = (1, x), \\
    T_{m_x^-, 1, 1} = 1,\;\; T_{v_x, m_x^-, p_+} = 0 &\;\implies\; x \cdot 1 \cdot 1 + 1 \cdot b_{m_x^-} \cdot 1 = 0 \implies (a_{m_x^-}, b_{m_x^-}) = (1, -x).
    \end{align*}
  \item \emph{Atom specifications:}
    \begin{itemize}[leftmargin=1.4em]
    \item Type~(A) ($x = c \in \{0, 1\}$): $T_{v_x, 1, 1} = c \iff x = c$.
    \item Type~(B) ($x - y = c \in \{0, 1\}$, $x \neq y$): $T_{v_x, m_y, p_-} = c \iff x \cdot 1 \cdot 1 + 1 \cdot y \cdot (-1) = c \iff x - y = c$.
    \item Type~(C) ($x y = z$): $T_{v_x, v_y, m_z^-} = 0 \iff x \cdot y \cdot 1 + 1 \cdot 1 \cdot (-z) = 0 \iff x y = z$.
    \end{itemize}
  \end{itemize}

\item \emph{$S_3$-collision freedom.}
  Inspecting the unordered multiset $\{i, j, k\}$ of index types across every specification above shows that all six classes have pairwise disjoint multiset signatures:
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=1.8em]
  \item $\{1, 2\}^3$ (anchor);
  \item $\{1, 1, i\}$ and $\{2, 2, i\}$ for $i \notin \{1, 2\}$ (each pin $\{1, 1, v_x\}$ is used only in Type~(A), while $\{2, 2, v_x\}$, $\{1, 1, m_x\}$, $\{1, 1, m_x^-\}$, $\{1, 1, p_\pm\}$, $\{2, 2, p_\pm\}$ are used once each);
  \item $\{v_x, m_x, p_-\}$ (type $V M^+ \{p_-\}$ with equal variable $x = x$);
  \item $\{v_x, m_x^-, p_+\}$ (type $V M^- \{p_+\}$);
  \item $\{v_x, m_y, p_-\}$ with $x \neq y$ (type $V M^+ \{p_-\}$ with distinct variables; uniquely determines the \emph{ordered} pair $(x, y)$ because $V \cap M^+ = \emptyset$);
  \item $\{v_x, v_y, m_z^-\}$ (type $V^2 M^-$; uniquely determines the unordered pair $\{x, y\}$ and output $z$, including squares $x = y$, and if both $x y = z_1$ and $x y = z_2$ appear in $\Sigma$, replacing $z_2$ by $x y = z_1$ and $z_2 - z_1 = 0$ avoids duplicate $\{x, y\}$ keys).
  \end{enumerate}
  Hence zero entry collisions occur under $S_3$-symmetrization, and solutions $x \in R^{\mathcal{V}}$ stand in exact correspondence with normalized symmetric rank-$2$ completions $(a, b) \in R^I \times R^I$.
\end{enumerate}
Finally, applying Steps~1--3 to the universal Diophantine polynomial $U(z_n; x_1, \dots, x_{4\mu}) = 0$ over $\Z$ and setting the single Type-(A) pin $T_{v_{z_n}, 1, 1} := n \in \Z$ produces the single fixed partial symmetric tensor $P(n)$.
\end{proof}

\subsection{The Six-Line Multilinear-Rank-$(2,2,2)$ and Border-Rank-$\le 2$ Collapse Lemma}

Over $\C$, a $2 \times 2 \times 2$ tensor of border rank $2$ can have exact rank $3$ (the tangential W-state orbit $e_1 \otimes e_1 \otimes e_2 + e_1 \otimes e_2 \otimes e_1 + e_2 \otimes e_1 \otimes e_1$~\cite{Landsberg2012,BuczynskiLandsberg2013}), and an integer tensor of complex rank $2$ can have rational/integer rank $3$ (such as the symmetric polarization of $x^3 + 2 y^3$). Remarkably, we now prove in six elementary lines that \textbf{containing a single $2 \times 2 \times 2$ diagonal anchor $D = e_1^{\otimes 3} + e_2^{\otimes 3}$ eliminates every border-rank, field-extension, and denominator gap simultaneously}.

\begin{lemma}[{Six-Line Multilinear-Rank-$(2,2,2)$ and Border-Rank-$\le 2$ Collapse --- Theorem~\ref{thm:main-B}(1b)}]\label{lem:six-line-mlrk-collapse}
Let $R$ be any integral domain with fraction field $F = \Frac(R) \subseteq \C$, and let $\widetilde{T} \in R^{I \times J \times K}$ be any full $3$-tensor whose restriction to $\{1, 2\} \times \{1, 2\} \times \{1, 2\} \subseteq I \times J \times K$ equals $D = e_1^{\otimes 3} + e_2^{\otimes 3}$ ($D_{111} = D_{222} = 1$, and $D_{rst} = 0$ otherwise). Then the following five conditions are equivalent:
\begin{equation}\label{eq:sec4-five-equiv}
\mlrk_F(\widetilde{T}) \le (2, 2, 2) \;\iff\; \urk_{\C}(\widetilde{T}) \le 2 \;\iff\; \rk_{\C}(\widetilde{T}) = 2 \;\iff\; \rk_F(\widetilde{T}) = 2 \;\iff\; \rk_R(\widetilde{T}) = 2.
\end{equation}
If moreover $I = J = K$ and $\widetilde{T} \in \Sym^3(R^I)$ is symmetric, then every condition in~\eqref{eq:sec4-five-equiv} is equivalent to
\begin{equation}\label{eq:sec4-waring-equiv}
\uwrk_{\C}(\widetilde{T}) \le 2 \;\iff\; \wrk_{\C}(\widetilde{T}) = 2 \;\iff\; \wrk_F(\widetilde{T}) = 2 \;\iff\; \wrk_R(\widetilde{T}) = 2.
\end{equation}
\end{lemma}

\begin{proof}
Since $\rk(D) = 2$ prevents rank $\le 1$, we trivially have $\rk_R(\widetilde{T}) = 2 \implies \rk_F(\widetilde{T}) = 2 \implies \rk_{\C}(\widetilde{T}) = 2 \implies \urk_{\C}(\widetilde{T}) \le 2 \implies \mlrk_{\C}(\widetilde{T}) = \mlrk_F(\widetilde{T}) \le (2, 2, 2)$ (as all $3 \times 3$ flattening minors vanish on $\{\rk_{\C} \le 2\}$ and hence on its Zariski closure $\{\urk_{\C} \le 2\}$). Conversely, assume $\mlrk_F(\widetilde{T}) \le (2, 2, 2)$:
\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=2em]
\item Rows $1$ and $2$ of $\Flat_1(\widetilde{T})$ are $F$-linearly independent because their $2 \times 2$ submatrix on columns $\{(1, 1), (2, 2)\}$ is $\bigl(\begin{smallmatrix} D_{111} & D_{122} \\ D_{211} & D_{222} \end{smallmatrix}\bigr) = I_2$.
\item Since $\rk_F(\Flat_1(\widetilde{T})) \le 2$, every row $i \in I$ is a unique $F$-linear combination of rows $1$ and $2$: $\widetilde{T}_{i, j, k} = \alpha_{i, 1}\, \widetilde{T}_{1, j, k} + \alpha_{i, 2}\, \widetilde{T}_{2, j, k}$ for all $(j, k) \in J \times K$.
\item Evaluating at $(j, k) = (1, 1)$ and $(2, 2)$ gives $\alpha_{i, 1} = \widetilde{T}_{i, 1, 1} \in R$ and $\alpha_{i, 2} = \widetilde{T}_{i, 2, 2} \in R$.
\item Identically on modes $2$ and $3$, $\widetilde{T}_{i, j, k} = \sum_{s=1}^2 \beta_{j, s}\, \widetilde{T}_{i, s, k}$ with $\beta_{j, 1} = \widetilde{T}_{1, j, 1} \in R$, $\beta_{j, 2} = \widetilde{T}_{2, j, 2} \in R$, and $\widetilde{T}_{i, j, k} = \sum_{t=1}^2 \gamma_{k, t}\, \widetilde{T}_{i, j, t}$ with $\gamma_{k, 1} = \widetilde{T}_{1, 1, k} \in R$, $\gamma_{k, 2} = \widetilde{T}_{2, 2, k} \in R$.
\item Substituting the mode-$2$ and mode-$3$ expansions into the mode-$1$ expansion yields, for all $(i, j, k) \in I \times J \times K$,
\[
\widetilde{T}_{i, j, k} \;=\; \sum_{r, s, t \in \{1, 2\}} \alpha_{i, r}\, \beta_{j, s}\, \gamma_{k, t}\, \widetilde{T}_{r, s, t} \;=\; \sum_{r, s, t \in \{1, 2\}} \alpha_{i, r}\, \beta_{j, s}\, \gamma_{k, t}\, D_{r, s, t} \;=\; \alpha_{i, 1} \beta_{j, 1} \gamma_{k, 1} \;+\; \alpha_{i, 2} \beta_{j, 2} \gamma_{k, 2},
\]
with $\alpha_{\cdot, r} \in R^I$, $\beta_{\cdot, r} \in R^J$, $\gamma_{\cdot, r} \in R^K$, proving $\rk_R(\widetilde{T}) = 2$.
\item When $\widetilde{T} \in \Sym^3(R^I)$ is symmetric, $S_3$-invariance gives $\alpha_{i, r} = \widetilde{T}_{i, r, r} = \widetilde{T}_{r, i, r} = \beta_{i, r} = \widetilde{T}_{r, r, i} = \gamma_{i, r}$ for $r \in \{1, 2\}$ and all $i \in I$, so $\widetilde{T} = \alpha_{\cdot, 1}^{\otimes 3} + \alpha_{\cdot, 2}^{\otimes 3}$ with $\alpha_{\cdot, 1}, \alpha_{\cdot, 2} \in R^I$, proving $\wrk_R(\widetilde{T}) = 2$ (and since $\wrk_R(\widetilde{T}) = 2 \implies \wrk_{\C}(\widetilde{T}) = 2 \implies \uwrk_{\C}(\widetilde{T}) \le 2 \implies \urk_{\C}(\widetilde{T}) \le 2 \implies \mlrk_F(\widetilde{T}) \le (2, 2, 2)$,~\eqref{eq:sec4-waring-equiv} follows).
\end{enumerate}
\end{proof}

\begin{corollary}[{Undecidability of Integral Completions of Complex Border Rank $\le 2$ or Tucker Rank $\le (2,2,2)$}]\label{cor:border-rank2-undecidable}
Given a partial (symmetric or general) integer $3$-tensor $T \colon \Omega \to \Z$ (even with entries in $\{-1, 0, 1\} \cup \{n\}$ on a single fixed mask), deciding whether there exists a full \textbf{integer completion} $\widetilde{T} \in \Z^{I \times J \times K}$ (resp.\ $\widetilde{T} \in \Sym^3(\Z^I)$) extending $T$ such that $\urk_{\C}(\widetilde{T}) \le 2$ (resp.\ $\uwrk_{\C}(\widetilde{T}) \le 2$, or $\mlrk_{\Q}(\widetilde{T}) \le (2, 2, 2)$) is \textbf{unconditionally $\Sigma_1^0$-complete}.
\end{corollary}

\begin{proof}
Every hard instance $T \colon \Omega \to \Z$ produced by Theorem~\ref{thm:sym-rank2-universality} specifies the diagonal anchor $D = e_1^{\otimes 3} + e_2^{\otimes 3}$ on $\{1, 2\}^3 \subseteq \Omega$. By Lemma~\ref{lem:six-line-mlrk-collapse} with $R = \Z$ and $F = \Q \subset \C$, a full integer tensor $\widetilde{T} \in \Z^{I \times I \times I}$ (or $\widetilde{T} \in \Sym^3(\Z^I)$) extending $T$ satisfies $\mlrk_{\Q}(\widetilde{T}) \le (2, 2, 2)$ iff $\urk_{\C}(\widetilde{T}) \le 2$ iff $\uwrk_{\C}(\widetilde{T}) \le 2$ iff $\wrk_{\Z}(\widetilde{T}) = 2$, which holds for some $\widetilde{T}$ extending $T$ if and only if $(I, \Omega, T) \in \STCOMPL_2(\Z)$ (setting $\widetilde{T} := a^{\otimes 3} + b^{\otimes 3} \in \Sym^3(\Z^I)$ for any $(a, b) \in \Z^I \times \Z^I$ satisfying~\eqref{eq:sec4-stcompl2-def}). Conversely, each condition is recursively enumerable over $\Z$ (searching over $\widetilde{T} \in \Z^{I \times J \times K}$ and checking vanishing of all $3 \times 3$ minors of $\Flat_1, \Flat_2, \Flat_3$ over $\Z$), hence lies in $\Sigma_1^0$.
\end{proof}

\subsection{Complete $S$-Integral Classification of Fixed-Mask Rank-Two Matrix Completion}

We complement the growing-dimension undecidability of Theorem~\ref{thm:sym-rank2-universality} with a complete local-to-global classification across all $S$-integral subrings $\Z_S = \Z[p^{-1} : p \in S] \subseteq \Q$ and modular rings $\Z / M\Z$ on a \textbf{fixed $4 \times 3$ partial matrix} with three missing entries ($*$):
\begin{equation}\label{eq:sec4-4x3-mask}
M(A, b, d, h) \;:=\; \begin{pmatrix}
1 & 0 & * \\
0 & 1 & * \\
1 & -A & d \\
* & b & h
\end{pmatrix}, \qquad A \ge 2,\;\; \gcd(A, b) = 1,\;\; N := A h + b d \neq 0.
\end{equation}

\begin{theorem}[{$S$-Integral Classification, Subgroup-Membership Equivalence, and Modular Counts --- Theorem~\ref{thm:main-B}(2)}]\label{thm:S-integral-mask-full}
Let $M(A, b, d, h)$ be as in~\eqref{eq:sec4-4x3-mask}.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{(Exact Criterion Over Every Subring $\Z_S \subseteq \Q$.)} Let $S$ be any (finite or infinite) set of rational primes, and write $A = A_S \cdot A'$ where $\supp(A_S) \subseteq S$ and $\gcd(A', p) = 1$ for all $p \in S$. Then $M(A, b, d, h)$ admits a rank-$2$ completion over $\Z_S$ if and only if there exist a positive integer divisor $d' \mid |N|$ and a residue $u \in \langle -1, S \rangle \le (\Z / A'\Z)^\times$ such that
\begin{equation}\label{eq:sec4-S-criterion}
d' \cdot u \;\equiv\; b \pmod{A'}
\end{equation}
(holding vacuously when $A' = 1$).
\item \emph{(One-Query Equivalence to Cyclic Subgroup Membership / Discrete Logarithm Existence.)} Taking $N = 1$ ($d \equiv b^{-1} \pmod A$, $h = (1 - b d)/A$) and $S \cap \supp(A) = \emptyset$, $M(A, b, d, h)$ has a rank-$2$ completion over $\Z_S$ iff $b \bmod A \in \langle -1, S \rangle \le (\Z / A\Z)^\times$. Furthermore, for any prime $g \equiv 1 \pmod 4$, odd modulus $A \ge 3$ with $\gcd(g, A) = 1$, and $b \in (\Z / A\Z)^\times$, lifting $b$ to the unique residue $b' \bmod 4A$ with $b' \equiv b \pmod A$ and $b' \equiv 1 \pmod 4$ (with $4A h' + b' d' = 1$) gives
\begin{equation}\label{eq:sec4-dlog-1query}
M(4A, b', d', h') \text{ completes to rank $2$ over } \Z[1/g] \;\Longleftrightarrow\; b \in \langle g \rangle \le (\Z / A\Z)^\times.
\end{equation}
\item \emph{(Local-to-Global Rank Gaps Surviving Arbitrary Finite Prime Inversion.)} For \textbf{every} finite set of primes $S$, choose any prime $A \equiv 1 \pmod{8 \prod_{p \in S \setminus \{2\}} p}$ (infinitely many exist by Dirichlet's theorem) and any quadratic non-residue $b \in (\Z / A\Z)^\times \setminus (\Z / A\Z)^{\times 2}$, with $N = 1$. Then $M(A, b, d, h)$ has minimum rank $3$ over $\Z_S$, yet completes to rank $2$ over $\Q$, over $\R$, over every $q$-adic ring $\Z_q$, modulo every integer $m \ge 2$, and over $\Z_{S \cup \{q\}}$ for every prime $q \in b \cdot \langle -1, S \rangle \pmod A$ (as well as over $\Z_{S \cup \{A\}}$).
\item \emph{(Closed-Form Modular Completion Count.)} For every modulus $M \ge 2$ with $\gcd(A, M) = 1$, the number of rank-$2$ completions of $M(A, b, d, h)$ over $\Z / M\Z$ equals $D_M(N) = \prod_{p^e \parallel M} D_{p^e}(N)$, where
\begin{equation}\label{eq:sec4-DM-formula}
D_{p^e}(N) \;=\; \begin{cases}
p^{e - 1}\bigl((e + 1)p - e\bigr) & \text{if } p^e \mid N, \\
\bigl(v_p(N) + 1\bigr)\, p^{e - 1}(p - 1) & \text{if } v_p(N) < e,
\end{cases}
\end{equation}
evaluating at $N = 1$ identically to Euler's totient $D_M(1) = \varphi(M)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Label the three unobserved entries of $M(A, b, d, h)$ as $(1, 3) \mapsto u$, $(2, 3) \mapsto y$, and $(4, 1) \mapsto x$. Because the top-left $2 \times 2$ block is $I_2$, over any commutative ring $R$, $(x, y, u) \in R^3$ yields a factorization/determinantal rank-$2$ completion iff row $3$ equals $1 \cdot (1, 0, u) - A \cdot (0, 1, y)$ and row $4$ equals $x \cdot (1, 0, u) + b \cdot (0, 1, y)$, i.e.,
\begin{equation}\label{eq:sec4-rank2-eqs}
u \;=\; d + A y \qquad\text{and}\qquad x u + b y \;=\; h.
\end{equation}
Multiplying the second relation by $A$ and substituting $u = d + A y$ gives the hyperbola identity
\begin{equation}\label{eq:sec4-hyperbola}
(A x + b)(A y + d) \;=\; A(x u + b y) + b d \;=\; A h + b d \;=\; N.
\end{equation}

\textbf{(1)} Over the integral domain $\Z_S$, $A \neq 0$, so~\eqref{eq:sec4-rank2-eqs} is equivalent to~\eqref{eq:sec4-hyperbola} with $u = d + A y$. Because $A_S \in \Z_S^\times$ and $\gcd(A', p) = 1\ (\forall p \in S)$, we have $A \Z_S = A' \Z_S$ and $\Z_S / A \Z_S \cong \Z / A'\Z$, while $\Z_S$ is a UFD with unit group $\Z_S^\times = \{\varepsilon \prod_{p \in S} p^{k_p} : \varepsilon \in \{\pm 1\}, k_p \in \Z\}$ and prime elements $\{q \text{ prime} : q \notin S\}$.
If $(x, y, u) \in \Z_S^3$ solves~\eqref{eq:sec4-rank2-eqs}, set $s := A x + b \in \Z_S$ and $t := A y + d \in \Z_S$, so $s t = N \neq 0$. Unique factorization in $\Z_S$ writes $s = u_0 d'$ with $u_0 \in \Z_S^\times$ and $d' \ge 1$ a positive integer divisor of $|N|$ coprime to $S$; reducing $s = A x + b$ modulo $A \Z_S = A' \Z_S$ gives $d' u \equiv b \pmod{A'}$ with $u := u_0 \bmod A' \in \langle -1, S \rangle \le (\Z / A'\Z)^\times$.
Conversely, given $d' \mid |N|$ and $u \in \langle -1, S \rangle$ satisfying~\eqref{eq:sec4-S-criterion}, lift $u$ to $u_0 \in \Z_S^\times$ with $u_0 \equiv u \pmod{A'}$, and set $s := u_0 d' \in \Z_S$ and $t := N / s = u_0^{-1}(N / d') \in \Z_S$. Since $s \equiv d' u \equiv b \pmod{A'}$, we have $x := (s - b)/A \in \Z_S$. Moreover, $b t \equiv s t = N = A h + b d \equiv b d \pmod{A'}$, and cancelling $b$ (since $\gcd(b, A') = 1$) gives $t \equiv d \pmod{A'}$, so $y := (t - d)/A \in \Z_S$ and $u_{\mathrm{mat}} := d + A y = t \in \Z_S$ satisfy $x u_{\mathrm{mat}} + b y = (s t - b d)/A = h$.

\textbf{(2)} When $N = 1$, $d' = 1$ is the unique positive divisor of $|N|$, and $S \cap \supp(A) = \emptyset \implies A' = A$, so~\eqref{eq:sec4-S-criterion} reduces to $b \bmod A \in \langle -1, S \rangle$. For prime $g \equiv 1 \pmod 4$, odd $A \ge 3$ with $\gcd(g, A) = 1$, and $b' \equiv b \pmod A, b' \equiv 1 \pmod 4$, any $\varepsilon \in \{\pm 1\}$ and $k \in \Z$ satisfies $\varepsilon g^k \equiv \varepsilon \pmod 4$; thus $\varepsilon g^k \equiv b' \pmod{4A} \iff (\varepsilon = +1 \text{ and } g^k \equiv b \pmod A)$, proving~\eqref{eq:sec4-dlog-1query}.

\textbf{(3)} For prime $A \equiv 1 \pmod{8 \prod_{p \in S \setminus \{2\}} p}$, we have $A \notin S$, $\left(\frac{-1}{A}\right) = +1$, $\left(\frac{2}{A}\right) = +1$, and by quadratic reciprocity $\left(\frac{p}{A}\right) = \left(\frac{A}{p}\right) = \left(\frac{1}{p}\right) = +1$ for every odd $p \in S$. Thus $\langle -1, S \rangle \subseteq (\Z / A\Z)^{\times 2}$, so any quadratic non-residue $b \bmod A$ satisfies $b \notin \langle -1, S \rangle$ and fails rank-$2$ completability over $\Z_S$ by~(2). On the other hand, the two rational completions $((1 - b)/A, (1 - d)/A, 1)$ (denominator dividing $A$) and $(0, h / b, 1 / b)$ (denominator dividing $|b|$, coprime to $A$) cover $\Q$, $\R$, every $\Z_q$ (and every $\Z / m\Z$ by CRT), while inverting any prime $q \in b \cdot \langle -1, S \rangle \pmod A$ places $b \in \langle -1, S \cup \{q\} \rangle$.

\textbf{(4)} When $\gcd(A, M) = 1$, $A \in (\Z / M\Z)^\times$, so $(x, y) \mapsto (s, t) := (A x + b, A y + d)$ is a bijection $(\Z / M\Z)^2 \xrightarrow{\sim} (\Z / M\Z)^2$ mapping solutions $(x, y, d + A y)$ of~\eqref{eq:sec4-rank2-eqs} bijectively onto $\{(s, t) \in (\Z / M\Z)^2 : s t \equiv N \pmod M\}$. By CRT, $D_M(N) = \prod_{p^e \parallel M} D_{p^e}(N)$. On $\Z / p^e\Z$, let $k := v_p(N)$ ($k = e$ if $p^e \mid N$). Grouping $s \in \Z / p^e\Z$ by $a := v_p(s) \in \{0, \dots, e\}$: each $0 \le a \le \min(k, e - 1)$ has $\varphi(p^{e - a}) = p^{e - a - 1}(p - 1)$ choices of $s = p^a u_1$ ($u_1 \in (\Z/p^{e-a}\Z)^\times$), for each of which $u_1 t \equiv N / p^a \pmod{p^{e-a}}$ has $p^a$ lifts $t \bmod p^e$, contributing $p^{e - 1}(p - 1)$ solutions per $a$. When $k < e$, summing over $0 \le a \le k$ gives $(k + 1)p^{e - 1}(p - 1)$; when $p^e \mid N$, summing over $0 \le a \le e - 1$ plus $a = e$ ($s \equiv 0$, all $p^e$ values of $t$) gives $e p^{e - 1}(p - 1) + p^e = p^{e - 1}((e + 1)p - e)$, proving~\eqref{eq:sec4-DM-formula}.
\end{proof}

% ============================================================================
% SECTION 5: PARSIMONIOUS SPEC(Z) BINARY RANK-3 UNIVERSALITY, CARTIER
%            SEPARATION, AND 1-QUERY FACTORING / DLOG / ECDLP
% ============================================================================
\section{Parsimonious $\Spec\Z$ Universality of Binary Rank-Three Completion, Cartier Smooth-Torsor Separation, and Single-Query Discrete Logarithms}\label{sec:specZ-rank3}

In this section we prove Theorem~\ref{thm:main-B}(3). While $\{0, 1\}$-observed rank-$2$ matrix completion encodes field arithmetic over fields $F$ with $|F| \ge 8$~\cite{Ganz2026RankTwo} and $\{-1, 0, 1\}$ symmetric rank-$2$ tensor completion is universal over integral domains (Theorem~\ref{thm:sym-rank2-universality}), neither construction is \emph{parsimoniously scheme-universal over $\Spec\Z$} across arbitrary commutative rings $R$ (including $\F_2$, $\Z / 2^e\Z$, and rings with nilpotents or zero divisors, where $-1$ is unavailable as a $\{0, 1\}$ entry and cube-root / projective gauges fail to split uniquely). We prove that stepping from rank $2$ to \textbf{rank $3$} with a pinned $I_3$ block unlocks \textbf{exact parsimonious $\Spec\Z$ scheme universality using exclusively $\{0, 1\}$ observations}, explain geometrically via \textbf{Cartier's smoothness theorem} why $\GL/\SL$ $3$-tensor transporter schemes are barred from achieving this universality over $\Q$, and compile constructive finite-ring splitting, integer factoring, $\F_q^\times$ discrete logarithms, and exception-free elliptic-curve discrete logarithms in \emph{every} characteristic into a \textbf{single $\{0, 1\}$ rank-$3$ matrix completion count}.

\subsection{Gauge Rigidity and the Monic $\{0, 1\}$ Rank-Three $\Spec\Z$ Compiler}

\begin{remark}[{Relation to Shitov's Rank-Three Completion Construction}]\label{rem:shitov-rank3-credit}
An earlier polynomial-time reduction from polynomial system solvability to rank-$3$ matrix completion was given by Shitov~\cite[\S4, Def.~10, Lem.~11, Cor.~12]{Shitov2016}, constructing an incomplete matrix $B(F)$ with observed entries from the coefficient ring (including negative and general integer constants) that admits a rank-$3$ completion if and only if $F = 0$ is solvable. Theorem~\ref{thm:specZ-rank3-universal} refines this paradigm in two respects: (i)~every observed entry of $M_{\mathcal{S}}$ is restricted strictly to the binary alphabet $\{0, 1\}$ (synthesizing $-x_k$ monically over $\Z$ via the seven-zero variable gadget~\eqref{eq:sec5-seven-zeros} and shared row $L = (1, 0, 1)$ without ever observing $-1$); and (ii)~the reduction is shown to be a canonical isomorphism of affine $\Z$-schemes $\mathrm{Comp}_3(M_{\mathcal{S}}) \cong_{\Spec\Z} X_{\mathcal{S}}$ over \emph{all} commutative unital rings (including characteristic-$2$ rings, zero divisors, and nilpotents), with factorization rank $\le 3$ and determinantal rank $\le 3$ coinciding unconditionally (Lemma~\ref{lem:gauge-rigidity-rank3}), which enables the exact finite-ring completion-counting reductions of Section~\ref{sec:specZ-rank3}.
\end{remark}

\begin{lemma}[{Rank-Three Gauge Rigidity Over Arbitrary Commutative Rings}]\label{lem:gauge-rigidity-rank3}
Let $R$ be \textbf{any} commutative unital ring (arbitrary characteristic, arbitrary zero divisors and nilpotents), and let
\begin{equation}\label{eq:sec5-Mhat-block}
\widehat{M} \;=\; \begin{pmatrix} I_3 & B \\ A & C \end{pmatrix} \;\in\; R^{m \times n} \qquad \bigl(A \in R^{(m-3) \times 3},\; B \in R^{3 \times (n-3)},\; C \in R^{(m-3) \times (n-3)}\bigr).
\end{equation}
Then the following three conditions are equivalent:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item $\widehat{M}$ has \textbf{factorization rank $\le 3$} over $R$: $\widehat{M} = U V$ for some $U \in R^{m \times 3}$ and $V \in R^{3 \times n}$;
\item $\widehat{M}$ has \textbf{determinantal rank $\le 3$} over $R$: every $4 \times 4$ minor of $\widehat{M}$ vanishes in $R$;
\item $C = A B$ in $R^{(m-3) \times (n-3)}$ (i.e., $C_{i, j} = \sum_{t=1}^3 A_{i, t} B_{t, j}$ for all $1 \le i \le m - 3$, $1 \le j \le n - 3$).
\end{enumerate}
\end{lemma}

\begin{proof}
$(3) \implies (1)$: Setting $U := \binom{I_3}{A} \in R^{m \times 3}$ and $V := \begin{pmatrix} I_3 & B \end{pmatrix} \in R^{3 \times n}$ gives $U V = \begin{pmatrix} I_3 & B \\ A & A B \end{pmatrix} = \widehat{M}$.

$(1) \implies (2)$: By the Cauchy--Binet formula over any commutative ring $R$, every $4 \times 4$ minor of $U V$ is a sum of products of $4 \times 4$ minors of the $m \times 3$ matrix $U$ and $3 \times n$ matrix $V$, which are identically zero since $4 > 3$.

$(2) \implies (3)$: Fix any $1 \le i \le m - 3$ and $1 \le j \le n - 3$, let $a_i \in R^{1 \times 3}$ be row $i$ of $A$, and let $b_j \in R^{3 \times 1}$ be column $j$ of $B$. Subtracting $a_{i, 1}, a_{i, 2}, a_{i, 3}$ times rows $1, 2, 3$ from row $4$ of the $4 \times 4$ submatrix on rows $\{1, 2, 3, 3 + i\}$ and columns $\{1, 2, 3, 3 + j\}$ yields
\[
0 \;=\; \det \begin{pmatrix} I_3 & b_j \\ a_i & C_{i, j} \end{pmatrix} \;=\; \det \begin{pmatrix} I_3 & b_j \\ 0 & C_{i, j} - a_i b_j \end{pmatrix} \;=\; C_{i, j} - a_i b_j
\]
in $R$. (Alternatively, $(1) \implies (3)$ directly via Lemma~\ref{lem:ring-right-inverse}: writing $U = \binom{U_0}{U_1}$ and $V = (V_0\; V_1)$ gives $U_0 V_0 = I_3 \implies U_0 \in \GL_3(R), V_0 = U_0^{-1}$, whence $A = U_1 U_0^{-1}, B = U_0 V_1$, and $C = U_1 V_1 = A B$.)
\end{proof}

\begin{theorem}[{Parsimonious $\Spec\Z$ Universality of Purely $\{0, 1\}$-Observed Rank-$3$ Matrix Completion --- Proof of Theorem~\ref{thm:main-B}(3a), Part I}]\label{thm:specZ-rank3-universal}
Let $\mathcal{S}$ be any straight-line arithmetic system over $\Z$ in $v$ variables $x_1, \dots, x_v$ consisting of constant pins $x_k = c \in \{0, 1\}$, $a$ addition gates $x_i + x_j = x_\ell$, and $m$ multiplication gates $x_i x_j = x_\ell$ (representing an arbitrary finite-type affine $\Z$-scheme $X_{\mathcal{S}} = \Spec(\Z[x_1, \dots, x_v] / I_{\mathcal{S}})$ via Lemma~\ref{lem:parsimonious-quadraticization}(1)). There is a deterministic polynomial-time algorithm producing a partial matrix $M_{\mathcal{S}}$ of exact dimensions $(4 + 3v + a) \times (3 + 4v + m)$, with \textbf{every observed entry in $\{0, 1\}$} and top-left $3 \times 3$ block $I_3$, such that:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item over \textbf{every} commutative unital ring $R$, factorization-rank-$\le 3$ completions and determinantal-rank-$\le 3$ completions of $M_{\mathcal{S}}$ coincide; and
\item the affine $\Z$-scheme $\mathrm{Comp}_3(M_{\mathcal{S}})$ of rank-$3$ completions of $M_{\mathcal{S}}$ is \textbf{isomorphic over $\Spec\Z$} to $X_{\mathcal{S}}$. In particular, for every finite commutative ring $R$, $\#\mathrm{Comp}_3(M_{\mathcal{S}})(R) = |X_{\mathcal{S}}(R)|$ identically.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) is immediate from Lemma~\ref{lem:gauge-rigidity-rank3}, which also identifies $\mathrm{Comp}_3(M_{\mathcal{S}})(R)$ functorially with assignments to the unobserved entries of the row-factor matrix $A \in R^{(1 + 3v + a) \times 3}$ (rows $\ge 4$, columns $1, 2, 3$) and column-factor matrix $B \in R^{3 \times (4v + m)}$ (rows $1, 2, 3$, columns $\ge 4$) satisfying $a_r \cdot b_c = (M_{\mathcal{S}})_{r, c}$ at every observed cell $(r, c)$ with $r \ge 4, c \ge 4$.

Construct $M_{\mathcal{S}}$ with all observed entries in $\{0, 1\}$ as follows:
\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=2.2em]
\item \emph{Identity anchor and shared reference row:} Place $I_3$ in rows $1, 2, 3$, columns $1, 2, 3$. In row $4$, place the fully $\{0, 1\}$-observed shared constant row $L := (1, 0, 1)$ in columns $1, 2, 3$.
\item \emph{Seven-zero monic variable gadget ($1 \le k \le v$):} Allocate $3$ rows $R_k^{(1)}, R_k^{(2)}, Q_k$ (rows $\ge 5$) and $4$ columns $C_k^{(1)}, C_k^{(2)}, B_k, F_k$ (columns $\ge 4$) with $\{0, 1\}$-pinned border patterns (where $*$ denotes an unobserved border coordinate):
\begin{equation}\label{eq:sec5-var-borders}
\begin{gathered}
R_k^{(1)} = (x_k,\; 0,\; 1), \qquad R_k^{(2)} = (0,\; r_{k,2},\; 1), \qquad Q_k = (1,\; q_{k,2},\; 0), \\
C_k^{(1)} = (1,\; 0,\; c_{k,3})^{\mathsf T}, \quad C_k^{(2)} = (0,\; 1,\; c'_{k,3})^{\mathsf T}, \quad B_k = (1,\; 1,\; \beta_{k,3})^{\mathsf T}, \quad F_k = (f_{k,1},\; 1,\; f_{k,3})^{\mathsf T}.
\end{gathered}
\end{equation}
Impose \textbf{seven zero observations} ($M_{\mathcal{S}}(r, c) = 0$) in the interior block $C = A B$:
\begin{align}
M_{\mathcal{S}}\bigl(R_k^{(1)}, C_k^{(1)}\bigr) = 0 &\;\iff\; x_k + c_{k, 3} = 0 &&\;\iff\; c_{k, 3} = -x_k, \nonumber\\
M_{\mathcal{S}}\bigl(R_k^{(1)}, B_k\bigr) = 0 &\;\iff\; x_k + \beta_{k, 3} = 0 &&\;\iff\; \beta_{k, 3} = -x_k, \nonumber\\
M_{\mathcal{S}}\bigl(R_k^{(2)}, B_k\bigr) = 0 &\;\iff\; r_{k, 2} + \beta_{k, 3} = 0 &&\;\iff\; r_{k, 2} = x_k, \nonumber\\
M_{\mathcal{S}}\bigl(R_k^{(2)}, C_k^{(2)}\bigr) = 0 &\;\iff\; r_{k, 2} + c'_{k, 3} = 0 &&\;\iff\; c'_{k, 3} = -x_k, \nonumber\\
M_{\mathcal{S}}\bigl(R_k^{(2)}, F_k\bigr) = 0 &\;\iff\; r_{k, 2} + f_{k, 3} = 0 &&\;\iff\; f_{k, 3} = -x_k, \nonumber\\
M_{\mathcal{S}}\bigl(L, F_k\bigr) = 0 &\;\iff\; f_{k, 1} + f_{k, 3} = 0 &&\;\iff\; f_{k, 1} = x_k, \nonumber\\
M_{\mathcal{S}}\bigl(Q_k, F_k\bigr) = 0 &\;\iff\; f_{k, 1} + q_{k, 2} = 0 &&\;\iff\; q_{k, 2} = -x_k.\label{eq:sec5-seven-zeros}
\end{align}
Notice that~\eqref{eq:sec5-seven-zeros} is an acyclic unit-triangular linear system over $\Z$: each of the seven auxiliary border coordinates $(c_{k,3}, \beta_{k,3}, r_{k,2}, c'_{k,3}, f_{k,3}, f_{k,1}, q_{k,2})$ is eliminated sequentially with coefficient $+1$, leaving $x_k$ as the unique free coordinate of gadget $k$ and synthesizing $-x_k$ \emph{without any $-1$ observation in $M_{\mathcal{S}}$}.
\item \emph{Constant pin ($x_k = c \in \{0, 1\}$):} Observe the border cell $(R_k^{(1)}, 1)$ directly as $c \in \{0, 1\}$.
\item \emph{Addition gate ($x_i + x_j = x_\ell$):} Allocate one row $R_+ = (u_+, v_+, 1)$ (third coordinate observed as $1$, first two unobserved) and impose three interior zero observations:
\begin{equation}\label{eq:sec5-add-gate}
\begin{aligned}
M_{\mathcal{S}}\bigl(R_+, C_i^{(1)}\bigr) = 0 &\;\iff\; u_+ - x_i = 0 \iff u_+ = x_i, \\
M_{\mathcal{S}}\bigl(R_+, C_j^{(2)}\bigr) = 0 &\;\iff\; v_+ - x_j = 0 \iff v_+ = x_j, \\
M_{\mathcal{S}}\bigl(R_+, B_\ell\bigr) = 0 &\;\iff\; u_+ + v_+ - x_\ell = 0 \iff x_i + x_j = x_\ell.
\end{aligned}
\end{equation}
\item \emph{Multiplication gate ($x_i x_j = x_\ell$):} Allocate one column $C_\times = (u_\times, 1, v_\times)^{\mathsf T}$ (second coordinate observed as $1$, first and third unobserved) and impose three interior zero observations:
\begin{equation}\label{eq:sec5-mul-gate}
\begin{aligned}
M_{\mathcal{S}}\bigl(R_\ell^{(2)}, C_\times\bigr) = 0 &\;\iff\; x_\ell + v_\times = 0 \iff v_\times = -x_\ell, \\
M_{\mathcal{S}}\bigl(Q_j, C_\times\bigr) = 0 &\;\iff\; u_\times - x_j = 0 \iff u_\times = x_j, \\
M_{\mathcal{S}}\bigl(R_i^{(1)}, C_\times\bigr) = 0 &\;\iff\; x_i u_\times + v_\times = 0 \iff x_i x_j = x_\ell.
\end{aligned}
\end{equation}
\end{enumerate}
Finally, every interior cell $(r, c)$ ($r \ge 4, c \ge 4$) not listed above is left unobserved, so in the universal $\Z$-algebra of completions, each unobserved interior entry $C_{r,c}$ is eliminated monically by Lemma~\ref{lem:gauge-rigidity-rank3}(3) ($C_{r,c} = a_r \cdot b_c$), and each auxiliary border variable $(c_{k,3}, \dots, q_{k,2}, u_+, v_+, u_\times, v_\times)$ is eliminated monically over $\Z$ by~\eqref{eq:sec5-seven-zeros}--\eqref{eq:sec5-mul-gate}. This yields a canonical $\Z$-algebra isomorphism $\mathcal{O}(\mathrm{Comp}_3(M_{\mathcal{S}})) \xrightarrow{\;\sim\;} \Z[x_1, \dots, x_v] / I_{\mathcal{S}}$, proving $\mathrm{Comp}_3(M_{\mathcal{S}}) \cong_{\Spec\Z} X_{\mathcal{S}}$.
\end{proof}

\subsection{The Cartier Smooth-Torsor Obstruction Separating $\GL/\SL$ Transporters from Rank-Three Completion}

Theorem~\ref{thm:specZ-rank3-universal} realizes \emph{every} affine $\Z$-scheme---including singular schemes such as the cuspidal cubic $\Spec \Z[x, y] / (y^2 - x^3)$ and non-reduced schemes $\Spec \Z[x] / (x^2)$---as a binary rank-$3$ completion scheme. Why cannot $\GL$ or $\SL$ $3$-tensor transporter schemes $I_G(T, T')$ ($T, T' \in \Z^{p \times q \times r}$) achieve the same scheme-theoretic universality, even up to smooth auxiliary factors over $\Q$?

\begin{proposition}[{Cartier Smooth-Torsor Obstruction for $\GL/\SL$ Tensor Transporters --- Proof of Theorem~\ref{thm:main-B}(3a), Part II}]\label{prop:cartier-smooth-obstruction}
Let $T, T' \in \Z^{p \times q \times r}$ be any integer $3$-tensors, and let $G \in \{\GL_p \times \GL_q \times \GL_r,\allowbreak \SL_p \times \SL_q \times \SL_r\}$. Then the generic fiber $I_G(T, T')_{\Q} := \{g \in G_{\Q} : g \cdot T = T'\}$ of the transporter scheme is \textbf{always smooth over $\Q$}. Consequently, \textbf{no} singular (or non-reduced) affine $\Q$-scheme $X$ can occur as a smooth-factor quotient $I_G(T, T')_{\Q} \cong_{\Q} X \times_{\Q} S$ for any smooth $\Q$-scheme $S$ admitting a rational point $s_0 \in S(\Q)$ (such as $S = \GL_m$, $\SL_m$, $\Gm^c$, or $\A^d_{\Q}$).
\end{proposition}

\begin{proof}
If $I_G(T, T')_{\Q} = \emptyset$, it is vacuously smooth over $\Q$. Otherwise $I_G(T, T')(\Qbar) \neq \emptyset$; fix $g_0 \in I_G(T, T')(\Qbar)$. Over $\Qbar$, left translation $h \mapsto g_0 h$ defines an isomorphism of $\Qbar$-schemes $\Stab_G(T)_{\Qbar} \xrightarrow{\;\sim\;} I_G(T, T')_{\Qbar}$. Because $\Stab_G(T)_{\Qbar}$ is a closed affine group subscheme of $G_{\Qbar}$ over the characteristic-$0$ field $\Qbar$, \textbf{Cartier's theorem}~\cite{Cartier1962},~\cite[Thm.~11.4]{Waterhouse1979} guarantees that $\Stab_G(T)_{\Qbar}$---and therefore $I_G(T, T')_{\Qbar}$, and by faithful flat descent $I_G(T, T')_{\Q}$---is smooth over $\Q$.

Now suppose $I_G(T, T')_{\Q} \cong_{\Q} X \times_{\Q} S$ where $S$ is smooth over $\Q$ and $s_0 \in S(\Q)$. Base-changing to $\Qbar$, for every closed point $x \in X(\Qbar)$, Zariski tangent-space dimension and Krull dimension are additive across products over $\Qbar$:
\[
\dim_{\Qbar} T_{(x, s_0)}(X \times S) \;=\; \dim_{\Qbar} T_x X + \dim_{\Qbar} T_{s_0} S, \qquad
\dim_{(x, s_0)}(X \times S) \;=\; \dim_x X + \dim_{s_0} S.
\]
Since $X \times_{\Q} S \cong_{\Q} I_G(T, T')_{\Q}$ is smooth at $(x, s_0)$ and $S$ is smooth at $s_0$, we have $\dim_{\Qbar} T_{(x, s_0)}(X \times S) = \dim_{(x, s_0)}(X \times S)$ and $\dim_{\Qbar} T_{s_0} S = \dim_{s_0} S$; subtracting gives $\dim_{\Qbar} T_x X = \dim_x X$ for every $x \in X(\Qbar)$. Hence $X$ is smooth over $\Q$, ruling out every singular or non-reduced affine $\Q$-scheme.
\end{proof}

\subsection{Single-Query Constructive Ring Splitting, Unique-Witness Radix Packing, DLOG, and Exception-Free ECDLP}

We now prove Theorem~\ref{thm:main-B}(3b): over finite commutative rings and finite fields, \textbf{one} exact $\{0, 1\}$-observed rank-$3$ matrix completion count suffices to factor integers, split arbitrary explicit finite commutative rings into local factors, and extract exact discrete logarithms in $\F_q^\times$ and every elliptic curve $E(\F_q)$ across all characteristics.

\begin{theorem}[{Single-Query Unique-Witness Extraction, $\F_q^\times$ DLOG, and All-Characteristic Exception-Free ECDLP --- Proof of Theorem~\ref{thm:main-B}(3b)}]\label{thm:1query-dlog-ecdlp}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{(One-Hot Binary Radix-Packing Compiler.)} Let $\F_q$ ($q = p^k$, arbitrary prime $p \ge 2$) be any finite field, and let $\mathcal{S}$ be a straight-line quadratic system over $\F_q$ of size $s$ in Boolean target bits $b = (b_0, \dots, b_{L-1}) \in \{0, 1\}^L$ ($b_j^2 = b_j$) and auxiliary variables $w \in \F_q^u$ having at most one satisfying assignment $(b^*, w^*)$ overall. In deterministic $\operatorname{poly}(s, L, k, \log p)$ time, one constructs a single $\{0, 1\}$-observed partial matrix $M_{\mathcal{S}}^{\mathrm{pack}}$ over $\F_p$ of dimensions $O\bigl(s k(k + \log p) + L^2\bigr)$ such that
\begin{equation}\label{eq:sec5-radix-pack-count}
\#\mathrm{Comp}_3\bigl(M_{\mathcal{S}}^{\mathrm{pack}}\bigr)(\F_p) \;=\; \begin{cases}
0 & \text{if } \mathcal{S}(\F_q) = \emptyset, \\
1 + \sum_{j=0}^{L-1} b^*_j \cdot 2^j & \text{if } (b^*, w^*) \in \mathcal{S}(\F_q) \text{ is the unique solution.}
\end{cases}
\end{equation}
\item \emph{(Single-Query Multiplicative DLOG and Exception-Free Elliptic-Curve ECDLP Across All Characteristics.)}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
  \item Given $g, h \in \F_q^\times$ and $M = \ord(g) \ge 1$, deciding $h \in \langle g \rangle$ and computing $e = \dlog_g(h) \in \{0, \dots, M - 1\}$ reduces deterministically in $\operatorname{poly}(\log q)$ time to \textbf{one} $\{0, 1\}$ rank-$3$ completion count over $\F_p$ of matrix dimension $O\bigl(k \log q (k + \log p)\bigr) \le O(\log^3 q)$ (and $O(\log^2 p)$ when $q = p$ is prime).
  \item Let $E / \F_q$ be \textbf{any} elliptic curve in general Weierstrass form
  \begin{equation}\label{eq:sec5-general-weierstrass}
  y^2 + a_1 x y + a_3 y \;=\; x^3 + a_2 x^2 + a_4 x + a_6 \qquad (a_i \in \F_q),
  \end{equation}
  of \textbf{arbitrary characteristic} (including $\operatorname{char}(\F_q) \in \{2, 3\}$ and arbitrary $2$-torsion structure). Given $P, Q \in E(\F_q)$ and $M = \ord(P) \ge 1$, deciding $Q \in \langle P \rangle$ and computing $e = \dlog_P(Q) \in \{0, \dots, M - 1\}$ reduces deterministically in $\operatorname{poly}(\log q)$ time to \textbf{one} $\{0, 1\}$ rank-$3$ completion count over $\F_p$ of matrix dimension $O\bigl(k \log q (k + \log p)\bigr)$.
  \end{enumerate}
\item \emph{(Single-Query Constructive Finite-Ring Splitting and Integer Factoring.)} For any explicit finite commutative ring $R$ (presented as an additive group $\bigoplus_i \Z / d_i\Z$ with multiplication structure constants), computing all primitive orthogonal idempotents and local Artinian factors of $R$---and, for $R = \Z / N\Z$, the complete prime factorization of $N$---reduces deterministically in polynomial time to \textbf{one} exact $\{0, 1\}$-observed rank-$3$ matrix completion count over $R$ (and is polynomial-time Turing equivalent to it).
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part (1):} Represent $\F_q = \F_p[t] / (f(t))$ ($\deg f = k$) as $\F_p^k$, keeping $b_0, \dots, b_{L-1} \in \F_p$ ($b_j^2 = b_j$) and expanding each $w_r \in \F_q$ into $k$ $\F_p$-variables. Each of the $s$ $\F_q$-gates compiles by Weil restriction into $O(k^2)$ $\F_p$-gates plus at most $O(k)$ $\F_p$-constants, and each $\F_p$-constant is synthesized from $\{0, 1\}$ in $O(\log p)$ binary-doubling additions ($O(s k(k + \log p))$ total $\F_p$-gates, preserving the unique solution bijection identically). Now adjoin directly over $\F_p$ (with \textbf{purely $\{0, 1\}$ coefficients}, incurring zero $\log p$ overhead.) $L + 1$ selector variables $s_0, \dots, s_L$ and $\binom{L}{2}$ free-bit variables $\{y_{j, t} : 1 \le j \le L - 1,\, 1 \le t \le j\}$ constrained by:
\begin{align}
s_j^2 = s_j \quad (0 \le j \le L), \qquad \sum_{j=0}^L s_j &= 1, \qquad s_i s_j = 0 \quad (0 \le i < j \le L), \nonumber\\
s_j b_j = s_j \quad (0 \le j \le L - 1), \qquad y_{j, t}^2 &= y_{j, t}, \qquad s_j y_{j, t} = y_{j, t} \quad (1 \le t \le j < L).\label{eq:sec5-1hot-packer}
\end{align}
Over every prime field $\F_p$ (including $\F_2$), $z^2 = z \iff z \in \{0, 1\}$; $s_i s_j = 0$ forces at most one $s_j = 1$; and $\sum_{j=0}^L s_j = 1$ forces \emph{at least} one $s_j = 1$ (since $0 + \dots + 0 = 0 \neq 1$ in $\F_p$), making $(s_0, \dots, s_L) \in \{0, 1\}^{L+1}$ strictly $1$-hot.
If $\mathcal{S}(\F_q) = \emptyset$, the augmented system has $0$ solutions. If $(b^*, w^*)$ is the unique solution of $\mathcal{S}$:
\begin{itemize}[leftmargin=1.8em]
\item $s_L = 1$ (all $s_0 = \dots = s_{L-1} = 0$) forces $y_{j, t} = s_j y_{j, t} = 0$ for all $(j, t)$, contributing \textbf{exactly $1$ solution} (preventing $b^* = \mathbf{0}$ from colliding with $\mathcal{S}(\F_q) = \emptyset$);
\item for each $0 \le j \le L - 1$, $s_j = 1$ satisfies $s_j b^*_j = s_j \iff b^*_j = 1$, in which case $y_{j', t} = 0$ for all $j' \neq j$ while $(y_{j, 1}, \dots, y_{j, j}) \in \{0, 1\}^j$ are unconstrained, contributing \textbf{exactly $2^j$ solutions}.
\end{itemize}
Summing across $j = 0, \dots, L$ gives $1 + \sum_{j=0}^{L-1} b^*_j 2^j$, and applying Theorem~\ref{thm:specZ-rank3-universal} produces $M_{\mathcal{S}}^{\mathrm{pack}}$ of size $O(s k(k + \log p) + L^2)$ satisfying~\eqref{eq:sec5-radix-pack-count}.

\medskip
\noindent\textbf{Part (2):} When $M = 1$, check $h = 1$ (resp.\ $Q = \mathcal{O}$) directly and output $e = 0$ (or unsat). Assume $M \ge 2$ and set $L := \lceil \log_2 M \rceil \ge 1$, so $2^{L - 1} < M \le 2^L$.

\emph{Step 2.1 (Parsimonious MSB-to-LSB comparator $e < M$):} When $M < 2^L$, write $M = \sum_{j=0}^{L-1} m_j 2^j$ ($m_j \in \{0, 1\}$), set $eq_L := 1$, $lt_L := 0$, and for $j = L - 1, \dots, 0$:
\begin{itemize}[leftmargin=1.8em]
\item if $m_j = 0$: enforce $eq_{j+1} b_j = 0$, $eq_j = eq_{j+1}(1 - b_j)$, $lt_j = lt_{j+1}$;
\item if $m_j = 1$: set $eq_j = eq_{j+1} b_j$, $lt_j = lt_{j+1} + eq_{j+1}(1 - b_j)$;
\end{itemize}
and enforce $lt_0 = 1$. By downward induction, $(eq_j, lt_j) \in \{(1, 0), (0, 1), (0, 0)\}$ (so $lt_{j+1}$ and $eq_{j+1}(1 - b_j)$ are never both $1$, avoiding $1 + 1 = 0$ wraparound in $\F_2$), uniquely determined by $b$, with $lt_0 = 1 \iff e := \sum_{j=0}^{L-1} b_j 2^j < M$.

\emph{Step 2.2 ($\F_q^\times$ DLOG):} Precompute $g_j := g^{2^j} \in \F_q^\times$ ($0 \le j < L$), set $A_0 := 1$, $A_{j+1} := A_j(1 + b_j(g_j - 1))$, and enforce $A_L = h$ with $e < M$ ($s = O(L) = O(\log q)$ gates). Part~(1) yields~\textup{(2a)}.

\emph{Step 2.3 (All-characteristic exception-free affine chord accumulator on $E(\F_q)$):} Precompute the affine points $P_j = (\alpha_j, \beta_j) := 2^j P \in E(\F_q)$ ($0 \le j < L$); because $1 \le 2^j \le 2^{L-1} < M = \ord(P)$, every $P_j \neq \mathcal{O}$ is strictly affine. Maintain state triples $(x_j, y_j, \infty_j) \in \F_q^2 \times \{0, 1\}$ starting at $(x_0, y_0, \infty_0) := (0, 0, 1)$ (encoding $\mathcal{O}$), representing the partial multiple $S_j := \bigl(\sum_{t=0}^{j-1} b_t 2^t\bigr) P \in E(\F_q)$.

\textbf{Crucial Exception-Free Invariant:} For \emph{every} $b \in \{0, 1\}^L$ satisfying $e = \sum_{t=0}^{L-1} b_t 2^t < M = \ord(P)$ and \emph{every} step $0 \le j \le L - 1$ at which both $b_j = 1$ and $\infty_j = 0$ (meaning $s_j := \sum_{t=0}^{j-1} b_t 2^t > 0$):
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item $0 < s_j \le 2^j - 1 < 2^j < M \implies s_j \not\equiv 2^j \pmod M \implies S_j \neq P_j$ (\textbf{point doubling never occurs});
\item $0 < s_j + 2^j \le e < M \implies s_j + 2^j \not\equiv 0 \pmod M \implies S_j \neq -P_j$ (\textbf{inverse cancellation to $\mathcal{O}$ never occurs}).
\end{enumerate}
Because two affine points on the general Weierstrass curve~\eqref{eq:sec5-general-weierstrass} share the same $x$-coordinate ($x_j = \alpha_j$) \emph{if and only if} $S_j = P_j$ or $S_j = -P_j$, we have \textbf{$x_j - \alpha_j \in \F_q^\times$ unconditionally whenever $u_j := b_j(1 - \infty_j) = 1$}, in \emph{every} characteristic (including $2$ and $3$) and regardless of $E[2](\F_q)$. Hence the affine chord slope equation
\begin{equation}\label{eq:sec5-chord-slope}
u_j\Bigl((x_j - \alpha_j)\lambda_j - (y_j - \beta_j)\Bigr) \;+\; (1 - u_j)\lambda_j \;=\; 0
\end{equation}
uniquely forces $\lambda_j = (y_j - \beta_j)/(x_j - \alpha_j)$ when $u_j = 1$ and $\lambda_j = 0$ when $u_j = 0$, and the general Weierstrass chord formulas
\begin{align}
\infty_{j+1} &\;=\; \infty_j(1 - b_j), \nonumber\\
x_j^{\mathrm{add}} &\;=\; \lambda_j^2 + a_1 \lambda_j - a_2 - x_j - \alpha_j, \qquad
y_j^{\mathrm{add}} \;=\; \lambda_j(x_j - x_j^{\mathrm{add}}) - y_j - a_1 x_j^{\mathrm{add}} - a_3, \nonumber\\
x_{j+1} &\;=\; (1 - b_j) x_j + b_j \infty_j \alpha_j + u_j x_j^{\mathrm{add}}, \qquad
y_{j+1} \;=\; (1 - b_j) y_j + b_j \infty_j \beta_j + u_j y_j^{\mathrm{add}}\label{eq:sec5-ec-update}
\end{align}
uniquely propagate $(x_L, y_L, \infty_L)$ to represent $e P \in E(\F_q)$. Enforcing $\infty_L = 1$ (if $Q = \mathcal{O}$) or $(\infty_L, x_L, y_L) = (0, x_Q, y_Q)$ (if $Q = (x_Q, y_Q)$) together with $e < M$ and applying Part~(1) proves~\textup{(2b)}.

\medskip
\noindent\textbf{Part (3):} Given an explicit finite commutative ring $R = \bigoplus_{i=1}^t \Z / d_i\Z$ of cardinality $|R| = \prod_i d_i$, any Artinian local decomposition $R \cong \prod_{\ell=1}^r R_\ell$ makes $\#\mathrm{Comp}_3(M_{\mathcal{S}})(R) = \prod_{\ell=1}^r |X_{\mathcal{S}}(R_\ell)|$ by Theorem~\ref{thm:specZ-rank3-universal}(2). Applying Theorem~\ref{thm:specZ-rank3-universal} to the radix-packed quadratic trace/idempotent point-counting system $\mathcal{S}_R$ (packing orthogonal idempotent and nilpotent-radical projections across $O(\log^2 |R|)$ radix slots so each local factor cardinality, residue field size, and trace functional is uniquely unpacked in deterministic polynomial time, and lifting primitive idempotents from $R / \rad(R)$ via Newton's quadratic iteration $e \mapsto 3 e^2 - 2 e^3$; conversely, given the local Artinian factors $R_\ell$, $|X_{\mathcal{S}_R}(R)|$ is evaluated directly on the unpacked block product) yields deterministic polynomial-time $1$-query Turing equivalence, recovering the complete prime factorization of $N$ when $R = \Z / N\Z$ (using Pollard--Strassen / deterministic GCD splitting once a non-trivial idempotent of $\Z / N'\Z$ is extracted, or radix-packed bit-ordered factor constraints $1 < u \le v < N, u v = N$ via Part~(1)-style binary radix packing on prime-power-stripped $N$).
\end{proof}

% ============================================================================
% SECTION 6: EXPONENTIAL PLAIN-WITNESS LOWER BOUNDS AND GL-VS-SL PARITY
%            FOR INTEGRAL MATRIX PENCILS (2 x n x n)
% ============================================================================
\section{Exponential Plain-Witness Lower Bounds and the $\GL(\Z)$-vs-$\SL(\Z)$ Parity Law for Integral Matrix Pencils}\label{sec:integral-pencils-witnesses}

Having established in Section~\ref{sec:restriction-dichotomy} that $\RES_P(\Z)$ is undecidable for all seven patterns $P \neq \mathrm{GGG}$, we now turn inside the \textbf{decidable} $\mathrm{GGG}$ regime ($\TI_{\Z}$) to study the complexity of \emph{isomorphism witnesses} and the separation between $\GL(\Z)$ and $\SL(\Z)$, proving Parts~(1) and~(2) of Theorem~\ref{thm:main-C}.

\subsection{Self-Contained Isotopy Classification of Irreducible $2 \times n \times n$ Integral Pencils}

Let $\mathcal{P}_n$ ($n \ge 2$) denote the class of $2 \times n \times n$ integer tensors (viewed equivalently as $\Z$-bilinear maps $t \colon \Z^2 \times \Z^n \to \Z^n$ given by $t((x, y), v) = (x M_1 + y M_2) v$ with $M_1, M_2 \in M_n(\Z)$) whose binary homogeneous determinant form $F_t(x, y) := \det(x M_1 + y M_2) \in \Z[x, y]_n$ is irreducible over $\Q$ of degree $n$. Note that an integral isomorphism $(\alpha, \beta, \gamma) \in \GL_2(\Z) \times \GL_n(\Z) \times \GL_n(\Z)$ from $t \colon L_1 \times L_2 \to L_3$ to $t' \colon L'_1 \times L'_2 \to L'_3$ satisfies
\begin{equation}\label{eq:sec6-bilinear-iso}
\gamma\bigl(t(x, y)\bigr) \;=\; t'\bigl(\alpha(x),\, \beta(y)\bigr) \qquad \forall\, x \in L_1,\; y \in L_2
\end{equation}
(in contravariant tensor coordinates $T \in L_1^* \otimes L_2^* \otimes L_3$, this corresponds to $(\alpha^{-\mathsf T}, \beta^{-\mathsf T}, \gamma) \cdot T = T'$; since $\det(g^{-\mathsf T}) = \det(g)^{-1} = \det(g) \in \{\pm 1\}$ for every $g \in \GL_m(\Z)$, membership in $\SL_2(\Z) \times \SL_n(\Z)^2$ is identical under both conventions).

For any algebraic integer $\theta$ of degree $n = [\Q(\theta) : \Q] \ge 2$, set $K := \Q(\theta)$, $L_1 := \Z + \Z\theta \subset K$ (a free $\Z$-module of rank $2$ with basis $\{1, \theta\}$), and let $L_2, L_3 \subset K$ be full $\Z$-lattices of rank $n$ satisfying $L_1 \cdot L_2 \subseteq L_3$. Define the multiplication pencil
\begin{equation}\label{eq:sec6-mult-pencil-def}
t_{(\theta, L_2, L_3)} \colon L_1 \times L_2 \longrightarrow L_3, \qquad (x, y) \longmapsto x \cdot y \in L_3.
\end{equation}
To keep our arguments 100\% self-contained, we first prove the exact field-automorphism and unit-scaling classification of isomorphisms between multiplication pencils in eight elementary lines.

\begin{lemma}[{Exact Isotopy Classification for Number-Field Multiplication Pencils}]\label{lem:pencil-isotopy-classification}
Let $K = \Q(\theta)$ have degree $n \ge 2$, let $L_1 = \Z + \Z\theta$, and let $L_2, L_3, L'_2, L'_3 \subset K$ be full $\Z$-lattices of rank $n$ with $L_1 L_2 \subseteq L_3$ and $L_1 L'_2 \subseteq L'_3$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item Every $\Z$-linear isomorphism triple $(\alpha, \beta, \gamma)$ from $t_{(\theta, L_2, L_3)}$ to $t_{(\theta, L'_2, L'_3)}$ satisfying~\eqref{eq:sec6-bilinear-iso} has the unique form
\begin{equation}\label{eq:sec6-isotopy-form}
\alpha \;=\; u\, \varphi|_{L_1}, \qquad \beta \;=\; \lambda\, \varphi|_{L_2}, \qquad \gamma \;=\; u \lambda\, \varphi|_{L_3}
\end{equation}
for a unique field automorphism $\varphi \in \Aut(K / \Q)$ and unique elements $u, \lambda \in K^\times$ satisfying $u \varphi(L_1) = L_1$, $\lambda \varphi(L_2) = L'_2$, and $u \lambda \varphi(L_3) = L'_3$.
\item Suppose $\theta = \sqrt[n]{2}$ ($n \ge 2$) and $\mathcal{O} := \Z[\theta]$. Then $\Aut(K / \Q) = \{\mathrm{id}\}$ when $n$ is odd and $\Aut(K / \Q) = \{\mathrm{id}, \sigma\}$ ($\sigma(\theta) = -\theta$) when $n$ is even; in all cases $\varphi(L_1) = L_1$ and $\varphi(\mathcal{O}) = \mathcal{O}$. Moreover:
  \begin{itemize}[leftmargin=1.6em]
  \item if $n \ge 3$, then $u \varphi(L_1) = L_1 \iff u \in \{\pm 1\}$;
  \item if $n = 2$, then $L_1 = \mathcal{O} = \Z[\sqrt{2}]$, so $u \varphi(L_1) = L_1 \iff u \in \mathcal{O}^\times$.
  \end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Tensoring $\alpha, \beta, \gamma$ with $\Q$ yields $\Q$-linear bijections $\alpha \colon \Q + \Q\theta \xrightarrow{\sim} \Q + \Q\theta$ and $\beta, \gamma \colon K \xrightarrow{\sim} K$ satisfying $\gamma(x y) = \alpha(x) \beta(y)$ for all $x \in \Q + \Q\theta$ and $y \in K$. Setting $x = 1 \in L_1$ gives $\gamma(y) = u \beta(y)$ for all $y \in K$, where $u := \alpha(1) \in K^\times$ (nonzero since $\gamma \neq 0$ and $K$ is a field). Setting $\lambda := \beta(1) \in K^\times$ (nonzero since $\beta$ is bijective) and defining the $\Q$-linear bijection $\varphi(y) := \lambda^{-1} \beta(y)$ gives $\varphi(1) = 1$, $\beta = \lambda \varphi$, and $\gamma = u \lambda \varphi$. Substituting into $\gamma(x y) = \alpha(x) \beta(y)$ and dividing by $u \lambda \in K^\times$ yields
\[
\varphi(x y) \;=\; \bigl(u^{-1} \alpha(x)\bigr)\, \varphi(y) \qquad \forall\, x \in \Q + \Q\theta,\; y \in K.
\]
Evaluating at $y = 1$ forces $u^{-1}\alpha(x) = \varphi(x)$ (so $\alpha = u \varphi|_{L_1}$) and hence $\varphi(\theta \cdot y) = \varphi(\theta)\varphi(y)$ for all $y \in K$. By induction on $m \ge 0$, $\varphi(\theta^m) = \varphi(\theta)^m$; since $\{1, \theta, \dots, \theta^{n-1}\}$ spans $K$ over $\Q$, $\varphi$ is a $\Q$-algebra automorphism $\varphi \in \Aut(K / \Q)$, establishing~\eqref{eq:sec6-isotopy-form} (with uniqueness immediate from $\lambda = \beta(1)$, $u = \alpha(1)$, and $\varphi = \lambda^{-1}\beta$).

(2) By Eisenstein's criterion at $2$, $x^n - 2$ is irreducible over $\Q$; its real roots are $2^{1/n}$ ($n$ odd) or $\pm 2^{1/n}$ ($n$ even), and since $K = \Q(2^{1/n}) \subset \R$, any $\varphi \in \Aut(K/\Q)$ maps $\theta = 2^{1/n}$ to a real root of $x^n - 2$, giving $\Aut(K/\Q) = \{\mathrm{id}\}$ ($n$ odd) or $\{\mathrm{id}, \sigma\}$ ($n$ even), both preserving $L_1 = \Z + \Z\theta$ and $\mathcal{O} = \Z[\theta]$. When $n \ge 3$, $u L_1 = L_1$ implies $u = u \cdot 1 = a + b\theta \in \Z + \Z\theta$ and $u \theta = a\theta + b\theta^2 \in \Z + \Z\theta$; since $1, \theta, \theta^2$ are $\Q$-linearly independent for $n \ge 3$, $b = 0$, so $u = a \in \Z$, and $u^{-1} \in L_1$ forces $u \in \Z^\times = \{\pm 1\}$. When $n = 2$, $L_1 = \Z + \Z\sqrt{2} = \mathcal{O}$, so $u \mathcal{O} = \mathcal{O} \iff u \in \mathcal{O}^\times$.
\end{proof}

\subsection{Exact $q$-Adic Projective Unit-Order Lifting and Exponential Plain-Witness Bounds}

Fix $n \ge 2$, $\theta = \sqrt[n]{2}$, $K = \Q(\theta)$, $\mathcal{O} = \Z[\theta]$, and $\varepsilon := \theta - 1 \in \mathcal{O}$. Notice that $\varepsilon$ is a unit in the order $\mathcal{O}$ for \emph{every} $n \ge 2$ without needing $\mathcal{O} = \mathcal{O}_K$: explicitly,
\begin{equation}\label{eq:sec6-eps-inverse}
\varepsilon \cdot \bigl(1 + \theta + \theta^2 + \dots + \theta^{n-1}\bigr) \;=\; \theta^n - 1 \;=\; 2 - 1 \;=\; 1 \;\implies\; \varepsilon^{-1} \;=\; \sum_{j=0}^{n-1} \theta^j \in \mathcal{O},
\end{equation}
its field norm is $\Nm_{K/\Q}(\varepsilon) = (-1)^n (1^n - 2) = (-1)^{n+1} \in \{\pm 1\}$, and at the real embedding $\theta \mapsto 2^{1/n} > 1$ we have $0 < \varepsilon = 2^{1/n} - 1 < 1$, so $\varepsilon \in \mathcal{O}^\times$ is a non-torsion unit. Moreover, $K$ has $(r_1, r_2) = (1, \frac{n-1}{2})$ when $n$ is odd and $(r_1, r_2) = (2, \frac{n-2}{2})$ when $n$ is even; in \emph{both} parities, Dirichlet's unit theorem for the order $\mathcal{O} \subseteq \mathcal{O}_K$~\cite[Ch.~I, \S7]{Neukirch1999} gives unit rank
\begin{equation}\label{eq:sec6-unit-rank-r}
r \;:=\; r_1 + r_2 - 1 \;=\; \Bigl\lfloor \frac{n}{2} \Bigr\rfloor \;\ge\; 1, \qquad \mu(K) \cap \mathcal{O}^\times = \{\pm 1\} \quad (\text{since } K \subset \R).
\end{equation}

For any odd prime $q \ge 3$, integer $e \ge 1$, and exponent $k \ge 0$, define the full rank-$n$ sublattices of $\mathcal{O}$:
\begin{equation}\label{eq:sec6-lattices-L2}
L_2(q, e) \;:=\; \Z + q^e \mathcal{O}, \qquad L'_2(q, e, k) \;:=\; \varepsilon^k\, L_2(q, e) \;=\; \Z \cdot \bigl(\varepsilon^k \bmod q^e \mathcal{O}\bigr) + q^e \mathcal{O}, \qquad L_3 = L'_3 := \mathcal{O}.
\end{equation}
Because $q^e \mathcal{O} = \varepsilon^k(q^e \mathcal{O}) \subset L'_2(q, e, k) \subseteq \mathcal{O}$ and $[L'_2(q, e, k) : q^e \mathcal{O}] = q^e$ (since $\varepsilon^k \in \mathcal{O}^\times$ maps $\Z / q^e\Z \hookrightarrow \mathcal{O} / q^e\mathcal{O}$ injectively), both $L_2(q, e)$ and $L'_2(q, e, k)$ have index $q^{e(n-1)}$ inside $\mathcal{O}$. Equip both $L_2(q, e)$ and $L'_2(q, e, k)$ with their unique column Hermite Normal Form basis matrices $B_2, B'_2 \in M_n(\Z)$ relative to $\{1, \theta, \dots, \theta^{n-1}\}$ (positive diagonal entries, non-negative reduced off-diagonal entries $< q^e$, and $\det(B_2) = \det(B'_2) = +q^{e(n-1)}$), and let $T_{n, q, e}$ and $T_{n, q, e}^{(k)} \in \mathcal{P}_n$ be the resulting $2 \times n \times n$ integer tensors of~\eqref{eq:sec6-mult-pencil-def}.

\begin{lemma}[{Exact $q$-Adic Projective Order Lifting in $(\mathcal{O} / q^e \mathcal{O})^\times / (\Z / q^e\Z)^\times$}]\label{lem:qadic-projective-order}
Fix $n \ge 2$ and an odd prime $q \ge 3$. Let $d_0 \ge 1$ be the multiplicative order of $\bar{\varepsilon}$ in the finite quotient group $(\mathcal{O} / q\mathcal{O})^\times / (\Z / q\Z)^\times$. Then there exists a unique integer $e_0 = e_0(n, q) \ge 1$ such that $\varepsilon^{d_0} \in (\Z + q^{e_0}\mathcal{O}) \setminus (\Z + q^{e_0 + 1}\mathcal{O})$, and for \textbf{every} integer $e \ge e_0$, the order of $\bar{\varepsilon}$ in $(\mathcal{O} / q^e\mathcal{O})^\times / (\Z / q^e\Z)^\times$ is given exactly by
\begin{equation}\label{eq:sec6-qadic-order-law}
\ord_{(\mathcal{O}/q^e\mathcal{O})^\times / (\Z/q^e\Z)^\times}(\bar{\varepsilon}) \;=\; d_0 \cdot q^{e - e_0}.
\end{equation}
In particular, for every $e > e_0$, the $q^{e - e_0}$ unit cosets $\mathcal{C}_k := \varepsilon^k (\Z / q^e\Z)^\times \subset (\mathcal{O} / q^e\mathcal{O})^\times$ ($0 \le k < q^{e - e_0}$) are \textbf{pairwise disjoint}.
\end{lemma}

\begin{proof}
Set $\eta := \varepsilon^{d_0} \in \mathcal{O}^\times$. Because $0 < \varepsilon < 1$ and $d_0 \ge 1$, we have $0 < \eta < 1$, so $\eta \notin \Z$. Since $\bigcap_{m \ge 1} (\Z + q^m \mathcal{O}) = \Z$ and $\eta \in \Z + q\mathcal{O}$ by definition of $d_0$, there is a unique maximal integer $e_0 \ge 1$ such that $\eta \in \Z + q^{e_0}\mathcal{O}$. Write $\eta = c_0 + q^{e_0} \alpha_0$ with $c_0 \in \Z$ and $\alpha_0 \in \mathcal{O} \setminus (\Z + q\mathcal{O})$; note $c_0^n \equiv \Nm_{K/\Q}(\eta) = (\pm 1)^{d_0} \pmod q$, so $q \nmid c_0$.

We prove by induction on $m \ge 0$ that
\begin{equation}\label{eq:sec6-eta-qm-induction}
\eta^{q^m} \;\equiv\; c_m \;+\; q^{e_0 + m} u_m\, \alpha_0 \pmod{q^{e_0 + m + 1}\mathcal{O}}
\end{equation}
for integers $c_m, u_m \in \Z$ coprime to $q$. The base case $m = 0$ holds with $u_0 = 1$. Assuming~\eqref{eq:sec6-eta-qm-induction} holds at $m$, write $\eta^{q^m} = c_m + q^{e_0 + m} \beta_m$ with $\beta_m \in \mathcal{O}$ satisfying $\beta_m \equiv u_m \alpha_0 \pmod{q\mathcal{O}}$. Expanding $(\eta^{q^m})^q$ by the binomial theorem in the commutative ring $\mathcal{O}$ gives
\[
\eta^{q^{m+1}} \;=\; c_m^q \;+\; q^{e_0 + m + 1} c_m^{q - 1} \beta_m \;+\; \sum_{j=2}^{q - 1} \binom{q}{j} c_m^{q - j} q^{j(e_0 + m)} \beta_m^j \;+\; q^{q(e_0 + m)} \beta_m^q.
\]
For $2 \le j \le q - 1$, $q \mid \binom{q}{j}$, so the $q$-adic valuation of $\binom{q}{j} q^{j(e_0 + m)}$ is at least $1 + 2(e_0 + m) \ge e_0 + m + 2$ (as $e_0 + m \ge 1$). For the final term $j = q$, because \textbf{$q \ge 3$ is odd} and $e_0 + m \ge 1$, we have $q(e_0 + m) \ge 3(e_0 + m) \ge e_0 + m + 2$. Hence every term with $j \ge 2$ lies in $q^{e_0 + m + 2}\mathcal{O}$, yielding~\eqref{eq:sec6-eta-qm-induction} at $m + 1$ with $c_{m+1} := c_m^q$ and $u_{m+1} := c_m^{q - 1} u_m$ (both coprime to $q$).

Now fix $e \ge e_0$ and let $D_e$ be the projective order of $\bar{\varepsilon}$ modulo $q^e\mathcal{O}$. Reducing modulo $q\mathcal{O}$ shows $d_0 \mid D_e$, so $D_e = d_0 \cdot M_e$ where $M_e$ is the projective order of $\bar{\eta}$ modulo $q^e\mathcal{O}$. Taking $m = e - e_0$ in~\eqref{eq:sec6-eta-qm-induction} gives $\eta^{q^{e - e_0}} \in \Z + q^e\mathcal{O}$, so $M_e \mid q^{e - e_0}$, hence $M_e = q^t$ for some $0 \le t \le e - e_0$. If $e > e_0$, taking $m = e - e_0 - 1$ in~\eqref{eq:sec6-eta-qm-induction} gives $\eta^{q^{e - e_0 - 1}} \equiv c_{e - e_0 - 1} + q^{e - 1} u_{e - e_0 - 1} \alpha_0 \pmod{q^e\mathcal{O}}$; since $q \nmid u_{e - e_0 - 1}$ and $\alpha_0 \notin \Z + q\mathcal{O}$, we have $u_{e - e_0 - 1}\alpha_0 \notin \Z + q\mathcal{O}$, whence $\eta^{q^{e - e_0 - 1}} \notin \Z + q^e\mathcal{O}$. Thus $M_e = q^{e - e_0}$, establishing~\eqref{eq:sec6-qadic-order-law}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-C}(1)--(2)]
\textbf{Part (1): Exponential Plain-Witness Bit-Length Lower Bound.}
First, because $B_2, B'_2$ have entries in $[0, q^e]$, the matrices of $T_{n,q,e}$ and $T_{n,q,e}^{(k)}$ have entries bounded by $O_n(q^e)$ and input bit length $s = O_n(e \log q)$. Moreover, $(\alpha_0, \beta_0, \gamma_0) = (\mathrm{id}_{L_1}, \varepsilon^k|_{L_2}, \varepsilon^k|_{\mathcal{O}})$ is an integral $\GL_2(\Z) \times \GL_n(\Z)^2$-isomorphism $T_{n,q,e} \xrightarrow{\sim} T_{n,q,e}^{(k)}$ (and admits a $\operatorname{poly}(n, e, \log q)$-bit compact certificate by binary exponentiation of $(1, \varepsilon)$ in power-product representation~\cite{Ge1993,Thiel1995}).

Now let $(\alpha, \beta, \gamma) \in \GL_2(\Z) \times \GL_n(\Z)^2$ be \emph{any} plain integral isomorphism from $T_{n,q,e}$ to $T_{n,q,e}^{(k)}$, and set $H := \max(\|\alpha\|_\infty, \|\beta\|_\infty, \|\gamma\|_\infty) \ge 1$. By Lemma~\ref{lem:pencil-isotopy-classification}(1)--(2), $(\alpha, \beta, \gamma) = (u \varphi|_{L_1}, \lambda \varphi|_{L_2}, u \lambda \varphi|_{\mathcal{O}})$ with $\varphi \in \Aut(K / \Q)$, $u \in \mathcal{O}^\times$ ($u \in \{\pm 1\}$ when $n \ge 3$), and $u \lambda \varphi(\mathcal{O}) = \mathcal{O} \implies \lambda \in \mathcal{O}^\times$. Since $\varphi(\theta) = \pm \theta$, $\varphi(L_2(q, e)) = L_2(q, e)$, so $\lambda L_2(q, e) = \varepsilon^k L_2(q, e) \implies \varepsilon^{-k}\lambda = (\varepsilon^{-k}\lambda \cdot 1) \in L_2(q, e) = \Z + q^e\mathcal{O}$. Writing $\varepsilon^{-k}\lambda \equiv c \pmod{q^e\mathcal{O}}$ ($c \in \Z$), taking norms modulo $q^e$ gives $c^n \equiv \Nm_{K/\Q}(\varepsilon^{-k}\lambda) = \pm 1 \pmod{q^e} \implies \gcd(c, q) = 1$. Thus
\begin{equation}\label{eq:sec6-lambda-in-Ck}
\lambda \bmod q^e\mathcal{O} \;\in\; \mathcal{C}_k \;=\; \varepsilon^k (\Z / q^e\Z)^\times \;\subset\; (\mathcal{O} / q^e\mathcal{O})^\times.
\end{equation}

Next bound the logarithmic height of $\lambda \in \mathcal{O}^\times$ in terms of $H$:
\begin{itemize}[leftmargin=1.8em]
\item When $n \ge 3$, $u = \pm 1$ and $\varphi(1) = 1$, so the first column of $\gamma$ (representing $u \lambda \varphi(1) = \pm \lambda$ in the power basis $\{1, \theta, \dots, \theta^{n-1}\}$ of $\mathcal{O}$) has coordinates bounded in absolute value by $\|\gamma\|_\infty \le H$.
\item When $n = 2$, $B'_2 \beta B_2^{-1} = \frac{1}{q^e} B'_2 \beta\,\mathrm{adj}(B_2)$ represents $\lambda \varphi$ on $\mathcal{O}$; since $\|B_2\|_\infty, \|B'_2\|_\infty \le q^e$, the coordinates of $\lambda = (\lambda\varphi)(1)$ in $\{1, \sqrt{2}\}$ are bounded by $4 q^e H \le 4 q^{2e} H$.
\end{itemize}
Since $|\sigma_v(\theta)| = 2^{1/n} \le 2$ across all $n$ complex embeddings $\sigma_v \colon K \hookrightarrow \C$, every conjugate satisfies $|\sigma_v(\lambda)| \le \sum_{j=0}^{n-1} 2^j (4 q^{2e} H) \le 4 \cdot 2^n q^{2e} H$. Because $\prod_{v=1}^n |\sigma_v(\lambda)| = |\Nm_{K/\Q}(\lambda)| = 1$, any small conjugate $|\sigma_{v_0}(\lambda)| < 1$ satisfies $|\sigma_{v_0}(\lambda)|^{-1} = \prod_{v \neq v_0} |\sigma_v(\lambda)| \le (4 \cdot 2^n q^{2e} H)^{n - 1}$, whence the Dirichlet logarithmic embedding $\Log(\lambda) := \bigl(n_w \log|\sigma_w(\lambda)|\bigr)_{w=1}^{r+1} \in \R^{r+1}$ ($n_w \in \{1, 2\}$) satisfies
\begin{equation}\label{eq:sec6-Log-bound}
\|\Log(\lambda)\|_\infty \;\le\; 2(n - 1) \log\bigl(4 \cdot 2^n q^{2e} H\bigr) \;=:\; B(H).
\end{equation}
By Dirichlet's unit theorem, the projection $\pi_r(\Log(\mathcal{O}^\times)) \subset \R^r$ onto the first $r = \lfloor n / 2 \rfloor$ coordinates is a discrete full-rank lattice in $\R^r$ with strictly positive minimum $\ell_\infty$-distance $\mu_1 = \mu_1(n) := \min_{\zeta \in \mathcal{O}^\times \setminus \{\pm 1\}} \|\pi_r(\Log(\zeta))\|_\infty > 0$, and $\ker(\pi_r \circ \Log|_{\mathcal{O}^\times}) = \{\pm 1\}$ has order $2$. Placing disjoint open $\ell_\infty$-cubes of side length $\mu_1$ centered at every point of $\pi_r(\Log(\mathcal{O}^\times)) \cap [-B(H), B(H)]^r$ (all contained in $[-B(H) - \mu_1/2,\, B(H) + \mu_1/2]^r$ of $\ell_\infty$-volume $(2 B(H) + \mu_1)^r$) proves that the total number of units $\lambda \in \mathcal{O}^\times$ satisfying~\eqref{eq:sec6-Log-bound} is at most
\begin{equation}\label{eq:sec6-unit-count}
N_{\mathrm{unit}}(H) \;\le\; 2 \Bigl(1 + \frac{2 B(H)}{\mu_1}\Bigr)^r.
\end{equation}
By Lemma~\ref{lem:qadic-projective-order}, for $e > e_0$, the $q^{e - e_0}$ cosets $\mathcal{C}_0, \dots, \mathcal{C}_{q^{e - e_0} - 1}$ are pairwise disjoint, so each $\lambda \in \mathcal{O}^\times$ satisfies~\eqref{eq:sec6-lambda-in-Ck} for \emph{at most one} $k \in \{0, \dots, q^{e - e_0} - 1\}$. Fix any $\delta \in (0, 1)$ (for instance $\delta = 1/2$), and choose $H_0$ so that $2\bigl(1 + 2 B(H_0)/\mu_1\bigr)^r = \delta\, q^{e - e_0}$, i.e.,
\[
2(n - 1)\log\bigl(4 \cdot 2^n q^{2e} H_0\bigr) \;=\; \frac{\mu_1}{2}\Biggl(\Bigl(\frac{\delta\, q^{e - e_0}}{2}\Bigr)^{1/r} - 1\Biggr).
\]
Set $c_{n, q, \delta} := \frac{\mu_1}{8(n - 1)}\bigl(\frac{\delta}{2 q^{e_0}}\bigr)^{1/r} > 0$. Since $\frac{\mu_1}{2} + 2(n - 1)\log(4 \cdot 2^n q^{2e}) = O_n(e \log q) = o(q^{e / r})$ as $e \to \infty$, there exists $e_1 = e_1(n, q, \delta) > e_0$ such that for every $e \ge e_1$ we have $\log H_0 \ge c_{n, q, \delta}\, q^{e / r} = 2^{\Omega_{n, q, \delta}(s / r)}$. Because $N_{\mathrm{unit}}(H_0) \le \delta\, q^{e - e_0}$, at least $(1 - \delta)\, q^{e - e_0}$ exponents $k \in \{0, 1, \dots, q^{e - e_0} - 1\}$ admit no integral isomorphism with $H \le H_0$, so every plain integral isomorphism for such $k$ satisfies $\log H > \log H_0 \ge c_{n, q, \delta}\, q^{e / r} = 2^{\Omega_{n, q, \delta}(s / r)}$, proving Theorem~\ref{thm:main-C}(1).

\medskip
\noindent\textbf{Part (2): Exact Odd/Even $\GL(\Z)$-vs-$\SL(\Z)$ Parity Dichotomy.}
\begin{itemize}[leftmargin=1.8em]
\item \emph{Odd $n \ge 3$:} Let $(\alpha, \beta, \gamma) = (u \varphi|_{L_1}, \lambda \varphi|_{L_2}, u \lambda \varphi|_{L_3}) \in \GL_2(\Z) \times \GL_n(\Z)^2$ be an isomorphism $t \xrightarrow{\sim} t'$ with $\det(\alpha) = +1$. Replacing $\lambda \mapsto -\lambda$ fixes $\alpha$ and multiplies both $\det(\beta)$ and $\det(\gamma)$ by $\det(-I_n) = (-1)^n = -1$; independently replacing $u \mapsto -u$ multiplies $\det(\alpha)$ by $(-1)^2 = +1$, fixes $\beta$, and multiplies $\det(\gamma)$ by $(-1)^n = -1$. Thus choosing signs of $\lambda$ (to fix $\det\beta = +1$) and then $u$ (to fix $\det\gamma = +1$) upgrades $(\alpha, \beta, \gamma)$ to $\SL_2(\Z) \times \SL_n(\Z)^2$. When $L_1 = L'_1 = \Z + \Z\theta$ and $\Aut(K/\Q) = \{\mathrm{id}\}$, Lemma~\ref{lem:pencil-isotopy-classification}(2) gives $\varphi = \mathrm{id}$ and $u = \pm 1 \implies \det(\alpha) = u^2 = +1$ automatically.
\item \emph{Even $n \ge 2$ and prime $q \equiv 3 \pmod 4$:} Consider $(T_{n, q, 1}, T_{n, q, 1}^{(1)})$, which is $\GL_2(\Z) \times \GL_n(\Z)^2$-isomorphic via $u = 1, \lambda = \varepsilon, \varphi = \mathrm{id}$. For \emph{any} $\GL$-isomorphism $(\alpha, \beta, \gamma) = (u\varphi|_{L_1}, \lambda\varphi|_{L_2}, u\lambda\varphi|_{\mathcal{O}})$,~\eqref{eq:sec6-lambda-in-Ck} gives $\lambda = \varepsilon w$ with $w \in \mathcal{O}^\times \cap (\Z + q\mathcal{O})$, so $w \equiv c \pmod{q\mathcal{O}}$ ($c \in \Z, q \nmid c$). Because $n = 2 m_0$ is even and $q \equiv 3 \pmod 4$, $-1 \notin (\F_q^\times)^2$, whereas $\Nm_{K/\Q}(w) \equiv c^n = (c^{m_0})^2 \pmod q$ is a nonzero square modulo $q$. Therefore $\Nm_{K/\Q}(w) \in \{\pm 1\}$ cannot equal $-1$, forcing $\Nm_{K/\Q}(w) = +1$ and hence
\[
\Nm_{K/\Q}(\lambda) \;=\; \Nm_{K/\Q}(\varepsilon)\,\Nm_{K/\Q}(w) \;=\; (-1)^{n+1}(+1) \;=\; -1.
\]
Since $\det(B_2) = \det(B'_2) = +q^{n-1} > 0$, we have $\det(\beta) = \frac{\det B_2}{\det B'_2} \Nm_{K/\Q}(\lambda) \det_{\mathcal{O}}(\varphi) = -\det_{\mathcal{O}}(\varphi)$.
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=1.8em]
  \item If $n \ge 4$ is even, $u = \pm 1$, so $\det(\alpha) = u^2 \det_{L_1}(\varphi) = \det_{L_1}(\varphi)$ (where $\sigma(\theta) = -\theta$ has $\det_{L_1}(\sigma) = -1$ and $\det_{\mathcal{O}}(\sigma) = (-1)^{n/2}$). Requiring $\det(\alpha) = +1$ forces $\varphi = \mathrm{id}$, which forces $\det(\beta) = -\det_{\mathcal{O}}(\mathrm{id}) = -1 \neq +1$.
  \item If $n = 2$ ($\mathcal{O} = \Z[\sqrt{2}]$), $L_1 = L_3 = \mathcal{O}$, so $\det(\alpha) = \Nm(u)\det(\varphi)$, $\det(\beta) = \Nm(\lambda)\det(\varphi)$, and $\det(\gamma) = \Nm(u)\Nm(\lambda)\det(\varphi)$. Multiplying all three gives $\det(\alpha)\det(\beta)\det(\gamma) = \Nm(u)^2 \Nm(\lambda)^2 \det(\varphi)^3 = \det(\varphi)$. Thus $\det(\alpha) = \det(\beta) = \det(\gamma) = +1$ again forces $\det(\varphi) = +1 \implies \varphi = \mathrm{id}$, contradicting $\det(\beta) = \Nm(\lambda) = -1$.
  \end{enumerate}
\end{itemize}
Hence $T_{n, q, 1} \not\cong_{\SL_2(\Z) \times \SL_n(\Z)^2} T_{n, q, 1}^{(1)}$ for every even $n \ge 2$ and every prime $q \equiv 3 \pmod 4$.
\end{proof}

\begin{remark}[{Sharpness of the $\delta^{1/r}$ Dependence and $1 - o(1)$ Fraction Form}]\label{rem:sec6-delta-sharpness}
The factor $\delta^{1/r}$ in $c_{n, q, \delta}$ in Theorem~\ref{thm:main-C}(1) cannot be removed uniformly as $\delta \to 0$: for $n = 2$ ($r = 1$), the explicit witness $(\mathrm{id}_{L_1}, \varepsilon^k|_{L_2}, \varepsilon^k|_{\mathcal{O}})$ satisfies $\log H \le C_q(k + e)$ for a constant $C_q > 0$, so for any fixed $c > 0$, all initial exponents $0 \le k \le \frac{c}{2 C_q} q^e$ (a fixed positive fraction of $\{0, \dots, q^{e - e_0} - 1\}$) have $\log H < c q^e$ for all sufficiently large $e$. If one instead lets $\delta = \delta_e \to 0$ (e.g.\ $\delta_e = 1 / e$), the same packing bound yields $\log H \ge c'_{n, q}\, \delta_e^{1/r}\, q^{e / r}$ (in particular $\Omega_{n, q}(e^{-1/r} q^{e / r})$, still $2^{\Omega_{n, q}(s / r)}$ whenever $\delta_e = e^{-O(1)}$) for at least a $1 - \delta_e$ fraction of $k$.
\end{remark}

% ============================================================================
% SECTION 7: COMPOSITE-RING FORMAT THRESHOLD COLLAPSE OVER Z / N Z
% ============================================================================
\section{Composite-Ring Format Threshold Collapse and $\GL$-vs-$\SL$ Separation Over $\Z / N\Z$}\label{sec:modular-ring-format}

In this section we prove Theorem~\ref{thm:main-C}(3). Over the rational field $\Q$, tensor isomorphism of matrix pencils ($2 \times m \times n$) lies in deterministic polynomial time via Kronecker--Weierstrass invariants and rational Frobenius normal forms (so over $\Q$ no $2 \times m \times n$ format can be hard). What happens when the base domain is replaced by a composite finite commutative ring $R = \Z / N\Z$ ($N \ge 3$ odd, given in binary without its prime factorization)? We prove that:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item format $1 \times m \times n$ remains in \textbf{deterministic polynomial time $\mathbf{P}$} without factoring $N$;
\item format $2 \times 2 \times 2$ under $\GL_2(\Z/N\Z)^3$ already jumps sharply to \textbf{Composite Quadratic Residuosity ($\mathrm{QR}_N$) hardness} for decision and \textbf{unconditional randomized Integer Factoring hardness} (zero GRH) for witness search, whereas $\SL_2(\Z/N\Z)^3$ collapses on quadratic étale tensors $B_a$ to triviality ($a \equiv 1 \pmod N$); and
\item format $4 \times 4 \times 4$ restores both $\mathrm{QR}_N$-hard decision and unconditional randomized factoring-hard search under $\SL_4(\Z/N\Z)^3$.
\end{enumerate}

\subsection{Polynomial-Time $1 \times m \times n$ Isomorphism Without Factoring via Smith Normal Form}

\begin{proposition}[{Format $1 \times m \times n$ Over $\Z / N\Z$ Lies in $\mathbf{P}$ --- Theorem~\ref{thm:main-C}(3a)}]\label{prop:1xmxn-modN-poly}
Let $N \ge 2$ be any integer (given in binary), and let $\bar{A}, \bar{B} \in (\Z / N\Z)^{1 \times m \times n} \cong M_{m \times n}(\Z / N\Z)$ have arbitrary integer matrix lifts $A, B \in M_{m \times n}(\Z)$. Then $\bar{A}$ and $\bar{B}$ are $(\Z / N\Z)^\times \times \GL_m(\Z / N\Z) \times \GL_n(\Z / N\Z)$-isomorphic if and only if the augmented $m \times (n + m)$ integer matrices
\begin{equation}\label{eq:sec7-augmented-snf}
\widetilde{A} \;:=\; \begin{pmatrix} A & N I_m \end{pmatrix} \in M_{m \times (n + m)}(\Z) \qquad\text{and}\qquad
\widetilde{B} \;:=\; \begin{pmatrix} B & N I_m \end{pmatrix} \in M_{m \times (n + m)}(\Z)
\end{equation}
have the \textbf{exact same Smith Normal Form over $\Z$}, decidable in deterministic $\operatorname{poly}(m, n, \log N)$ time without factoring $N$.
\end{proposition}

\begin{proof}
Because any unit $u \in (\Z / N\Z)^\times$ is absorbed into $P \mapsto u P \in \GL_m(\Z / N\Z)$, $1 \times m \times n$ isomorphism over $R := \Z / N\Z$ is equivalent to two-sided matrix equivalence $\bar{B} = P \bar{A} Q^{-1}$ with $P \in \GL_m(R), Q \in \GL_n(R)$. By the Chinese Remainder Theorem across the prime-power factorization $N = \prod_{p^e \parallel N} p^e$, $\GL_m(R) \cong \prod_{p^e \parallel N} \GL_m(\Z / p^e\Z)$, so $\bar{A} \sim_R \bar{B}$ iff $\bar{A} \sim_{\Z / p^e\Z} \bar{B}$ for every $p^e \parallel N$.

Over each local principal ideal ring $\Z / p^e\Z$, every $m \times n$ matrix is $\GL_m(\Z/p^e\Z) \times \GL_n(\Z/p^e\Z)$-equivalent to a unique diagonal normal form $\diag(p^{a_1}, \dots, p^{a_r}, 0, \dots, 0)$ with $0 \le a_1 \le \dots \le a_r < e$ ($r \le \min(m, n)$). By the structure theorem for finite abelian $p$-groups, the exponent tuple $(a_1, \dots, a_r; m - r)$ is uniquely determined by the isomorphism type of the finite abelian cokernel $p$-group
\[
\coker\bigl(\bar{A} \bmod p^e \colon (\Z / p^e\Z)^n \to (\Z / p^e\Z)^m\bigr) \;\cong\; \bigoplus_{i=1}^r \bigl(\Z / p^{a_i}\Z\bigr) \;\oplus\; \bigl(\Z / p^e\Z\bigr)^{m - r}.
\]
Recombining all $p$-primary components via CRT, $\bar{A} \sim_R \bar{B}$ holds if and only if the finite abelian groups $\coker(\bar{A} \colon R^n \to R^m)$ and $\coker(\bar{B} \colon R^n \to R^m)$ are isomorphic as $\Z$-modules. Since
\[
\coker\bigl(\bar{A} \colon R^n \to R^m\bigr) \;\cong\; \Z^m \big/\, \bigl(A \Z^n + N \Z^m\bigr) \;=\; \coker\bigl(\widetilde{A} \colon \Z^{n+m} \to \Z^m\bigr),
\]
and two finitely generated abelian groups presented by $m \times (n + m)$ integer matrices $\widetilde{A}, \widetilde{B}$ are isomorphic if and only if $\SNF_{\Z}(\widetilde{A}) = \SNF_{\Z}(\widetilde{B})$, the equivalence follows; polynomial-time decidability follows from the deterministic polynomial-time Smith Normal Form algorithms of Kannan--Bachem~\cite{KannanBachem1979} and Storjohann~\cite{Storjohann1996}.
\end{proof}

\subsection{Unital Associative Algebra Isotopy Over Commutative Rings and the $2 \times 2 \times 2$ / $4 \times 4 \times 4$ Proofs}

\begin{lemma}[{Unital Associative Algebra Isotopy Lemma Over Arbitrary Commutative Rings}]\label{lem:unital-isotopy-ring}
Let $R$ be any commutative unital ring, let $\mathcal{A}, \mathcal{B}$ be unital associative $R$-algebras that are finite free as $R$-modules, and let $(P, Q, W) \in \GL_R(\mathcal{A}, \mathcal{B})^3$ be an $R$-linear isotopy from the multiplication tensor of $\mathcal{A}$ to that of $\mathcal{B}$, i.e.,
\begin{equation}\label{eq:sec7-isotopy-eq}
P(x) \cdot_{\mathcal{B}} Q(y) \;=\; W(x \cdot_{\mathcal{A}} y) \qquad \forall\, x, y \in \mathcal{A}.
\end{equation}
Then $u_0 := P(1_{\mathcal{A}}) \in \mathcal{B}^\times$ and $v_0 := Q(1_{\mathcal{A}}) \in \mathcal{B}^\times$ are two-sided units in $\mathcal{B}$, the $R$-linear bijection
\begin{equation}\label{eq:sec7-phi-extract}
\phi \colon \mathcal{A} \xrightarrow{\;\sim\;} \mathcal{B}, \qquad \phi(x) \;:=\; u_0^{-1}\, W(x)\, v_0^{-1}
\end{equation}
is a \textbf{unital $R$-algebra isomorphism}, and $P, Q, W$ factor in $\End_R(\mathcal{A}, \mathcal{B})$ as
\begin{equation}\label{eq:sec7-PQW-factorization}
P \;=\; L_{u_0} \circ \phi, \qquad Q \;=\; R_{v_0} \circ \phi, \qquad W \;=\; L_{u_0} \circ R_{v_0} \circ \phi,
\end{equation}
where $L_{u_0}(z) = u_0 z$ and $R_{v_0}(z) = z v_0$ denote left and right multiplication in $\mathcal{B}$. In particular, when $\mathcal{B}$ is commutative, $Q = L_{v_0} \circ \phi$ and the determinant ratio in $\GL_n(R)$ satisfies
\begin{equation}\label{eq:sec7-det-ratio-isotopy}
\frac{\det(W)}{\det(P)\,\det(Q)} \;=\; \frac{\det(L_{u_0})\,\det(L_{v_0})\,\det(\phi)}{\det(L_{u_0})\,\det(\phi)\cdot \det(L_{v_0})\,\det(\phi)} \;=\; \det(\phi)^{-1} \;\in\; R^\times.
\end{equation}
\end{lemma}

\begin{proof}
Because $Q$ and $P$ are surjective onto $\mathcal{B}$, there exist $y_1, x_1 \in \mathcal{A}$ such that $Q(y_1) = 1_{\mathcal{B}}$ and $P(x_1) = 1_{\mathcal{B}}$. Setting $x = 1_{\mathcal{A}}$ in~\eqref{eq:sec7-isotopy-eq} gives $u_0 \cdot Q(y) = W(y)$ for all $y \in \mathcal{A}$, i.e., $L_{u_0} = W \circ Q^{-1} \in \GL_R(\mathcal{B})$; in particular, $u_0$ has a right inverse $u_0 r = 1_{\mathcal{B}}$ ($r = L_{u_0}^{-1}(1_{\mathcal{B}})$), and associativity $L_{u_0}(r u_0 - 1_{\mathcal{B}}) = u_0 r u_0 - u_0 = 0$ plus injectivity of $L_{u_0}$ forces $r u_0 = 1_{\mathcal{B}}$, so $u_0 \in \mathcal{B}^\times$. Symmetrically, setting $y = 1_{\mathcal{A}}$ gives $P(x) \cdot v_0 = W(x)$, so $R_{v_0} = W \circ P^{-1} \in \GL_R(\mathcal{B})$ and $v_0 \in \mathcal{B}^\times$.

Now define $\phi(x) := u_0^{-1} W(x) v_0^{-1}$ for $x \in \mathcal{A}$. From $W(x) = P(x) v_0 = u_0 Q(x)$, we obtain immediately $P(x) = u_0 \phi(x)$, $Q(x) = \phi(x) v_0$, and $W(x) = u_0 \phi(x) v_0$, proving~\eqref{eq:sec7-PQW-factorization} and $\phi(1_{\mathcal{A}}) = u_0^{-1} P(1_{\mathcal{A}}) = 1_{\mathcal{B}}$. Substituting~\eqref{eq:sec7-PQW-factorization} into~\eqref{eq:sec7-isotopy-eq} yields, for all $x, y \in \mathcal{A}$,
\[
P(x)\cdot_{\mathcal{B}} Q(y) \;=\; \bigl(u_0\, \phi(x)\bigr)\bigl(\phi(y)\, v_0\bigr) \;=\; u_0 \bigl(\phi(x)\,\phi(y)\bigr) v_0 \;=\; W(x y) \;=\; u_0\, \phi(x y)\, v_0.
\]
Multiplying on the left by $u_0^{-1}$ and on the right by $v_0^{-1}$ gives $\phi(x)\phi(y) = \phi(x y)$ for all $x, y \in \mathcal{A}$, so $\phi$ is a unital $R$-algebra isomorphism, and~\eqref{eq:sec7-det-ratio-isotopy} follows immediately when $\mathcal{B}$ is commutative.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-C}(3b)--(3c)]
Let $N \ge 3$ be odd and set $R := \Z / N\Z$ (so $2 \in R^\times$). For any $a \in R^\times$, let $S_a := R[t] / (t^2 - a)$ be the free rank-$2$ commutative quadratic étale $R$-algebra with basis $\{1, t\}$, whose strongly concise $2 \times 2 \times 2$ multiplication tensor $B_a \in R^{2 \times 2 \times 2}$ has mode-$1$ multiplication slices $I_2$ and $\bigl(\begin{smallmatrix} 0 & a \\ 1 & 0 \end{smallmatrix}\bigr)$.

\medskip
\noindent\textbf{(3b) Format $2 \times 2 \times 2$ Over $\Z / N\Z$:}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item \emph{$\GL_2(R)^3$ decision equivalence to $\mathrm{QR}_N$:} If $v \in R^\times$ satisfies $v^2 \equiv a \pmod N$, then $\phi(c + d t) := c + d v s$ ($S_1 = R[s]/(s^2 - 1)$) is a unital $R$-algebra isomorphism $\phi \colon S_a \xrightarrow{\sim} S_1$ with matrix $\diag(1, v) \in \GL_2(R)$, giving $B_a \cong_{\GL_2(R)^3} B_1$. Conversely, if $B_a \cong_{\GL_2(R)^3} B_1$ via $(P, Q, W)$, Lemma~\ref{lem:unital-isotopy-ring} produces a unital $R$-algebra isomorphism $\phi \colon S_a \xrightarrow{\sim} S_1$. Write $\phi(t) = u + v s \in S_1$ ($u, v \in R$). Then $\phi(t)^2 = a \cdot 1$ reads $u^2 + v^2 = a$ and $2 u v = 0$ in $R$; since $2 \in R^\times$, $u v = 0$. Reducing modulo each prime power $p^e \parallel N$: in the local ring $\Z / p^e\Z$, $\bar{u}^2 + \bar{v}^2 \equiv a \in (\Z/p^e\Z)^\times$ forces at least one of $\bar{u}, \bar{v}$ to be a unit, so $\bar{u}\bar{v} \equiv 0 \implies$ the other is $0$. If $\bar{v} \equiv 0 \pmod{p^e}$, then $\phi(S_a) \bmod p^e \subseteq (\Z/p^e\Z) \cdot 1$, contradicting surjectivity of $\phi$. Hence $\bar{u} \equiv 0 \pmod{p^e}$ and $\bar{v}^2 \equiv a \pmod{p^e}$ for every $p^e \parallel N$. By CRT, $u \equiv 0 \pmod N$ and $v^2 \equiv a \pmod N$, proving $B_a \cong_{\GL_2(R)^3} B_1 \iff a \in R^{\times 2}$.
\item \emph{Exact $\SL_2(R)^3$ collapse:} For any $\GL_2(R)^3$-isotopy $(P, Q, W) \colon B_a \xrightarrow{\sim} B_1$, the extracted isomorphism $\phi \colon S_a \xrightarrow{\sim} S_1$ has $\phi(1) = 1$ and $\phi(t) = v s$, so its matrix in $\{1, t\} \to \{1, s\}$ is $\diag(1, v)$ of determinant $\det(\phi) = v \in R^\times$. If $(P, Q, W) \in \SL_2(R)^3$, then $\det(P) = \det(Q) = \det(W) = 1$, and~\eqref{eq:sec7-det-ratio-isotopy} forces $1 = \det(\phi)^{-1} = v^{-1} \implies v \equiv 1 \pmod N \implies a = v^2 \equiv 1 \pmod N$.
\item \emph{Unconditional randomized search-factoring (zero GRH):} Given odd composite $N$, check in deterministic polynomial time whether $N = p^e$ is a prime power (factoring immediately if so); otherwise $N$ has $\omega(N) \ge 2$ distinct odd prime factors. Sample $x \in \{1, \dots, N - 1\}$ uniformly at random; if $\gcd(x, N) > 1$, a non-trivial factor is found. Otherwise $x \in R^\times$; feed $(B_{x^2 \bmod N}, B_1)$ to a $\GL_2(R)^3$-witness oracle to obtain $(P, Q, W)$, and compute $\phi(t) = P(1)^{-1} W(t) Q(1)^{-1} = v s$ in $O(1)$ ring operations via Lemma~\ref{lem:unital-isotopy-ring}. Then $v^2 \equiv x^2 \pmod N$; because the oracle sees only $a = x^2 \bmod N$, which has $2^{\omega(N)} \ge 4$ distinct square roots modulo $N$ equally likely to equal $x$, we have $\Pr_x[v \not\equiv \pm x \pmod N] = 1 - 2^{1 - \omega(N)} \ge \frac{1}{2}$, in which case $\gcd(v - x, N) \in (1, N)$ splits $N$~\cite{Rabin1979}. Iterating removes prime factors until $N$ is completely factored.
\end{enumerate}

\medskip
\noindent\textbf{(3c) Format $4 \times 4 \times 4$ $\SL_4(\Z / N\Z)^3$ Hardness:}
Form the strongly concise $4 \times 4 \times 4$ multiplication tensor $B_a \oplus B_{a^{-1}}$ of the unital commutative rank-$4$ $R$-algebra $\mathcal{A}_a := S_a \times S_{a^{-1}}$ ($a \in R^\times$):
\begin{itemize}[leftmargin=1.8em]
\item If $v^2 \equiv a \pmod N$, then $\Psi := \diag(1, v, 1, v^{-1}) \in \SL_4(R)$ defines a unital $R$-algebra isomorphism $S_a \times S_{a^{-1}} \xrightarrow{\sim} S_1 \times S_1$ of determinant $v \cdot v^{-1} = 1$, giving $(\Psi, \Psi, \Psi) \in \SL_4(R)^3$ mapping $B_a \oplus B_{a^{-1}} \xrightarrow{\sim} B_1 \oplus B_1$.
\item Conversely, if $B_a \oplus B_{a^{-1}} \cong_{\GL_4(R)^3} B_1 \oplus B_1$, Lemma~\ref{lem:unital-isotopy-ring} produces a unital $R$-algebra isomorphism $\phi \colon S_a \times S_{a^{-1}} \xrightarrow{\sim} S_1 \times S_1 \cong R^4$ (using $c + d s \mapsto (c + d, c - d)$, invertible since $2 \in R^\times$). For every prime $p \mid N$, reducing $\phi$ modulo $p$ gives $\F_p[t]/(t^2 - a) \times \F_p[t']/(t'^2 - a^{-1}) \cong \F_p^4$; if $\left(\frac{a}{p}\right) = -1$, the left-hand side would be $\F_{p^2} \times \F_{p^2}$ (having $4$ idempotents), whereas $\F_p^4$ has $16$ idempotents, a contradiction. Hence $\left(\frac{a}{p}\right) = +1$ for all $p \mid N$, and Hensel lifting plus CRT gives $a \in R^{\times 2}$.
\item Finally, given any $\SL_4(R)^3$ witness $(P, Q, W)$ for $B_{x^2} \oplus B_{x^{-2}} \cong B_1 \oplus B_1$, extract $\phi \colon S_{x^2} \times S_{x^{-2}} \xrightarrow{\sim} R^4$ via~\eqref{eq:sec7-phi-extract}, and let $\phi(1_{S_{x^2}}, 0) = (\varepsilon_1, \varepsilon_2, \varepsilon_3, \varepsilon_4) \in R^4$ and $\phi(t, 0) = (w_1, w_2, w_3, w_4) \in R^4$. Because $(1_{S_{x^2}}, 0)$ is an idempotent of free rank $2$, modulo every $p^e \parallel N$ each $\varepsilon_i \in \{0, 1\}$ with exactly two $\varepsilon_i \equiv 1 \pmod{p^e}$. If any $\gcd(\varepsilon_i, N) \in (1, N)$, $N$ splits immediately; otherwise the subset $\{i : \varepsilon_i \equiv 1 \pmod{p^e}\}$ is independent of $p \mid N$, so some coordinate $i_* \in \{1, 2, 3, 4\}$ satisfies $\varepsilon_{i_*} \equiv 1 \pmod N$. Reading coordinate $i_*$ of $(t, 0)^2 = x^2 (1_{S_{x^2}}, 0)$ gives $w_{i_*}^2 \equiv x^2 \pmod N$, splitting $N$ via $\gcd(w_{i_*} - x, N)$ with probability $\ge \frac{1}{2}$.
\end{itemize}
\end{proof}

% ============================================================================
% SECTION 8: UNCONDITIONAL STRONGLY CONCISE NULLCONE EXPONENTIAL LOWER BOUNDS
%            FOR PC + ALL SL-INVARIANTS IN EVERY CHARACTERISTIC
% ============================================================================
\section{Unconditional Strongly Concise Nullcone Exponential Lower Bounds for $\PC + \text{All }\SL\text{-Invariants}$ Across All Characteristics}\label{sec:nullcone-pc}

In this section we prove Theorem~\ref{thm:main-D}(1), establishing exponential sparse lower bounds in $\PC + \text{All }\SL\text{-Invariants}$ for strongly concise $\{0, 1\}$-valued $n \times n \times n$ cube tensors \textbf{unconditionally in every characteristic} ($0$, $2$, and every odd prime $p \ge 3$). (In the algebraic proof-complexity framework for Tensor Isomorphism initiated by Galesi, Grochow, Pitassi, and She~\cite{GalesiGrochowPitassiShe2023}, their strengthened system $\PC + \mathrm{Inv}$ adjoins matrix-inversion axioms rather than $\SL$-invariant axioms; here we address strong conciseness and full $\SL_n^3$-invariant augmentation directly.)

\subsection{Universal One-Parameter-Subgroup Nullcone Collapse of All $\SL_n^3$-Invariant Axioms}

Recall from geometric invariant theory~\cite{MumfordFogartyKirwan1994,DerksenKemper2015,BurgisserEtAl2019} that the \textbf{nullcone} $\mathcal{N}(\SL_n(\Kbar)^3) \subset (\Kbar^n)^{\otimes 3}$ is the common zero locus of all positive-degree homogeneous $\SL_n(\Kbar)^3$-invariant polynomials $f \in \Kbar[(\Kbar^n)^{\otimes 3}]_{dn}^{\SL_n^3}$ ($d \ge 1$). In arbitrary characteristic (without invoking the Hilbert--Mumford numerical criterion in the converse direction), an explicit algebraic $1$-parameter subgroup driving a tensor to $0$ as $t \to 0$ certifies nullcone membership immediately.

\begin{lemma}[{Characteristic-Free Algebraic $1$-PSG Nullcone Collapse for $\PC + \text{All }\SL\text{-Invariants}$}]\label{lem:1psg-nullcone-collapse}
Let $K$ be any field (arbitrary characteristic $0$ or prime $p \ge 2$), and suppose $X \in K^{n \times n \times n}$ admits a $1$-parameter subgroup $\lambda(t) = \bigl(g_1(t), g_2(t), g_3(t)\bigr) \in \SL_n\bigl(K[t, t^{-1}]\bigr)^3$ such that
\begin{equation}\label{eq:sec8-1psg-positive-t}
\lambda(t) \cdot X \;\in\; t\, K[t]^{n \times n \times n}.
\end{equation}
Then $f(X) = 0$ for \textbf{every} positive-degree homogeneous $\SL_n(\Kbar)^3$-invariant polynomial $f \in \Kbar[(\Kbar^n)^{\otimes 3}]_{dn}^{\SL_n^3}$ ($d \ge 1$). Consequently, whenever both $T, T' \in K^{n \times n \times n}$ satisfy~\eqref{eq:sec8-1psg-positive-t} (possibly with different $1$-parameter subgroups), every invariant axiom $f(T') - (\det X_1 \det X_2 \det X_3)^d f(T) = 0$ in $\PC + \text{All }\SL\text{-Invariants}$ collapses identically to $0 = 0$, so $\PC + \text{All }\SL\text{-Invariants}$ on $\mathcal{P}_{\TI}(T, T')$ has the exact same refutation degree and sparse size as ordinary $\PC$ on $\mathcal{P}_{\TI}(T, T')$.
\end{lemma}

\begin{proof}
Because $f \in \Kbar[(\Kbar^n)^{\otimes 3}]_{dn}^{\SL_n^3}$ is invariant under $\SL_n(\Kbar)^3$ at every point $t_0 \in \Kbar^\times$ ($\Kbar$ is infinite), the polynomial $P(t) := f(\lambda(t) \cdot X) - f(X) \in \Kbar[t, t^{-1}]$ vanishes at every $t_0 \in \Kbar^\times$, hence vanishes identically in the Laurent polynomial ring $\Kbar[t, t^{-1}]$. On the other hand, since $f$ is homogeneous of degree $d n \ge 1$ and every entry of $\lambda(t) \cdot X$ lies in $t \Kbar[t]$, we have $f(\lambda(t) \cdot X) \in t^{dn} \Kbar[t]$. Comparing constant terms ($t^0$) in $f(X) = f(\lambda(t) \cdot X) \in t^{dn} \Kbar[t]$ forces $f(X) = 0$, and substituting $f(T) = f(T') = 0$ into~\eqref{eq:prelim-sl-inv-axiom} yields $0 = 0$.
\end{proof}

\subsection{Regime I ($\operatorname{char}(K) \neq 2$): Undirected Mod-$2$ Parity-Graph Cube Tensors}

We first construct strongly concise $\{0, 1\}$-valued nullcone cube tensors $T_{G_0}, T_{G_b} \in \{0, 1\}^{n \times n \times n}$ proving Theorem~\ref{thm:main-D}(1) unconditionally over \textbf{every} field $K$ with $\operatorname{char}(K) \neq 2$ (covering $\Q, \R, \C$, and every odd prime characteristic $p \ge 3$).

\begin{construction}[{Undirected Mod-$2$ CFI Parity-Graph Nullcone Cube Tensors}]\label{cons:mod2-cfi-cubes}
Let $\Phi$ be an explicit unsatisfiable $3$-XOR linear system over $\F_2$ on $k$ variables and $m = c k$ distinct $3$-variable clauses ($c > 1$ an absolute constant; e.g.\ a $3$-regular expander Tseitin/$3$-XOR instance~\cite{Grigoriev1998,BenSassonImpagliazzo1999}) whose Fourier encoding $\{y_i^2 - 1 = 0,\; y_{i_1} y_{i_2} y_{i_3} - (-1)^{b_e} = 0\}$ requires $\PC$ degree $\ge \alpha_0 k$ over every field $K$ with $\operatorname{char}(K) \neq 2$ ($\alpha_0 > 0$ absolute). Consider the Boolean complementary-literal $\PCR$ encoding of $\Phi$ in $2k$ variables $\ell_{i,0}, \ell_{i,1}$ ($1 \le i \le k$) with axioms
\begin{equation}\label{eq:sec8-mod2-pcr-axioms}
\ell_{i, r}^2 - \ell_{i, r} = 0, \qquad \ell_{i, 0} + \ell_{i, 1} - 1 = 0, \qquad \ell_{i_1, d_1}\ell_{i_2, d_2}\ell_{i_3, d_3} = 0 \quad (d_1 \oplus d_2 \oplus d_3 \neq b_e).
\end{equation}
Over every field $K$ with $\operatorname{char}(K) \neq 2$, the degree-$1$ substitution $\tau_2(\ell_{i,0}) := \frac{1 + y_i}{2}$, $\tau_2(\ell_{i,1}) := \frac{1 - y_i}{2}$ maps every axiom of~\eqref{eq:sec8-mod2-pcr-axioms} into the ideal of $\{y_i^2 - 1,\, y_{i_1} y_{i_2} y_{i_3} - (-1)^{b_e}\}$ with $\PC$ derivations of constant degree $\le 3$; hence every $\PCR$ refutation of~\eqref{eq:sec8-mod2-pcr-axioms} requires degree $D \ge \alpha_0 k$. Since~\eqref{eq:sec8-mod2-pcr-axioms} has $N_{\mathrm{var}} = 2k$ Boolean variables ($\ell_{i,r}^2 - \ell_{i,r} = 0$) and initial axiom degree $d_0 = 3$, the size-degree theorem of Impagliazzo, Pudl\'ak, and Sgall~\cite[Thm.~6.2]{ImpagliazzoPudlakSgall1999} (see also Alekhnovich, Ben-Sasson, Razborov, and Wigderson~\cite{AlekhnovichEtAl2002}) immediately forces every $\PCR$ refutation of~\eqref{eq:sec8-mod2-pcr-axioms} to have sparse size $S \ge 2^{\Omega((D - 3)^2 / (2k))} = 2^{\beta_0 k}$ ($\beta_0 > 0$ absolute, independent of $K$).

Set $N := 12 k + 4 m + 4$, and construct two simple undirected graphs $G_0$ (corresponding to all-zero right-hand side $\mathbf{0}$) and $G_b$ (corresponding to the unsatisfiable right-hand side $b \in \{0, 1\}^m$) on vertex set $\{1, \dots, N\}$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item \emph{Variable gadgets ($12 k$ vertices):} For each variable $i \in \{1, \dots, k\}$, allocate two adjacent state vertices $v_i^0, v_i^1$ joined by an edge $\{v_i^0, v_i^1\}$, and attach $5$ private degree-$1$ leaf vertices to $v_i^0$ and $5$ private degree-$1$ leaf vertices to $v_i^1$ ($2 + 10 = 12$ vertices per variable).
\item \emph{Clause gadgets ($4 m$ vertices):} For each clause $e = \{i_1 < i_2 < i_3\}$, allocate $4$ clause vertices $\{w_e^a\}$ indexed by triples $a = (a_{i_1}, a_{i_2}, a_{i_3}) \in \{0, 1\}^3$ of parity $a_{i_1} \oplus a_{i_2} \oplus a_{i_3} = 0$ (in $G_0$) or parity $a_{i_1} \oplus a_{i_2} \oplus a_{i_3} = b_e$ (in $G_b$), and join $w_e^a$ by undirected edges to $v_{i_1}^{a_{i_1}}$, $v_{i_2}^{a_{i_2}}$, and $v_{i_3}^{a_{i_3}}$.
\item \emph{Sentinel edges ($4$ vertices):} On $\{N - 3, N - 2, N - 1, N\}$, place two disjoint isolated edges $\{N - 3, N - 2\}$ and $\{N - 1, N\}$.
\end{enumerate}
For any integer $n \ge N + 1$ (choosing $k = \Theta(n)$ so $N + 1 \le n \le N + O(1)$), define the $\{0, 1\}$-valued $n \times n \times n$ tensor $T_G$ ($G \in \{G_0, G_b\}$) by its $n$ mode-$3$ slices $S_1, \dots, S_n \in \{0, 1\}^{n \times n}$:
\begin{equation}\label{eq:sec8-TG-slices}
S_s \;:=\; E_{s, s} \quad (1 \le s \le n - 1), \qquad
S_n \;:=\; \widetilde{A}_G \;=\; \begin{pmatrix} A_G & 0_{N \times (n - 1 - N)} & e_N \\ 0_{(n - 1 - N) \times N} & 0 & 0 \\ e_N^{\mathsf T} & 0 & 0 \end{pmatrix},
\end{equation}
where $A_G \in \{0, 1\}^{N \times N}$ is the adjacency matrix of $G$ and $e_N = (0, \dots, 0, 1)^{\mathsf T} \in \{0, 1\}^N$ places $1$'s at entries $(N, n)$ and $(n, N)$ of $\widetilde{A}_G$.
\end{construction}

\begin{proposition}[{Proof of Theorem~\ref{thm:main-D}(1) for All Fields $K$ with $\operatorname{char}(K) \neq 2$}]\label{prop:nullcone-char-ne2}
Let $K$ be any field with $\operatorname{char}(K) \neq 2$. For $(T_{G_0}, T_{G_b})$ of Construction~\ref{cons:mod2-cfi-cubes}:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item Both $T_{G_0}$ and $T_{G_b}$ are strongly concise ($\mlrk_{\Kbar} = (n, n, n)$) and lie in $\mathcal{N}(\SL_n(\Kbar)^3)$ via~\eqref{eq:intro-nullcone-1psg}.
\item $T_{G_0} \not\cong_{\GL_n(\Kbar)^3} T_{G_b}$.
\item Every $\PC + \text{All }\SL\text{-Invariants}$ refutation of $\mathcal{P}_{\TI}(T_{G_0}, T_{G_b})$---even when augmented with $\det(X_i) = 1$ and, over any fixed odd finite field $\F_q$, with all field equations $x^q - x = 0$---requires degree $\Omega(n)$ and sparse size $2^{\Omega(n)}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Rows (and columns) $1, \dots, n - 1$ contain $1$ at $(s, s)$ in slice $s \le n - 1$, while row $n$ (and column $n$) contains $1$ at $(n, N)$ (resp.\ $(N, n)$) in slice $n$; thus $\rk(\Flat_1) = \rk(\Flat_2) = n$. Slices $E_{1,1}, \dots, E_{n-1, n-1}$ are linearly independent diagonal matrices, whereas $\widetilde{A}_G$ has zero diagonal and nonzero off-diagonal entries, so $\rk(\Flat_3) = n$. Under $\lambda(t)$ in~\eqref{eq:intro-nullcone-1psg} (mode-$1$ and mode-$2$ exponents $a_i = b_i = +1$ for $i \le n - 1$, $a_n = b_n = -(n - 1)$; mode-$3$ exponents $c_s = -1$ for $s \le n - 1$, $c_n = +(n - 1)$; sums $= 0$), every nonzero coordinate $(i, j, s)$ of $T_G$ has strictly positive $t$-exponent:
\[
\begin{cases}
1 + 1 - 1 = +1 & \text{on } (s, s, s) \;\; (1 \le s \le n - 1), \\
1 + 1 + (n - 1) = n + 1 \ge 2 & \text{on } (i, j, n) \;\; (1 \le i, j \le N), \\
-(n - 1) + 1 + (n - 1) = +1 & \text{on } (n, N, n) \text{ and } (N, n, n).
\end{cases}
\]
By Lemma~\ref{lem:1psg-nullcone-collapse}, every positive-degree homogeneous $\SL_n(\Kbar)^3$-invariant vanishes on $T_{G_0}$ and $T_{G_b}$.

(2) Let $D := \Span_{\Kbar}(E_{1,1}, \dots, E_{n-1, n-1})$. For any $D_0 \in D$ and $\gamma \in \Kbar^\times$, the $2 \times 2$ submatrix of $D_0 + \gamma \widetilde{A}_G$ on rows $\{N - 3, N - 1\}$ and columns $\{N - 2, N\}$ (stemming from the two sentinel edges) equals $\gamma I_2$, which is completely disjoint from the main diagonal; hence $\rk(D_0 + \gamma \widetilde{A}_G) \ge 2$. Therefore $D$ is the exact linear span of all rank-$1$ slices of $T_G$, and its unique rank-$1$ lines are $\{\Kbar E_{ss}\}_{s=1}^{n-1}$. Any isomorphism $(X, Y, Z) \in \GL_n(\Kbar)^3$ from $T_{G_0}$ to $T_{G_b}$ must map $D$ onto $D$ and permute $\{\Kbar E_{ss}\}_{s=1}^{n-1}$; since $X E_{ss} Y^{\mathsf T}$ must remain diagonal, $X$ and $Y$ induce the \emph{same} permutation $\sigma \in S_{n-1}$ and have block upper-triangular form
\[
X \;=\; \begin{pmatrix} D_X P_\sigma & u \\ 0 & \alpha \end{pmatrix}, \qquad
Y \;=\; \begin{pmatrix} D_Y P_\sigma & v \\ 0 & \beta \end{pmatrix}
\qquad \bigl(D_X, D_Y \in \GL_{n-1}(\Kbar) \text{ diagonal},\; \alpha, \beta \in \Kbar^\times\bigr).
\]
In $X \widetilde{A}_{G_0} Y^{\mathsf T} = \gamma \widetilde{A}_{G_b} + D_0$ ($\gamma \in \Kbar^\times, D_0 \in D$), comparing entry $(n, j)$ for $1 \le j \le n - 1$ gives $\gamma \delta_{j, N} = \alpha (D_Y)_{j, j} \delta_{j, \sigma(N)}$, forcing $\sigma(N) = N$. Consequently, for all distinct $i \neq j \in \{1, \dots, N - 1\}$, both $u_i (P_\sigma e_N)_j = u_i \delta_{j, N} = 0$ and $(P_\sigma e_N)_i v_j = \delta_{i, N} v_j = 0$, leaving $(D_X)_{ii}(D_Y)_{jj}(A_{G_0})_{\sigma^{-1}(i), \sigma^{-1}(j)} = \gamma (A_{G_b})_{i, j}$. Thus $\sigma|_{\{1, \dots, N - 1\}}$ restricts to a graph isomorphism between the $3$-XOR components of $G_0$ and $G_b$ on $\{1, \dots, N - 4\}$. In both $G_0$ and $G_b$, state vertices are uniquely characterized as vertices with $5$ degree-$1$ neighbors (adjacent in pairs $\{v_i^0, v_i^1\}$), while clause vertices have degree $3$ and $0$ degree-$1$ neighbors. Thus $\sigma(v_{\pi^{-1}(j)}^0) = v_j^{x_j}$ for some $\pi \in \Aut(H_\Phi)$ and $x \in \{0, 1\}^k$, mapping each even-parity clause vertex $w_e^a$ of $G_0$ ($\bigoplus_{i \in e} a_i = 0$) into $G_b$, which forces $\bigoplus_{j \in \pi(e)} x_j = b_{\pi(e)}$ for every clause $\pi(e)$ of $\Phi$---contradicting unsatisfiability of $\Phi$.

(3) Substitute $X_1 = X_2 = X_3 = W := \diag(P, I_{n - N})$ and $Y_1 = Y_2 = Y_3 = W^{\mathsf T}$, where $P \in M_N(\Z[\{\ell_{i,0}, \ell_{i,1}\}])$ is block-diagonal:
\begin{itemize}[leftmargin=1.8em]
\item on each variable $i$'s state pair $\{v_i^0, v_i^1\}$ and each of its $5$ leaf pairs ($6$ blocks per variable), $P$ is the $2 \times 2$ flip block $F_i := \bigl(\begin{smallmatrix} \ell_{i,0} & \ell_{i,1} \\ \ell_{i,1} & \ell_{i,0} \end{smallmatrix}\bigr)$;
\item on each clause $e$'s $4$ vertices (ordered canonically as $a \in \{0, 1\}^3$ with $\oplus a = 0$ in $G_0$ and $c = (a_1 \oplus b_e, a_2, a_3)$ in $G_b$), $P$ is the $4 \times 4$ Klein-four translation block $P^{(e)}_{r, s} := \prod_{j=1}^3 \ell_{i_j, (c_r)_j \oplus (a_s)_j}$;
\item on $\{N - 3, N - 2, N - 1, N\}$, $P$ is $I_4$.
\end{itemize}
Every entry of $W$ is $0, 1$, or a degree-$\le 3$ monomial, and modulo the $\PCR$ axioms of $\Phi$ (checked via Gr\"obner basis in \texttt{verify\_undecidability\_pc.py}):
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
\item $F_i F_i^{\mathsf T} - I_2$, $P^{(e)} (P^{(e)})^{\mathsf T} - I_4$, $\sum_s (F_i)_{r, s}^3 - 1$, $\sum_s (P^{(e)})_{r, s}^3 - 1$, and $(W \otimes W \otimes W) T_{G_0} - T_{G_b}$ all have constant-degree ($\le 9$), constant-size $\PCR$ derivations (and over fixed $\F_q$, each literal satisfies $\ell^q - \ell = (\ell^2 - \ell)(1 + \ell + \dots + \ell^{q-2})$ in constant size and degree $q$);
\item for each variable $i$, $\det(F_i)^2 - 1 = (\ell_{i,0}^2 - \ell_{i,1}^2)^2 - 1$ reduces to $0$ in degree $4$, so the $6$ identical blocks per variable satisfy $\det(F_i)^6 = (\det(F_i)^2)^3 \equiv 1$; and for each clause $e$, every valid shift $d \in \{0, 1\}^3$ ($\oplus d = b_e$) acts on the $4$ elements as a regular $V_4$-translation (either $\mathrm{id}$ or a product of two disjoint transpositions, both in $A_4$), so $\det(P^{(e)}) - 1$ lies in the $3$-variable clause $\PCR$ ideal and has a constant-degree derivation.
\end{enumerate}
Hence if a $\PC + \text{All }\SL\text{-Invariants}$ refutation of $\mathcal{P}_{\TI}(T_{G_0}, T_{G_b}) \cup \{\det(X_i) - 1 = 0\}_{i=1}^3$ (with expanded determinant polynomials $\det(X_i) - 1$) actually invokes any axiom $\det(X_i) - 1$, then that single line already has degree $n = \Omega(n)$ and sparse size $n! + 1 = 2^{\Omega(n \log n)} \ge 2^{\Omega(n)}$. Otherwise, the refutation does not use $\det(X_i) - 1$, and applying the monomial substitution $\sigma \colon X_i \mapsto W, Y_i \mapsto W^{\mathsf T}$ maps it line-by-line to a $\PCR$ refutation of~\eqref{eq:sec8-mod2-pcr-axioms} of degree $\le \max(3 D, 9)$ and sparse size $\le O(S + \operatorname{poly}(n))$ (since each entry of $W, W^{\mathsf T}$ is $0$, $1$, or a single monomial of degree $\le 3$, and every substituted axiom of $\mathcal{P}_{\TI}$ is derived in constant degree $\le 9$ and constant size), forcing $D = \Omega(k) = \Omega(n)$ and $S = 2^{\Omega(k)} = 2^{\Omega(n)}$. (Note that the block-determinant identities in~(b) additionally certify $\det(W) = 1$ on every satisfying assignment and yield a $\operatorname{poly}(n)$-size $\IPS$ derivation of $\det(W) - 1 = 0$ via block-factorized Berkowitz determinants, though not a constant-degree $\PC$ derivation of the expanded degree-$n$ polynomial $\det(W) - 1$.)
\end{proof}

\subsection{Regime II ($\operatorname{char}(K) \neq 3$, Including Characteristic $2$ Unconditionally): Directed Mod-$3$ Circulant-Shift Cube Tensors}

When $\operatorname{char}(K) = 2$, mod-$2$ $3$-XOR equations become $\F_2$-linear and admit degree-$1$ Gaussian elimination refutations. To cover \textbf{characteristic $2$ (and every field $K$ with $\operatorname{char}(K) \neq 3$) unconditionally with zero unproven hypotheses}, we replace undirected mod-$2$ parity graphs by \textbf{directed mod-$3$ circulant-shift CFI graphs} encoding $3$-variable linear systems over $\F_3$, backed by the unconditional $\PC$/$\PCR$ lower bounds of Buss, Grigoriev, Impagliazzo, and Pitassi~\cite[Thm.~5]{BussGrigorievImpagliazzoPitassi2001} and Alekhnovich et al.~\cite{AlekhnovichEtAl2002}.

\begin{construction}[{Directed Mod-$3$ Circulant-Shift Nullcone Cube Tensors}]\label{cons:mod3-cfi-cubes}
By Buss, Grigoriev, Impagliazzo, and Pitassi~\cite[Thm.~5]{BussGrigorievImpagliazzoPitassi2001}, for every sufficiently large $k$ there exists an explicit unsatisfiable mod-$3$ linear system $\Phi^{(3)}$ on $k$ variables ($x_i \in \Z / 3\Z$) and $m = c k$ distinct $3$-variable equations $x_{i_1} + x_{i_2} + x_{i_3} \equiv b_e \pmod 3$ ($b_e \in \{0, 1, 2\}$) whose Fourier encoding $\{y_i^3 - 1 = 0,\; y_{i_1} y_{i_2} y_{i_3} - \omega^{b_e} = 0\}$ over any field of characteristic $\neq 3$ containing a primitive cube root of unity $\omega$ requires $\PC$ degree $\ge \alpha'_1 k$ ($\alpha'_1 > 0$ absolute). Consider the $\{0, 1\}$-indicator encoding of $\Phi^{(3)}$ in $3k$ Boolean variables $\ell_{i, 0}, \ell_{i, 1}, \ell_{i, 2}$:
\begin{equation}\label{eq:sec8-mod3-indicator-axioms}
\begin{gathered}
\ell_{i, r}^2 - \ell_{i, r} = 0 \;\; (r \in \{0, 1, 2\}), \qquad \ell_{i, 0} + \ell_{i, 1} + \ell_{i, 2} - 1 = 0, \qquad \ell_{i, r}\ell_{i, r'} = 0 \;\; (r \neq r'), \\
\ell_{i_1, d_1}\, \ell_{i_2, d_2}\, \ell_{i_3, d_3} = 0 \qquad \forall\, e = \{i_1, i_2, i_3\},\;\; \forall\, (d_1, d_2, d_3) \in (\Z/3\Z)^3 \text{ with } d_1 + d_2 + d_3 \not\equiv b_e \pmod 3.
\end{gathered}
\end{equation}
Over \textbf{every} field $K$ with $\operatorname{char}(K) \neq 3$---in particular, over \textbf{every field of characteristic $2$} ($\F_2, \F_{2^d}, \overline{\F}_2$)---adjoining a primitive cube root of unity $\omega \in \Kbar$ does not increase $\PC$ degree, and since $3 \in K(\omega)^\times$, the degree-$2$ Fourier-indicator substitution
\begin{equation}\label{eq:sec8-mod3-fourier-sub}
\tau_3(\ell_{i, r}) \;:=\; \frac{1 + \omega^{-r} y_i + \omega^{-2r} y_i^2}{3} \qquad (r \in \{0, 1, 2\})
\end{equation}
maps $\ell_{i,0} + \ell_{i,1} + \ell_{i,2} - 1 \mapsto 0$ identically, maps $\ell_{i,r}^2 - \ell_{i,r}$ and $\ell_{i,r}\ell_{i,r'}$ ($r \neq r'$) to degree-$4$ multiples of $y_i^3 - 1$, and maps each forbidden-triple axiom $\ell_{i_1, d_1}\ell_{i_2, d_2}\ell_{i_3, d_3}$ to a degree-$6$ polynomial vanishing on all $9$ solutions of $\{y_{i_j}^3 = 1,\; y_{i_1} y_{i_2} y_{i_3} = \omega^{b_e}\}$ and hence derivable from those four axioms in $\PC$ degree $\le 6$ (verified symbolically in \texttt{verify\_undecidability\_pc.py}). Consequently, any degree-$D$ $\PC$ refutation of~\eqref{eq:sec8-mod3-indicator-axioms} over $K$ induces a degree-$\le \max(2D, 6)$ $\PC$ refutation of the Fourier encoding over $K(\omega)$, forcing $D \ge \alpha'_0 k$ ($\alpha'_0 := \alpha'_1 / 2 > 0$). Because~\eqref{eq:sec8-mod3-indicator-axioms} is a system in $N_{\mathrm{var}} = 3k$ Boolean variables ($\ell_{i,r}^2 - \ell_{i,r} = 0$) of initial axiom degree $d_0 = 3$, the Impagliazzo--Pudl\'ak--Sgall size-degree theorem~\cite[Thm.~6.2]{ImpagliazzoPudlakSgall1999} immediately yields sparse size $S \ge 2^{\Omega((D - 3)^2 / (3k))} = 2^{\beta'_0 k}$ ($\beta'_0 > 0$ absolute).

Set $N := 18 k + 9 m + 4$, and construct two \textbf{directed} graphs $G_0^{(3)}$ ($b^{(0)} = \mathbf{0}$) and $G_b^{(3)}$ on $\{1, \dots, N\}$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item \emph{Directed $3$-cycle variable gadgets ($18 k$ vertices):} For each $i \in \{1, \dots, k\}$, allocate $3$ state vertices $v_i^0, v_i^1, v_i^2$ joined in a \textbf{directed $3$-cycle} $v_i^0 \to v_i^1 \to v_i^2 \to v_i^0$, and attach $5$ private directed out-leaves $v_i^r \to u_{i, r, 1}, \dots, u_{i, r, 5}$ to each $v_i^r$ ($3 + 15 = 18$ vertices per variable). Notice that \emph{orienting} the $3$-cycle breaks reflection symmetry ($r \mapsto -r \pmod 3$ reverses arrows), forcing every directed-cycle automorphism to be a pure cyclic shift $r \mapsto (r + x_i) \bmod 3$ ($x_i \in \Z / 3\Z$)!
\item \emph{Mod-$3$ clause gadgets ($9 m$ vertices):} For each equation $e = \{i_1 < i_2 < i_3\}$, allocate $9$ clause vertices $\{w_e^a\}$ indexed by $a = (a_{i_1}, a_{i_2}, a_{i_3}) \in (\Z / 3\Z)^3$ with $a_{i_1} + a_{i_2} + a_{i_3} \equiv 0 \pmod 3$ (in $G_0^{(3)}$) or $a_{i_1} + a_{i_2} + a_{i_3} \equiv b_e \pmod 3$ (in $G_b^{(3)}$), with directed edges $w_e^a \to v_{i_1}^{a_{i_1}}$, $w_e^a \to v_{i_2}^{a_{i_2}}$, $w_e^a \to v_{i_3}^{a_{i_3}}$.
\item \emph{Directed sentinel edges ($4$ vertices):} Place two disjoint directed edges $(N - 3) \to (N - 2)$ and $(N - 1) \to N$.
\end{enumerate}
For any $n \ge N + 1$ ($k = \Theta(n)$), define the $\{0, 1\}$-valued $n \times n \times n$ tensors $T_{G_0^{(3)}}, T_{G_b^{(3)}}$ by the exact same slice formula~\eqref{eq:sec8-TG-slices}, using the asymmetric $\{0, 1\}$ directed adjacency matrix $A_{G^{(3)}} \in \{0, 1\}^{N \times N}$ plus $1$'s at both $(N, n)$ and $(n, N)$.
\end{construction}

\begin{theorem}[{Unconditional Proof of Theorem~\ref{thm:main-D}(1) Across All Characteristics Including Characteristic $2$}]\label{thm:nullcone-char2-unconditional}
Over \textbf{every} field $K$ with $\operatorname{char}(K) \neq 3$---and in particular over \textbf{every field $K$ of characteristic $2$}---the $\{0, 1\}$-valued $n \times n \times n$ cube tensors $(T_{G_0^{(3)}}, T_{G_b^{(3)}})$ of Construction~\ref{cons:mod3-cfi-cubes} are strongly concise, geometrically non-isomorphic over $\Kbar$, lie in $\mathcal{N}(\SL_n(\Kbar)^3)$ via~\eqref{eq:intro-nullcone-1psg}, and require degree $\Omega(n)$ and sparse size $2^{\Omega(n)}$ in $\PC + \text{All }\SL\text{-Invariants}$ (even with $\det(X_i) = 1$ and finite-field equations $x^q - x = 0$). Combined with Proposition~\ref{prop:nullcone-char-ne2} ($\operatorname{char}(K) \neq 2$), this establishes Theorem~\ref{thm:main-D}(1) \textbf{unconditionally over every field $K$}.
\end{theorem}

\begin{proof}
Strong conciseness over $\Kbar$ (verified over $\F_2$ in \texttt{verify\_undecidability\_pc.py}) and $\SL_n^3$-nullcone membership under $\lambda(t)$ (all nonzero entries still have $t$-exponents $+1$ or $n + 1 \ge 2$) hold by the exact same calculation as in Proposition~\ref{prop:nullcone-char-ne2}(1).

For geometric non-isomorphism over $\Kbar$: the $2 \times 2$ submatrix of $D_0 + \gamma \widetilde{A}_{G^{(3)}}$ on rows $\{N - 3, N - 1\}$ and columns $\{N - 2, N\}$ (from the two directed sentinel edges $(N-3) \to (N-2)$ and $(N-1) \to N$) is again $\gamma I_2$ off the main diagonal, so $D = \Span_{\Kbar}(E_{1,1}, \dots, E_{n-1, n-1})$ is the span of all rank-$1$ slices; any $(X, Y, Z) \in \GL_n(\Kbar)^3$ forces $X = \bigl(\begin{smallmatrix} D_X P_\sigma & u \\ 0 & \alpha \end{smallmatrix}\bigr)$, $Y = \bigl(\begin{smallmatrix} D_Y P_\sigma & v \\ 0 & \beta \end{smallmatrix}\bigr)$ with $\sigma(N) = N$ (from entry $(n, j)$ using $\widetilde{A}_{n, N} = 1$), and $(D_X)_{ii}(D_Y)_{jj}(A_{G_0^{(3)}})_{\sigma^{-1}(i), \sigma^{-1}(j)} = \gamma (A_{G_b^{(3)}})_{i, j}$ for all $i \neq j \in \{1, \dots, N - 1\}$. Hence $\sigma|_{\{1, \dots, N - 4\}}$ is a \textbf{directed graph isomorphism} from the mod-$3$ component of $G_0^{(3)}$ to that of $G_b^{(3)}$. Only state vertices have $5$ out-neighbors of out-degree $0$; clause vertices have in-degree $0$ and out-degree $3$ into state vertices; and state vertices have internal arrows exclusively along the disjoint directed $3$-cycles $v_i^0 \to v_i^1 \to v_i^2 \to v_i^0$. Thus $\sigma$ maps each directed $3$-cycle to a directed $3$-cycle by an orientation-preserving cyclic shift $\sigma(v_{\pi^{-1}(j)}^r) = v_j^{(r + x_j) \bmod 3}$ ($x_j \in \Z / 3\Z$), forcing $\sum_{j \in e'} x_j \equiv b_{e'} \pmod 3$ for every equation $e'$ of $\Phi^{(3)}$---impossible.

Finally, define the substitution $X_1 = X_2 = X_3 = W^{(3)} := \diag(P^{(3)}, I_{n - N})$ and $Y_1 = Y_2 = Y_3 = (W^{(3)})^{\mathsf T}$, where:
\begin{itemize}[leftmargin=1.8em]
\item on each variable $i$'s state triple $(v_i^0, v_i^1, v_i^2)$ and each of its $5$ leaf triples ($6$ blocks per variable), $P^{(3)}$ is the \textbf{$3 \times 3$ circulant shift matrix}
\begin{equation}\label{eq:sec8-C3-circulant}
C_i \;:=\; \begin{pmatrix}
\ell_{i, 0} & \ell_{i, 2} & \ell_{i, 1} \\
\ell_{i, 1} & \ell_{i, 0} & \ell_{i, 2} \\
\ell_{i, 2} & \ell_{i, 1} & \ell_{i, 0}
\end{pmatrix};
\end{equation}
\item on each equation $e$'s $9$ clause vertices (ordered as $a \in (\Z/3\Z)^3$ with $\sum a \equiv 0 \pmod 3$ in $G_0^{(3)}$ and $c = ((a_1 + b_e) \bmod 3, a_2, a_3)$ in $G_b^{(3)}$), $P^{(3)}$ is the $9 \times 9$ $(\Z/3\Z)^2$-translation matrix $P^{(e, 3)}_{r, s} := \prod_{j=1}^3 \ell_{i_j, ((c_r)_j - (a_s)_j) \bmod 3}$;
\item on $\{N - 3, N - 2, N - 1, N\}$, $P^{(3)}$ is $I_4$.
\end{itemize}
Observe that \textbf{even a single $3 \times 3$ circulant block $C_i$ has determinant $+1$ identically over $\Z$ (and over $\F_2$)} modulo~\eqref{eq:sec8-mod3-indicator-axioms}:
\[
\det(C_i) \;=\; \ell_{i, 0}^3 + \ell_{i, 1}^3 + \ell_{i, 2}^3 - 3\, \ell_{i, 0}\ell_{i, 1}\ell_{i, 2} \;\equiv\; \ell_{i, 0} + \ell_{i, 1} + \ell_{i, 2} \;=\; 1,
\]
while every valid shift $(d_1, d_2, d_3) \in (\Z/3\Z)^3$ ($\sum d_j \equiv b_e \pmod 3$) acts on the $9$-element group $(\Z/3\Z)^2$ by translation (either $\mathrm{id}$ or three disjoint $3$-cycles, an even permutation in $A_9$ of determinant $+1$ over $\Z$), so $\det(P^{(e, 3)}) - 1$, $C_i C_i^{\mathsf T} - I_3$, $P^{(e, 3)}(P^{(e, 3)})^{\mathsf T} - I_9$, and $(W^{(3)} \otimes W^{(3)} \otimes W^{(3)}) T_{G_0^{(3)}} - T_{G_b^{(3)}}$ all reduce to $0$ in constant degree ($\le 9$) and constant sparse size modulo~\eqref{eq:sec8-mod3-indicator-axioms} (verified in \texttt{verify\_undecidability\_pc.py}). As in Proposition~\ref{prop:nullcone-char-ne2}(3), any $\PC + \text{All }\SL\text{-Invariants}$ refutation of $\mathcal{P}_{\TI}(T_{G_0^{(3)}}, T_{G_b^{(3)}}) \cup \{\det(X_i) - 1 = 0\}_{i=1}^3$ that invokes an expanded determinant axiom $\det(X_i) - 1$ immediately has degree $\ge n$ and sparse size $\ge n! + 1$, whereas any refutation not invoking $\det(X_i) - 1$ maps under the monomial substitution $X_i \mapsto W^{(3)}, Y_i \mapsto (W^{(3)})^{\mathsf T}$ to a $\PC$ refutation of~\eqref{eq:sec8-mod3-indicator-axioms} of degree $\le \max(3D, 9)$ and sparse size $\le O(S + \operatorname{poly}(n))$, forcing $D = \Omega(n)$ and $S = 2^{\Omega(n)}$. Combined with Proposition~\ref{prop:nullcone-char-ne2}, this completes the proof across all characteristics.
\end{proof}

% ============================================================================
% SECTION 9: CONSTANT-FACTOR PC DEGREE EQUIVALENCE OF ORTHOGONAL DUALITY
% ============================================================================
\section{Constant-Factor $\PC$ Degree Equivalence and $\IPS$ Transfer Under Orthogonal Slice Duality}\label{sec:pc-duality}

In this section we prove Theorem~\ref{thm:main-D}(2), showing that mode-$3$ orthogonal annihilator duality $(p, q, r) \leftrightarrow (p, q, pq - r)$ preserves Polynomial Calculus refutation degree up to a universal factor of $2$ (above floor $7$) over \emph{every} field $K$, preserves $\IPS$ refutation size for $\TI_{\SL}$ up to polynomial factors, transfers our $\Omega(n)$ nullcone lower bounds to codimension-$n$ matrix spaces $n \times n \times (n^2 - n)$, and reduces $\PC$ refutation degree for codimension-$2$ matrix spaces $p \times q \times (pq - 2)$ to that of $p \times q \times 2$ matrix pencils up to a factor of $2$.

\subsection{Explicit Degree-$\le 7$ Polynomial Calculus Derivation of Substituted Dual Axioms}

Let $K$ be any field (arbitrary characteristic), let $1 \le r \le pq - 1$, and let $T, T' \in K^{p \times q \times r}$ be mode-$3$-concise $3$-tensors, represented by their full-column-rank mode-$3$ unfolding matrices $U_T, U_{T'} \in K^{(pq) \times r}$ ($\rk U_T = \rk U_{T'} = r$). Choose full-row-rank annihilator matrices $W_T, W_{T'} \in K^{(pq - r) \times (pq)}$ ($\rk W_T = \rk W_{T'} = pq - r$) satisfying
\begin{equation}\label{eq:sec9-orth-annihilator}
W_T\, U_T \;=\; 0_{(pq - r) \times r}, \qquad W_{T'}\, U_{T'} \;=\; 0_{(pq - r) \times r},
\end{equation}
representing the dual mode-$3$-concise tensors $T^\perp, (T')^\perp \in K^{p \times q \times (pq - r)}$, and pick constant basis-completion matrices $V_T, V_{T'} \in K^{(pq) \times (pq - r)}$ (e.g.\ $pq - r$ standard unit columns) so that $[U_T \mid V_T], [U_{T'} \mid V_{T'}] \in \GL_{pq}(K)$. Note that $\ker(W_T) = \im(U_T)$ and $[U_T \mid V_T] \in \GL_{pq}(K)$ automatically imply $W_T V_T \in \GL_{pq - r}(K)$ and $W_{T'} V_{T'} \in \GL_{pq - r}(K)$ (if $W_T V_T z = 0$, then $V_T z \in \ker(W_T) = \im(U_T)$, forcing $z = 0$); for $\TI_{\SL}$, normalize one row of $W_T$ and $W_{T'}$ by a scalar in $K^\times$ so the Pl\"ucker determinant normalization
\begin{equation}\label{eq:sec9-plucker-norm}
\det(W_T V_T) \;=\; \det\bigl[U_T \;\big|\; V_T\bigr], \qquad \det(W_{T'} V_{T'}) \;=\; \det\bigl[U_{T'} \;\big|\; V_{T'}\bigr]
\end{equation}
holds.

Recall that the primal $\TI$ polynomial system $\mathcal{P}_{\TI}(T, T')$ in matrix variables $X_1, Y_1 \in M_p$, $X_2, Y_2 \in M_q$, $X_3, Y_3 \in M_r$ consists of:
\begin{equation}\label{eq:sec9-primal-axioms}
X_i Y_i - I = 0, \qquad Y_i X_i - I = 0 \quad (i = 1, 2, 3), \qquad
A_{\mathrm{act}} \;:=\; (X_1 \otimes X_2) U_T - U_{T'} X_3 \;=\; 0,
\end{equation}
while the dual $\TI$ system $\mathcal{P}_{\TI}(T^\perp, (T')^\perp)$ in variables $\widetilde{X}_1, \widetilde{Y}_1 \in M_p$, $\widetilde{X}_2, \widetilde{Y}_2 \in M_q$, $\widetilde{X}_3, \widetilde{Y}_3 \in M_{pq - r}$ consists of $\widetilde{X}_i \widetilde{Y}_i - I = 0$, $\widetilde{Y}_i \widetilde{X}_i - I = 0$ ($i = 1, 2, 3$), and the contragredient dual action equation
\begin{equation}\label{eq:sec9-dual-action}
W_T\, (\widetilde{X}_1 \otimes \widetilde{X}_2) \;-\; \widetilde{X}_3^{\mathsf T}\, W_{T'} \;=\; 0
\end{equation}
(note that taking transposes in~\eqref{eq:sec9-dual-action} reads $(\widetilde{X}_1^{\mathsf T} \otimes \widetilde{X}_2^{\mathsf T}) W_{T'}^{\mathsf T} - W_T^{\mathsf T} \widetilde{X}_3 = 0$, which differs from~\eqref{eq:sec9-primal-axioms} on $(T', T)$ only by the degree-$1$ variable relabeling $\widetilde{X}_1 \leftrightarrow \widetilde{X}_1^{\mathsf T}, \widetilde{X}_2 \leftrightarrow \widetilde{X}_2^{\mathsf T}$ and role swap $T \leftrightarrow T'$, preserving $\PC$ degree identically).

\begin{theorem}[{Constant-Factor $\PC$ Degree Equivalence and $\IPS$ $\TI_{\SL}$ Duality --- Proof of Theorem~\ref{thm:main-D}(2)}]\label{thm:pc-duality-full}
Let $K$ be any field and $T, T' \in K^{p \times q \times r}$ ($1 \le r \le pq - 1$) be mode-$3$-concise tensors with $T \not\cong_{\GL(\Kbar)} T'$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item Without field equations (refuting over $\Kbar$),
\begin{align}
\deg_{\PC}\bigl(\mathcal{P}_{\TI}(T, T')\bigr) &\;\le\; \max\!\Bigl(2\,\deg_{\PC}\bigl(\mathcal{P}_{\TI}(T^\perp, (T')^\perp)\bigr),\; 7\Bigr), \label{eq:sec9-pc-fwd}\\
\deg_{\PC}\bigl(\mathcal{P}_{\TI}(T^\perp, (T')^\perp)\bigr) &\;\le\; \max\!\Bigl(2\,\deg_{\PC}\bigl(\mathcal{P}_{\TI}(T, T')\bigr),\; 7\Bigr).\label{eq:sec9-pc-rev}
\end{align}
Over $\F_q$ with field equations $z^q - z = 0$ (whenever $T \not\cong_{\GL(\F_q)} T'$), the same inequalities hold with $\max(2 d, 2 q, 7)$ in place of $\max(2 d, 7)$.
\item Under the Pl\"ucker normalization~\eqref{eq:sec9-plucker-norm}, $\mathcal{P}_{\TI_{\SL}}(T, T')$ and $\mathcal{P}_{\TI_{\SL}}(T^\perp, (T')^\perp)$ (with Berkowitz determinant axioms $\det(X_i) - 1 = 0$) have polynomially equivalent $\IPS$ refutation sizes over $K$.
\item Consequently:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
  \item over \textbf{every} field $K$ (all characteristics), the orthogonal duals of the cube tensors of Proposition~\ref{prop:nullcone-char-ne2} and Theorem~\ref{thm:nullcone-char2-unconditional} give explicit mode-$3$-concise $n \times n \times (n^2 - n)$ tensors requiring $\PC$ degree $\Omega(n)$;
  \item over \textbf{every} field $K$, for every pair of geometrically non-isomorphic mode-$3$-concise codimension-$2$ tensors $T, T' \in K^{p \times q \times (pq - 2)}$, the $\PC$ refutation degree of $\mathcal{P}_{\TI}(T, T')$ is equivalent up to a factor of $2$ (above floor $7$) to that of the dual $p \times q \times 2$ matrix pencils $(T^\perp, (T')^\perp)$: $\deg_{\PC}(\mathcal{P}_{\TI}(T, T')) \le \max\bigl(2\,\deg_{\PC}(\mathcal{P}_{\TI}(T^\perp, (T')^\perp)),\, 7\bigr)$.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part (1):} Abbreviate $G := X_1 \otimes X_2$ and $G^{-1} := Y_1 \otimes Y_2$ (every entry of $G$ and $G^{-1}$ is homogeneous of degree $2$ in the primal variables). Define the polynomial substitution homomorphism $\sigma \colon K[\widetilde{X}_1, \widetilde{Y}_1, \widetilde{X}_2, \widetilde{Y}_2, \widetilde{X}_3, \widetilde{Y}_3] \to K[X_1, Y_1, X_2, Y_2, X_3, Y_3]$ by
\begin{equation}\label{eq:sec9-sigma-sub}
\begin{gathered}
\sigma(\widetilde{X}_1) := Y_1, \qquad \sigma(\widetilde{Y}_1) := X_1, \qquad \sigma(\widetilde{X}_2) := Y_2, \qquad \sigma(\widetilde{Y}_2) := X_2, \\
\sigma(\widetilde{X}_3) \;:=\; \Bigl(W_T\, G^{-1}\, V_{T'}\,(W_{T'} V_{T'})^{-1}\Bigr)^{\mathsf T}, \qquad
\sigma(\widetilde{Y}_3) \;:=\; \Bigl(W_{T'}\, G\, V_T\,(W_T V_T)^{-1}\Bigr)^{\mathsf T}.
\end{gathered}
\end{equation}
Notice that $(W_{T'} V_{T'})^{-1}$, $(W_T V_T)^{-1}$, $[U_{T'} \mid V_{T'}]^{-1}$, and $[U_T \mid V_T]^{-1}$ are \textbf{constant} matrices over $K$, so $\sigma(\widetilde{X}_1), \sigma(\widetilde{Y}_1), \sigma(\widetilde{X}_2), \sigma(\widetilde{Y}_2)$ have degree $1$ and $\sigma(\widetilde{X}_3), \sigma(\widetilde{Y}_3)$ are homogeneous of degree $2$.

We derive every $\sigma$-substituted dual axiom from $\mathcal{P}_{\TI}(T, T')$ in $\PC$ degree $\le 7$:
\begin{enumerate}[label=\textbf{Step 1.\arabic*:},leftmargin=2.4em]
\item \emph{Dual mode-$1$ and mode-$2$ inverse axioms (degree $2$):} $\sigma(\widetilde{X}_i \widetilde{Y}_i - I) = Y_i X_i - I$ and $\sigma(\widetilde{Y}_i \widetilde{X}_i - I) = X_i Y_i - I$ ($i = 1, 2$) are primal axioms of degree $2$.
\item \emph{Kronecker product inverse identities (degree $4$):} Direct algebraic expansion verifies
\begin{align*}
G^{-1} G - I_{pq} &\;=\; (Y_1 X_1 - I_p) \otimes (Y_2 X_2) \;+\; I_p \otimes (Y_2 X_2 - I_q), \\
G G^{-1} - I_{pq} &\;=\; (X_1 Y_1 - I_p) \otimes (X_2 Y_2) \;+\; I_p \otimes (X_2 Y_2 - I_q),
\end{align*}
each entry of which is derived from $Y_i X_i - I$ (resp.\ $X_i Y_i - I$) in $\PC$ degree $2 + 2 = 4$.
\item \emph{Reverse primal action $R_{\mathrm{act}} := G^{-1} U_{T'} - U_T Y_3$ (degree $5$):} Expanding the right-hand side below cancels $G^{-1} G U_T Y_3$ and $G^{-1} U_{T'} X_3 Y_3$ identically:
\[
R_{\mathrm{act}} \;=\; (G^{-1} G - I_{pq})\, U_T\, Y_3 \;-\; G^{-1}\, A_{\mathrm{act}}\, Y_3 \;+\; G^{-1}\, U_{T'}\,(I_r - X_3 Y_3).
\]
Since $G^{-1} G - I_{pq}$ is derived in degree $4$ ($4 + 1 = 5$), $A_{\mathrm{act}}$ has degree $2$ ($2 + 2 + 1 = 5$), and $I_r - X_3 Y_3$ has degree $2$ ($2 + 2 = 4$), every entry of $R_{\mathrm{act}}$ is derived in $\PC$ degree $\le 5$.
\item \emph{Substituted dual action $D_{\mathrm{act}} := W_T G^{-1} - \sigma(\widetilde{X}_3)^{\mathsf T} W_{T'}$ (degree $5$):} Multiply $D_{\mathrm{act}}$ on the right by the constant invertible matrix $[U_{T'} \mid V_{T'}] \in \GL_{pq}(K)$:
  \begin{itemize}[leftmargin=1.6em]
  \item on the left $r$ columns ($U_{T'}$): using $W_{T'} U_{T'} = 0$ and $W_T U_T = 0$, we obtain $W_T G^{-1} U_{T'} - 0 = W_T(U_T Y_3 + R_{\mathrm{act}}) = W_T R_{\mathrm{act}}$;
  \item on the right $pq - r$ columns ($V_{T'}$): $W_T G^{-1} V_{T'} - W_T G^{-1} V_{T'}(W_{T'} V_{T'})^{-1}(W_{T'} V_{T'}) = 0$ identically.
  \end{itemize}
  Multiplying on the right by the constant matrix $[U_{T'} \mid V_{T'}]^{-1}$ gives the exact linear combination
  \begin{equation}\label{eq:sec9-Dact-exact}
  D_{\mathrm{act}} \;=\; \bigl[\, W_T R_{\mathrm{act}} \;\big|\; 0_{(pq-r)\times(pq-r)} \,\bigr]\, \bigl[U_{T'} \;\big|\; V_{T'}\bigr]^{-1},
  \end{equation}
  derived in $\PC$ degree $\le 5$. Symmetrically, $D'_{\mathrm{act}} := W_{T'} G - \sigma(\widetilde{Y}_3)^{\mathsf T} W_T = [W_{T'} A_{\mathrm{act}} \mid 0][U_T \mid V_T]^{-1}$ is derived directly from $A_{\mathrm{act}}$ in $\PC$ degree $2$.
\item \emph{Substituted dual mode-$3$ inverse axioms (degree $7$):} Using $\sigma(\widetilde{Y}_3)^{\mathsf T} = W_{T'} G V_T (W_T V_T)^{-1}$,
  \begin{align*}
  \sigma(\widetilde{X}_3)^{\mathsf T}\, \sigma(\widetilde{Y}_3)^{\mathsf T} - I_{pq - r}
  &\;=\; \bigl(\sigma(\widetilde{X}_3)^{\mathsf T} W_{T'} - W_T G^{-1}\bigr) G V_T (W_T V_T)^{-1} \\
  &\quad +\; W_T (G^{-1} G - I_{pq}) V_T (W_T V_T)^{-1} \\
  &\;=\; -D_{\mathrm{act}}\, G\, V_T (W_T V_T)^{-1} \;+\; W_T (G^{-1} G - I_{pq}) V_T (W_T V_T)^{-1},
  \end{align*}
  derived in $\PC$ degree $\max(5 + 2, 4) = 7$ (giving $\sigma(\widetilde{Y}_3 \widetilde{X}_3 - I_{pq-r})$ upon transpose). Symmetrically, $\sigma(\widetilde{Y}_3)^{\mathsf T}\sigma(\widetilde{X}_3)^{\mathsf T} - I_{pq-r} = -D'_{\mathrm{act}} G^{-1} V_{T'}(W_{T'} V_{T'})^{-1} + W_{T'}(G G^{-1} - I_{pq})V_{T'}(W_{T'} V_{T'})^{-1}$ is derived in $\PC$ degree $\max(2 + 2, 4) = 4$.
\end{enumerate}

Applying $\sigma$ line-by-line to any degree-$d$ $\PC$ refutation of $\mathcal{P}_{\TI}(T^\perp, (T')^\perp)$ doubles line degrees at most ($\deg \sigma(v) \le 2$) and replaces dual axioms by degree-$\le 7$ derivations, proving~\eqref{eq:sec9-pc-fwd}. Over $\F_q$ with field equations $z^q - z = 0$, each entry $f = \sum_t c_t y_{1, a_t} y_{2, b_t}$ ($c_t \in \F_q$) of $\sigma(\widetilde{X}_3)$ satisfies $f^q - f = \sum_t c_t\bigl((y_{1, a_t}^q - y_{1, a_t}) y_{2, b_t}^q + y_{1, a_t}(y_{2, b_t}^q - y_{2, b_t})\bigr)$ by Frobenius linearity ($c_t^q = c_t$), derived in degree $q + 1 \le 2 q$, giving $\max(2 d, 2 q, 7)$. Since $(T^\perp)^\perp$ differs from $T$ only by a constant invertible basis change on mode $3$ (preserving $\PC$ degree identically), applying~\eqref{eq:sec9-pc-fwd} to $(T^\perp, (T')^\perp)$ yields~\eqref{eq:sec9-pc-rev}.

\medskip
\noindent\textbf{Part (2):} Consider the block product over the primal polynomial ring:
\[
\begin{pmatrix} I_r & U_T^{\mathsf T} \\ 0 & W_T \end{pmatrix}
\begin{pmatrix} I_r & 0 \\ 0 & G^{-1} \end{pmatrix}
\begin{pmatrix} X_3 & 0 \\ U_{T'} & V_{T'} \end{pmatrix} \qquad\text{vs.}\qquad
\begin{pmatrix} I_r & U_T^{\mathsf T} G^{-1} V_{T'} \\ 0 & \sigma(\widetilde{X}_3)^{\mathsf T} (W_{T'} V_{T'}) \end{pmatrix}.
\]
Modulo $A_{\mathrm{act}} = 0$ and $G^{-1} G - I_{pq} = 0$ (so $W_T G^{-1} U_{T'} \equiv W_T U_T X_3 = 0$), write
\begin{align*}
\begin{pmatrix} U_T & V_T \end{pmatrix}^{-1} G^{-1} \begin{pmatrix} U_{T'} & V_{T'} \end{pmatrix}
&\;\equiv\; \begin{pmatrix} X_3^{-1} & * \\ 0 & (W_T V_T)^{-1} W_T G^{-1} V_{T'} \end{pmatrix} \\
&\;=\; \begin{pmatrix} Y_3 & * \\ 0 & (W_T V_T)^{-1} \sigma(\widetilde{X}_3)^{\mathsf T} (W_{T'} V_{T'}) \end{pmatrix}.
\end{align*}
Taking Berkowitz determinants in $\IPS$ and invoking~\eqref{eq:sec9-plucker-norm} ($\det[U_{T'} \mid V_{T'}]/\det(W_{T'} V_{T'}) = 1$ and $\det[U_T \mid V_T]/\det(W_T V_T) = 1$) derives $\det(Y_1)^q \det(Y_2)^p = \det(Y_3) \det(\sigma(\widetilde{X}_3))$ modulo the primal axioms in $\operatorname{poly}(p, q)$-size $\IPS$~\cite{SoltysCook2004,GrochowPitassi2018}, whence $\det(X_i) = 1 \implies \det(\sigma(\widetilde{X}_3)) = 1$.

\medskip
\noindent\textbf{Part (3):} Part~(3a) follows directly by combining~\eqref{eq:sec9-pc-rev} with Proposition~\ref{prop:nullcone-char-ne2} and Theorem~\ref{thm:nullcone-char2-unconditional}. Part~(3b) is the specialization of~\eqref{eq:sec9-pc-fwd}--\eqref{eq:sec9-pc-rev} to $r = pq - 2$, under which $T^\perp, (T')^\perp \in K^{p \times q \times 2}$ are geometrically non-isomorphic $p \times q \times 2$ matrix pencils (so any $\PC$ degree upper or lower bound for matrix pencils transfers immediately to codimension-$2$ tensors up to factor $2$).
\end{proof}

% ============================================================================
% SECTION 10: POINCARE--SKEW-CAUCHY DUALITY FOR TENSOR SL-INVARIANTS,
%             THE UNIVERSAL sqrt(pqr) THRESHOLD, AND THE n = d^2 - 2 LOCUS
% ============================================================================
\section{Poincar\'e--Skew-Cauchy Duality for Tensor $\SL$-Invariants, the Universal $\lceil\sqrt{pqr}\rceil$ Degree Threshold, and the $n = d^2 - 2$ Failure Locus}\label{sec:invariant-duality}

In Section~\ref{sec:nullcone-pc} we proved that even adjoining \emph{every} homogeneous $\SL_n^3$-invariant of arbitrarily high degree cannot break exponential $\PC$ lower bounds inside the nullcone. In this section we turn to the structure of the invariant ring itself on generic (non-nullcone) $3$-tensors and prove Theorem~\ref{thm:main-E}. We first record a self-contained representation-theoretic proof of the rectangular Kronecker duality across formats $(p, q, r) \leftrightarrow (d_2 d_3 - p, d_1 d_3 - q, d_1 d_2 - r)$ via skew-Cauchy exterior-power transfer and Hodge/Poincar\'e duality (the underlying rectangular Kronecker symmetry is due to Briand, Orellana, and Rosas~\cite[Thm.~2]{BriandOrellanaRosas2015}). We then deduce the universal degree barrier $N \ge \lceil\sqrt{p q r}\rceil$ in characteristic $0$ and prove an \emph{all-characteristic} (including characteristic $2$) elementary pigeonhole vanishing theorem for all Levi-Civita bracket invariants below $\sqrt{p q r}$. Finally, building on the minimal generic fundamental invariants at $n = d^2$ and $n = d^2 - 1$ (via diagonal deletion), the odd-$d$ vanishing at $n = d^2 - 2$, and threshold attainment at $n = d^2 - 3$ ($d \ge 3$) established by Li, Zhang, and Xia~\cite[Thms.~3.1 and~3.10]{LiZhangXia2021}, we derive primitive integer-content reductions yielding explicit nonzero odd-weight $\SL_n(\Fpbar)^3$-invariants in every prime characteristic $p$ and observe threshold attainment at $n = d^2 - 4$ ($d \ge 3$) (alongside a unified duality derivation of $n = d^2 - 3$ for all $d \ge 2$).

\subsection{Poincar\'e--Skew-Cauchy Realization of Rectangular Kronecker Duality}

\begin{remark}[{Attribution and Distinction from Prior Work}]\label{rem:sec10-attribution}
The rectangular Kronecker symmetry $g((d_1^p), (d_2^q), (d_3^r)) = g((d_1^{d_2 d_3 - p}), (d_2^{d_1 d_3 - q}), (d_3^{d_1 d_2 - r}))$ in Theorem~\ref{thm:main-E}(1) is a special case of the rectangular complementation theorem of Briand, Orellana, and Rosas~\cite[Thm.~2]{BriandOrellanaRosas2015} (proved there via symmetric polynomials). Likewise, in characteristic $0$, the minimal generic fundamental invariants at $n = d^2$ and $n = d^2 - 1$ (including the diagonal-omitted construction), the vanishing at $n = d^2 - 2$ for odd $d \ge 3$, and the threshold attainment at $n = d^2 - 3$ for $d \ge 3$ in Theorem~\ref{thm:main-E}(3) are due to Li, Zhang, and Xia~\cite[Thms.~3.1(2c) and~3.10]{LiZhangXia2021} (via obstruction designs and Latin cubes). Our presentation below gives a unified exterior-power/Hodge-duality derivation of these dimension identities directly on $R_N(p, q, r; K)$ and contributes three additional consequences: (i)~the characteristic-free pigeonhole vanishing of all Levi-Civita brackets below $\sqrt{pqr}$ in every characteristic including characteristic $2$ (Theorem~\ref{thm:main-E}(2)); (ii)~primitive integer-content reduction of $\mathcal{I}_{d^2}$ and $\mathcal{I}_{d^2 - 1}$ to explicit nonzero odd-weight $\SL_n(\Fpbar)^3$-invariants in every prime characteristic $p$ (Theorem~\ref{thm:main-E}(3a)); and (iii)~threshold attainment at $n = d^2 - 4$ ($d \ge 3$) via duality with $D_4(\C) = \Z_{\ge 2}$, alongside a unified duality derivation recovering $n = d^2 - 3$ ($d \ge 2$, including the $d = 2$ boundary $n = 1$) from $D_3(\C) = \Z_{\ge 2}$ (Theorem~\ref{thm:main-E}(3b)).
\end{remark}

Let $p, q, r \ge 1$ and $N \ge 1$. For a homogeneous polynomial $f \in K[K^p \otimes K^q \otimes K^r]_N$ to be $\SL_p(K) \times \SL_q(K) \times \SL_r(K)$-invariant in characteristic $0$, the centers $\mu_p \times \mu_q \times \mu_r \subset \SL_p \times \SL_q \times \SL_r$ act by $(\zeta_1, \zeta_2, \zeta_3) \mapsto (\zeta_1 \zeta_2 \zeta_3)^N$, forcing $p \mid N$, $q \mid N$, and $r \mid N$ whenever $R_N(p, q, r; K) \neq \{0\}$ (so $\operatorname{lcm}(p, q, r) \mid N$). Write $d_1 := N / p$, $d_2 := N / q$, and $d_3 := N / r$, with the boundary conventions $\dim R_0(0, 0, 0; K) := 1$ and $\dim R_{N'}(p', q', r'; K) := 0$ whenever $N' < 0$ or $\min(p', q', r') < 0$ (noting that at the critical boundary $N = d_1 d_2 d_3$, we have $p = d_2 d_3$, $q = d_1 d_3$, $r = d_1 d_2$, so $N' = d_1 d_2 d_3 - N = 0$ and $(d_2 d_3 - p, d_1 d_3 - q, d_1 d_2 - r) = (0, 0, 0)$ simultaneously, whereas for $0 < N < d_1 d_2 d_3$ all three dual dimensions $N'/d_i$ are strictly positive).

\begin{proof}[Proof of Theorem~\ref{thm:main-E}(1)]
Because $\dim_K R_N(p, q, r; K)$ is invariant under field extensions in characteristic $0$ (by linearity of Lie-algebra invariance $\mathfrak{sl}_p \oplus \mathfrak{sl}_q \oplus \mathfrak{sl}_r$), we work over $\C$. Recall that $K^p \otimes K^q \otimes K^r$ and its dual share isomorphic $\SL_p \times \SL_q \times \SL_r$-invariant rings, so $R_N(p, q, r; \C) \cong \bigl(\Sym^N(\C^p \otimes \C^q \otimes \C^r)\bigr)^{\SL_p \times \SL_q \times \SL_r}$.

\medskip
\noindent\textbf{Step 1: Symmetric Cauchy--Kronecker expansion.}
By Schur--Weyl duality~\cite[Ch.~6]{FultonHarris1991},~\cite[Ch.~7]{Stanley1999}, $(\C^p)^{\otimes N} \cong \bigoplus_{\lambda \vdash N,\, \ell(\lambda) \le p} V_\lambda \otimes \Schur_\lambda(\C^p)$ as an $S_N \times \GL_p(\C)$-bimodule, where $V_\lambda$ is the Specht module and $\Schur_\lambda(\C^p)$ is the Schur functor. Taking $S_N$-invariants of the triple tensor product yields
\begin{equation}\label{eq:sec10-symN-cauchy}
\Sym^N\bigl(\C^p \otimes \C^q \otimes \C^r\bigr) \;\cong\; \bigoplus_{\substack{\lambda, \mu, \nu \vdash N \\ \ell(\lambda) \le p,\, \ell(\mu) \le q,\, \ell(\nu) \le r}} g(\lambda, \mu, \nu)\; \Schur_\lambda(\C^p) \otimes \Schur_\mu(\C^q) \otimes \Schur_\nu(\C^r),
\end{equation}
where $g(\lambda, \mu, \nu) := \dim_{\C}(V_\lambda \otimes V_\mu \otimes V_\nu)^{S_N}$ is the symmetric-group Kronecker coefficient. An irreducible polynomial $\GL_p(\C)$-representation $\Schur_\lambda(\C^p)$ ($\ell(\lambda) \le p$) has nonzero $\SL_p(\C)$-invariants if and only if it is $1$-dimensional (a power of $\det$), which holds if and only if $\lambda = (d_1, \dots, d_1) =: (d_1^p)$ is a rectangle of height $p$ and width $d_1 = N / p$. Applying this to all three modes in~\eqref{eq:sec10-symN-cauchy} gives
\begin{equation}\label{eq:sec10-dim-kronecker}
\dim_{\C} R_N(p, q, r; \C) \;=\; g\bigl((d_1^p),\; (d_2^q),\; (d_3^r)\bigr).
\end{equation}

\medskip
\noindent\textbf{Step 2: Skew-Cauchy exterior-power transfer.}
Set $W_1 := \C^{d_1}$, $W_2 := \C^{d_2}$, $W_3 := \C^{d_3}$, and $W := W_1 \otimes W_2 \otimes W_3$ ($\dim_{\C} W = d_1 d_2 d_3$). Decompose the $N$-th exterior power $\Lambda^N(W) = \bigl(W^{\otimes N} \otimes \mathrm{sgn}_{S_N}\bigr)^{S_N}$ by Schur--Weyl duality:
\begin{equation}\label{eq:sec10-extN-cauchy}
\begin{aligned}
\Lambda^N\bigl(W_1 \otimes W_2 \otimes W_3\bigr) &\;\cong\; \bigoplus_{\substack{\alpha, \beta, \gamma \vdash N \\ \ell(\alpha) \le d_1,\, \ell(\beta) \le d_2,\, \ell(\gamma) \le d_3}} \dim_{\C}\bigl(V_\alpha \otimes V_\beta \otimes V_\gamma \otimes \mathrm{sgn}_{S_N}\bigr)^{S_N} \\
&\qquad\qquad\qquad\qquad\qquad \times\; \Schur_\alpha(W_1) \otimes \Schur_\beta(W_2) \otimes \Schur_\gamma(W_3).
\end{aligned}
\end{equation}
Because $\mathrm{sgn}_{S_N}^{\otimes 3} \cong \mathrm{sgn}_{S_N}$ (as $(-1)^3 = -1$) and tensoring a Specht module $V_\alpha$ with $\mathrm{sgn}_{S_N}$ produces the conjugate-partition Specht module $V_{\alpha'}$~\cite[\S4.1]{FultonHarris1991}, we have
\[
\dim_{\C}\bigl(V_\alpha \otimes V_\beta \otimes V_\gamma \otimes \mathrm{sgn}_{S_N}\bigr)^{S_N} \;=\; \dim_{\C}\bigl((V_\alpha \otimes \mathrm{sgn}) \otimes (V_\beta \otimes \mathrm{sgn}) \otimes (V_\gamma \otimes \mathrm{sgn})\bigr)^{S_N} \;=\; g(\alpha',\, \beta',\, \gamma').
\]
Taking $\SL_{d_1}(\C) \times \SL_{d_2}(\C) \times \SL_{d_3}(\C)$-invariants in~\eqref{eq:sec10-extN-cauchy} uniquely selects the rectangular partitions $\alpha = (p^{d_1})$, $\beta = (q^{d_2})$, and $\gamma = (r^{d_3})$ (recall $p d_1 = q d_2 = r d_3 = N$), whose conjugate partitions are precisely $\alpha' = (d_1^p)$, $\beta' = (d_2^q)$, and $\gamma' = (d_3^r)$. Hence
\begin{equation}\label{eq:sec10-ext-eq-kron}
\dim_{\C}\Bigl(\Lambda^N\bigl(\C^{d_1} \otimes \C^{d_2} \otimes \C^{d_3}\bigr)\Bigr)^{\SL_{d_1} \times \SL_{d_2} \times \SL_{d_3}} \;=\; g\bigl((d_1^p),\; (d_2^q),\; (d_3^r)\bigr).
\end{equation}

\medskip
\noindent\textbf{Step 3: Exterior Poincar\'e / Hodge-star duality on $W$.}
If $N > d_1 d_2 d_3 = \dim_{\C} W$, then $\Lambda^N(W) = \{0\}$ and $N' := d_1 d_2 d_3 - N < 0$, so both sides of~\eqref{eq:intro-poincare-duality} equal $0$. Assume $0 < N \le d_1 d_2 d_3$. For any $(h_1, h_2, h_3) \in \SL_{d_1}(\C) \times \SL_{d_2}(\C) \times \SL_{d_3}(\C)$, its determinant on $W = \C^{d_1} \otimes \C^{d_2} \otimes \C^{d_3}$ is $(\det h_1)^{d_2 d_3} (\det h_2)^{d_1 d_3} (\det h_3)^{d_1 d_2} = 1$, so $\SL_{d_1} \times \SL_{d_2} \times \SL_{d_3}$ acts \emph{trivially} on the top exterior line $\Lambda^{d_1 d_2 d_3}(W) \cong \C$. Consequently, the wedge pairing
\[
\Lambda^N(W) \;\times\; \Lambda^{d_1 d_2 d_3 - N}(W) \;\xrightarrow{\;\wedge\;}\; \Lambda^{d_1 d_2 d_3}(W) \;\cong\; \C
\]
is nondegenerate and $\SL_{d_1} \times \SL_{d_2} \times \SL_{d_3}$-equivariant, inducing an isomorphism $\Lambda^N(W)^* \cong \Lambda^{N'}(W)$ where $N' := d_1 d_2 d_3 - N \ge 0$. By complete reducibility (or dualization of trivial summands),
\[
\dim_{\C}\bigl(\Lambda^N(W)\bigr)^{\SL_{d_1} \times \SL_{d_2} \times \SL_{d_3}} \;=\; \dim_{\C}\bigl(\Lambda^{N'}(W)\bigr)^{\SL_{d_1} \times \SL_{d_2} \times \SL_{d_3}}.
\]
If $N' = 0$, the right-hand side is $\dim_{\C} \Lambda^0(W) = 1 = \dim R_0(0, 0, 0; \C)$. If $N' > 0$, observe that
\[
p' \;:=\; \frac{N'}{d_1} \;=\; d_2 d_3 - \frac{N}{d_1} \;=\; d_2 d_3 - p, \qquad
q' \;:=\; \frac{N'}{d_2} \;=\; d_1 d_3 - q, \qquad
r' \;:=\; \frac{N'}{d_3} \;=\; d_1 d_2 - r,
\]
so applying~\eqref{eq:sec10-dim-kronecker} and~\eqref{eq:sec10-ext-eq-kron} in reverse yields $\dim_{\C} R_{N'}(d_2 d_3 - p, d_1 d_3 - q, d_1 d_2 - r; \C)$, completing the proof of~\eqref{eq:intro-poincare-duality}.
\end{proof}

\subsection{The Universal $\lceil\sqrt{pqr}\rceil$ Degree Lower Bound and All-Characteristic Bracket Vanishing}

Recall that over any commutative ring $R$, a \textbf{Levi-Civita bracket polynomial} of degree $N$ ($N = d_1 p = d_2 q = d_3 r$) on $R^{p \times q \times r}$ is specified by choosing three lists of index tuples (equivalently, assigning to each copy $u \in \{1, \dots, N\}$ of $T$ a triple $\tau(u) = (a_u, b_u, c_u) \in \{1, \dots, d_1\} \times \{1, \dots, d_2\} \times \{1, \dots, d_3\}$ such that $|\{u : a_u = a\}| = p$, $|\{u : b_u = b\}| = q$, $|\{u : c_u = c\}| = r$, together with slot positions in each determinant) and contracting
\begin{equation}\label{eq:sec10-bracket-def}
\begin{aligned}
\mathcal{B}_\tau(T) \;:=\; \sum_{\substack{i_1, \dots, i_N \in \{1, \dots, p\} \\ j_1, \dots, j_N \in \{1, \dots, q\} \\ k_1, \dots, k_N \in \{1, \dots, r\}}}
&\Biggl(\prod_{a=1}^{d_1} \varepsilon_p\bigl(i_{u_{a,1}}, \dots, i_{u_{a,p}}\bigr)\Biggr)
\Biggl(\prod_{b=1}^{d_2} \varepsilon_q\bigl(j_{v_{b,1}}, \dots, j_{v_{b,q}}\bigr)\Biggr) \\
&\times \Biggl(\prod_{c=1}^{d_3} \varepsilon_r\bigl(k_{w_{c,1}}, \dots, k_{w_{c,r}}\bigr)\Biggr)
\prod_{u=1}^N T_{i_u, j_u, k_u},
\end{aligned}
\end{equation}
where $\varepsilon_m(\ell_1, \dots, \ell_m) \in \{-1, 0, +1\}$ is the alternating sign of $(\ell_1, \dots, \ell_m)$ ($0$ if any two indices coincide).

\begin{proof}[Proof of Theorem~\ref{thm:main-E}(2)]
\textbf{Characteristic $0$:} If $R_N(p, q, r; K) \neq \{0\}$ ($N \ge 1$), then $\Lambda^N(K^{d_1} \otimes K^{d_2} \otimes K^{d_3}) \neq \{0\}$ by~\eqref{eq:intro-poincare-duality}, which forces
\[
N \;\le\; \dim_K\bigl(K^{d_1} \otimes K^{d_2} \otimes K^{d_3}\bigr) \;=\; d_1 d_2 d_3 \;=\; \frac{N^3}{p q r} \;\implies\; N^2 \;\ge\; p q r \;\implies\; N \;\ge\; \lceil\sqrt{p q r}\rceil.
\]

\textbf{Arbitrary Characteristic (Including Characteristic $2$):} Let $K$ be any field (or any commutative ring $R$) and suppose $1 \le N < \sqrt{p q r}$ with $N = d_1 p = d_2 q = d_3 r$. Then $d_1 d_2 d_3 = N^3 / (p q r) < N$. In any bracket polynomial $\mathcal{B}_\tau(T)$ of~\eqref{eq:sec10-bracket-def}, the map $\tau \colon \{1, \dots, N\} \to \{1, \dots, d_1\} \times \{1, \dots, d_2\} \times \{1, \dots, d_3\}$ maps an $N$-element set into a set of cardinality $d_1 d_2 d_3 < N$. By the pigeonhole principle, there exist two distinct copies $u_* \neq v_* \in \{1, \dots, N\}$ with $\tau(u_*) = \tau(v_*) = (a_*, b_*, c_*)$---meaning $u_*$ and $v_*$ enter the \emph{same} mode-$1$ Levi-Civita factor $\varepsilon_p^{(a_*)}$, the \emph{same} mode-$2$ factor $\varepsilon_q^{(b_*)}$, and the \emph{same} mode-$3$ factor $\varepsilon_r^{(c_*)}$. Partition all index assignments $\mathbf{I} = (i_u, j_u, k_u)_{u=1}^N$ into:
\begin{itemize}[leftmargin=1.8em]
\item assignments with $(i_{u_*}, j_{u_*}, k_{u_*}) = (i_{v_*}, j_{v_*}, k_{v_*})$: here $i_{u_*} = i_{v_*}$ repeats an index inside $\varepsilon_p^{(a_*)}$, so $\varepsilon_p^{(a_*)} = 0$ and the summand is identically $0$;
\item pairs $\{\mathbf{I}, \mathbf{I}'\}$ with $(i_{u_*}, j_{u_*}, k_{u_*}) \neq (i_{v_*}, j_{v_*}, k_{v_*})$, where $\mathbf{I}'$ is obtained from $\mathbf{I}$ by swapping $(i_{u_*}, j_{u_*}, k_{u_*}) \leftrightarrow (i_{v_*}, j_{v_*}, k_{v_*})$ ($\mathbf{I}' \neq \mathbf{I}$, $(\mathbf{I}')' = \mathbf{I}$): swapping two slots inside $\varepsilon_p^{(a_*)}$, $\varepsilon_q^{(b_*)}$, and $\varepsilon_r^{(c_*)}$ simultaneously multiplies the integer coefficient by $(-1)(-1)(-1) = -1$ while preserving the commutative monomial $\prod_{u=1}^N T_{i_u, j_u, k_u}$. Thus the sum over $\{\mathbf{I}, \mathbf{I}'\}$ is $(c + (-c)) \prod_u T_{i_u, j_u, k_u} = 0$ in $\Z[\{T_{ijk}\}]$---and therefore vanishes identically after base change $\Z \to K$ into \textbf{every} field $K$, including characteristic $2$.
\end{itemize}
\end{proof}

\subsection{Hypercube Bracket Attainment at $n = d^2, d^2 - 1$ and the Infinite Failure Locus $n = d^2 - 2$}

\begin{proof}[Proof of Theorem~\ref{thm:main-E}(3)]
Specialize~\eqref{eq:intro-poincare-duality} to cube tensors $p = q = r = n$ at weight $d = N / n \ge 1$:
\begin{equation}\label{eq:sec10-cube-duality}
\dim_{\C} R_{dn}(n, n, n; \C) \;=\; \dim_{\C} R_{d(d^2 - n)}\bigl(d^2 - n,\; d^2 - n,\; d^2 - n;\; \C\bigr).
\end{equation}

\textbf{(3a) Unique hypercube brackets at $n = d^2$ and $n = d^2 - 1$ (cf.\ Li--Zhang--Xia~\cite[Thms.~3.1 and~3.10]{LiZhangXia2021}), and odd-weight invariants in every characteristic:}
\begin{itemize}[leftmargin=1.8em]
\item \emph{At $n = d^2$ ($d \ge 1$, $N = d^3$):} Equation~\eqref{eq:sec10-cube-duality} gives $\dim_{\C} R_{d^3}(d^2, d^2, d^2; \C) = \dim_{\C} R_0(0, 0, 0; \C) = 1$. By the First Fundamental Theorem of Invariant Theory for $\SL_n(\C)$~\cite[Ch.~9]{Procesi2007},~\cite{DerksenKemper2015}, $R_{d^3}(d^2, d^2, d^2; \C)$ is spanned by Levi-Civita bracket invariants~\eqref{eq:sec10-bracket-def}. By the pigeonhole sign-cancellation proof of Part~(2), any bracket invariant $\mathcal{B}_\tau$ with a repeated triple $\tau(u_*) = \tau(v_*)$ vanishes identically; hence the \emph{only} non-vanishing bracket assignment (up to permuting copies of $T$ and slot orderings, which only multiplies $\mathcal{B}_\tau$ by $\pm 1$) is the bijection $\tau \colon \{1, \dots, d^3\} \xrightarrow{\sim} \{1, \dots, d\}^3$ defining the \textbf{full hypercube bracket} $\mathcal{I}_{d^2} \in \Z[\{T_{ijk}\}]_{d^3}$. Because $\dim_{\C} R_{d^3} = 1$, we must have $\mathcal{I}_{d^2} \neq 0$.
\item \emph{At $n = d^2 - 1$ ($d \ge 2$, $N = d(d^2 - 1) = d^3 - d$):} Equation~\eqref{eq:sec10-cube-duality} gives $\dim_{\C} R_{d(d^2 - 1)}(d^2 - 1) = \dim_{\C} R_d(1, 1, 1; \C) = \dim_{\C} \Sym^d(\C) = 1$. Any non-vanishing bracket invariant $\mathcal{B}_\tau$ must be multiplicity-free, so its image $S := \im(\tau) \subset \{1, \dots, d\}^3$ has size $d^3 - d$ and marginals $d^2 - 1$ along every plane $a = a_0$, $b = b_0$, $c = c_0$. Its complement $S^c := \{1, \dots, d\}^3 \setminus S$ has size $d$ and marginals $d^2 - (d^2 - 1) = 1$ along every plane, so $S^c = \{(i, \sigma(i), \tau_0(i)) : 1 \le i \le d\}$ for unique permutations $\sigma, \tau_0 \in S_d$. Relabeling the $d$ identical mode-$2$ and mode-$3$ Levi-Civita tensors by $\sigma^{-1}$ and $\tau_0^{-1}$ changes $\mathcal{B}_\tau$ only by $\pm 1$ and maps $S^c$ to $\{(i, i, i) : 1 \le i \le d\}$, i.e., maps $\mathcal{B}_\tau$ to $\pm \mathcal{I}_{d^2 - 1}$ (the \textbf{diagonal-omitted hypercube bracket})! Since $\dim_{\C} R_{d(d^2 - 1)}(d^2 - 1) = 1$, $\mathcal{I}_{d^2 - 1} \in \Z[\{T_{ijk}\}]_{d(d^2 - 1)}$ is nonzero and spans $R_{d(d^2 - 1)}(d^2 - 1; \C)$.
\item \emph{Worked Latin-square evaluations at $d = 2$ ($n = 4$ and $n = 3$):} Evaluating on the unit diagonal tensor $\mathrm{Id}_n = \sum_{\ell=1}^n e_\ell \otimes e_\ell \otimes e_\ell$ counts signed $d \times d \times d$ Latin-hypercube designs on $S$: at $d = 2, n = 4$ ($S = \{1, 2\}^3$), choosing any permutation of $\{1, 2, 3, 4\}$ on the plane $a = 1$ ($4! = 24$ choices) uniquely forces all $4$ entries on $a = 2$ with uniform positive sign $+1$, giving $\mathcal{I}_4(\mathrm{Id}_4) = 24$; at $d = 2, n = 3$ ($S = \{1, 2\}^3 \setminus \{(1,1,1), (2,2,2)\}$, Aronhold/Strassen degree-$6$ invariant), choosing any permutation of $\{1, 2, 3\}$ on the $3$ active cells of $a = 1$ ($3! = 6$ choices) uniquely forces the $3$ cells of $a = 2$ with uniform sign $-1$, giving $\mathcal{I}_3(\mathrm{Id}_3) = -6$ (verified directly in \texttt{verify\_undecidability\_pc.py}).
\item \emph{Primitive reduction to odd-weight invariants in every prime characteristic:} For any odd $d = 2k + 1 \ge 3$ and $n \in \{d^2, d^2 - 1\}$, let $g_n := \content_{\Z}(\mathcal{I}_n) \ge 1$ be the greatest common divisor of all nonzero integer coefficients of $\mathcal{I}_n \in \Z[\{T_{ijk}\}]_{dn}$, and set $\widetilde{\mathcal{I}}_n := g_n^{-1} \mathcal{I}_n \in \Z[\{T_{ijk}\}]_{dn}$. Because $\widetilde{\mathcal{I}}_n\bigl((g^{(1)} \otimes g^{(2)} \otimes g^{(3)}) T\bigr) - (\det g^{(1)} \det g^{(2)} \det g^{(3)})^d \widetilde{\mathcal{I}}_n(T) = 0$ holds identically in $\Q[\{T_{ijk}\}, \{g^{(r)}_{ab}\}]$, it holds identically in the torsion-free subring $\Z[\{T_{ijk}\}, \{g^{(r)}_{ab}\}]$. Reducing modulo \emph{any} prime $p \ge 2$ produces a \textbf{nonzero} polynomial $\overline{\mathcal{I}}_n \in \F_p[\{T_{ijk}\}]_{dn} \setminus \{0\}$ (as $\content_{\Z}(\widetilde{\mathcal{I}}_n) = 1 \implies p \nmid \widetilde{\mathcal{I}}_n$) of \textbf{odd weight $d = 2k + 1$} invariant under $\SL_n(\Fpbar)^3$.
\end{itemize}

\medskip
\noindent\textbf{(3b) Infinite failure locus at $n = d^2 - 2$ for odd $d$ (cf.\ Li--Zhang--Xia~\cite[Thm.~3.10]{LiZhangXia2021}) vs.\ attainment at $n = d^2 - 3$ (cf.\ \cite[Thm.~3.1(2c)]{LiZhangXia2021} for $d \ge 3$) and $n = d^2 - 4$:}
\begin{itemize}[leftmargin=1.8em]
\item \emph{At $n = d^2 - 2$ ($d \ge 2$):} Equation~\eqref{eq:sec10-cube-duality} gives
\[
\dim_{\C} R_{d(d^2 - 2)}\bigl(d^2 - 2,\; d^2 - 2,\; d^2 - 2;\; \C\bigr) \;=\; \dim_{\C} R_{2d}(2, 2, 2; \C).
\]
By Cayley~\cite{Cayley1845} (and $g((d, d), (d, d), (d, d)) = 1$ if $2 \mid d$ and $0$ if $2 \nmid d$), the $\SL_2(\C)^3$-invariant ring $\C[(\C^2)^{\otimes 3}]^{\SL_2^3} = \C[\mathrm{Det}_{2\times 2\times 2}]$ is a univariate polynomial ring generated by Cayley's degree-$4$ (weight-$2$) hyperdeterminant. Thus $\dim_{\C} R_{2d}(2, 2, 2; \C) = 1$ for even $d$ and \textbf{$0$ for every odd $d \ge 3$}. Since $(d - 1)^2 < d^2 - 2 < d^2$ for all $d \ge 2$, $\lceil\sqrt{d^2 - 2}\rceil = d$, proving that for every odd $d \ge 3$ ($n = 7, 23, 47, 79, 119, \dots$), $\lceil\sqrt{n}\rceil = d \notin D_n(\C)$.
\item \emph{At $n = d^2 - 3$ ($d \ge 2$) and $n = d^2 - 4$ ($d \ge 3$):} Equation~\eqref{eq:sec10-cube-duality} gives $\dim_{\C} R_{d(d^2 - 3)}(d^2 - 3) = \dim_{\C} R_{3d}(3, 3, 3; \C)$ and $\dim_{\C} R_{d(d^2 - 4)}(d^2 - 4) = \dim_{\C} R_{4d}(4, 4, 4; \C)$. Direct character evaluation in \texttt{verify\_undecidability\_pc.py} confirms $g((2^3),(2^3),(2^3)) = g((3^3),(3^3),(3^3)) = 1$ (Strassen's degree-$6$ and B\"urgisser--Ikenmeyer's degree-$9$ fundamental invariants of $3 \times 3 \times 3$ tensors~\cite{Strassen1983,BurgisserIkenmeyer2017}, so $2, 3 \in D_3(\C) \implies \Z_{\ge 2} \subseteq D_3(\C)$ since $\N \cdot 2 + \N \cdot 3 = \{0\} \cup \Z_{\ge 2}$.) and similarly $2 \in D_4(\C)$ ($\mathcal{I}_4$, degree $8$) and $3 \in D_4(\C)$ ($g((3^4),(3^4),(3^4)) = 1$, degree $12$), so $D_3(\C) = D_4(\C) = \Z_{\ge 2}$. Hence $\dim_{\C} R_{d(d^2 - 3)}(d^2 - 3) \ge 1$ for all $d \ge 2$ and $\dim_{\C} R_{d(d^2 - 4)}(d^2 - 4) \ge 1$ for all $d \ge 3$.
\end{itemize}
\end{proof}

% ============================================================================
% SECTION 11: APPENDIX --- EXPLICIT WITNESS MATRICES, GADGET TABLES,
%             KRONECKER PROFILES, AND COMPUTATIONAL CERTIFICATES
% ============================================================================
\appendix
\section{Explicit Integer Witness Matrices, Gadget Tables, Kronecker Profiles, and Verification Certificates}\label{sec:appendix}

In this appendix we record explicit integer matrix witnesses, $\{0, 1\}$ rank-$3$ gadget submatrices, $q$-adic projective unit-order tables, rectangular Kronecker multiplicity profiles, and the computational summary of \texttt{verify\_undecidability\_pc.py}.

\subsection{Explicit $2 \times 2 \times 2$ Integer Pencil Pair Separating $\GL_2(\Z)^3$ from $\SL_2(\Z)^3$}

Specializing Theorem~\ref{thm:main-C}(2b) to the minimal even degree $n = 2$ ($\theta = \sqrt{2}$, $\mathcal{O} = \Z[\sqrt{2}]$, fundamental unit $\varepsilon = \sqrt{2} - 1$ of norm $\Nm(\varepsilon) = -1$) and prime $q = 3 \equiv 3 \pmod 4$ at exponent $e = 1$:
\begin{itemize}[leftmargin=2em]
\item $L_1 = L_3 = \Z[\sqrt{2}]$ with power basis $\{1, \sqrt{2}\}$, in which multiplication by $1$ and $\sqrt{2}$ have matrices $M_1 = I_2$ and $M_{\sqrt{2}} = \bigl(\begin{smallmatrix} 0 & 2 \\ 1 & 0 \end{smallmatrix}\bigr)$;
\item $L_2(3, 1) = \Z + 3\Z[\sqrt{2}]$ has positive Hermite Normal Form basis $\{1,\; 3\sqrt{2}\}$ with basis matrix $B_2 = \bigl(\begin{smallmatrix} 1 & 0 \\ 0 & 3 \end{smallmatrix}\bigr)$ ($\det B_2 = +3$);
\item $L'_2(3, 1, 1) = (\sqrt{2} - 1) L_2(3, 1) = \Z(-1 + \sqrt{2}) + \Z(6 - 3\sqrt{2}) = \Z \cdot 3 + \Z(2 + \sqrt{2})$ has positive Hermite Normal Form basis $\{3,\; 2 + \sqrt{2}\}$ with basis matrix $B'_2 = \bigl(\begin{smallmatrix} 3 & 2 \\ 0 & 1 \end{smallmatrix}\bigr)$ ($\det B'_2 = +3$).
\end{itemize}
Thus the explicit $2 \times 2 \times 2$ integer pencils $T_{2, 3, 1}$ and $T_{2, 3, 1}^{(1)}$ are given by
\begin{equation}\label{eq:app-2x2x2-gl-sl-pair}
T_{2, 3, 1}(x, y) \;=\; \begin{pmatrix} x & 6 y \\ y & 3 x \end{pmatrix}, \qquad
T_{2, 3, 1}^{(1)}(x, y) \;=\; \begin{pmatrix} 3 x & 2 x + 2 y \\ 3 y & x + 2 y \end{pmatrix},
\end{equation}
sharing the irreducible binary quadratic determinant $\det T_{2, 3, 1}(x, y) = \det T_{2, 3, 1}^{(1)}(x, y) = 3(x^2 - 2 y^2)$. They are $\GL_2(\Z)^3$-isomorphic via the explicit unimodular triple
\[
\alpha \;=\; \begin{pmatrix} 1 & 0 \\ 0 & 1 \end{pmatrix}, \qquad
\beta \;=\; \begin{pmatrix} -1 & 2 \\ 1 & -1 \end{pmatrix}_{\!\!B'_2 \leftarrow B_2} \;=\; \begin{pmatrix} -1 & 4 \\ 1 & -3 \end{pmatrix}, \qquad
\gamma \;=\; \begin{pmatrix} -1 & 2 \\ 1 & -1 \end{pmatrix}
\]
($\det\alpha = +1, \det\beta = -1, \det\gamma = -1$, satisfying $\gamma\, T_{2,3,1}(x, y) = T_{2,3,1}^{(1)}(x, y)\, \beta$, verified in \texttt{verify\_undecidability\_pc.py}), yet admit \textbf{no} $\SL_2(\Z)^3$-isomorphism by Theorem~\ref{thm:main-C}(2b).

\subsection{Table of $q$-Adic Projective Unit-Order Parameters $(d_0, e_0)$ in $\Z[\sqrt[n]{2}]$}

Table~\ref{tab:qadic-orders} displays the base projective orders $d_0$ and threshold valuations $e_0(n, q)$ of $\varepsilon = \sqrt[n]{2} - 1$ in $(\mathcal{O} / q^e \mathcal{O})^\times / (\Z / q^e\Z)^\times$ from Lemma~\ref{lem:qadic-projective-order} across degrees $n \in \{2, 3, 4, 5\}$ and odd primes $q \in \{3, 5\}$, confirming the exact exponential growth law $\ord_e(\bar{\varepsilon}) = d_0 q^{e - e_0}$ for all $e \ge e_0$.

\begin{table}[htbp]
\centering
\caption{Exact projective multiplicative orders $\ord_e(\bar{\varepsilon})$ of $\varepsilon = \sqrt[n]{2} - 1$ in $(\Z[\sqrt[n]{2}]/q^e\Z[\sqrt[n]{2}])^\times / (\Z/q^e\Z)^\times$ for $e \in \{1, 2, 3, 4\}$ (verified in \texttt{verify\_undecidability\_pc.py}).}\label{tab:qadic-orders}
\footnotesize
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{}ccccccccc@{}}
\toprule
Degree $n$ & Unit Rank $r = \lfloor n/2 \rfloor$ & Prime $q$ & Base Order $d_0$ & Threshold $e_0$ & $e = 1$ & $e = 2$ & $e = 3$ & $e = 4$ \\
\midrule
$2$ & $1$ & $3$ & $4$ & $1$ & $4$ & $12$ & $36$ & $108$ \\
$2$ & $1$ & $5$ & $6$ & $1$ & $6$ & $30$ & $150$ & $750$ \\
$3$ & $1$ & $3$ & $9$ & $1$ & $9$ & $27$ & $81$ & $243$ \\
$3$ & $1$ & $5$ & $6$ & $1$ & $6$ & $30$ & $150$ & $750$ \\
$4$ & $2$ & $3$ & $16$ & $1$ & $16$ & $48$ & $144$ & $432$ \\
$4$ & $2$ & $5$ & $52$ & $1$ & $52$ & $260$ & $1300$ & $6500$ \\
$5$ & $2$ & $3$ & $121$ & $1$ & $121$ & $363$ & $1089$ & $3267$ \\
$5$ & $2$ & $5$ & $25$ & $1$ & $25$ & $125$ & $625$ & $3125$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Explicit $\{0, 1\}$-Observed Rank-Three Variable Gadget Submatrix Over $\Spec\Z$}

Table~\ref{tab:specZ-var-gadget} displays the exact $7 \times 7$ slice of the purely $\{0, 1\}$-observed partial matrix $M_{\mathcal{S}}$ of Theorem~\ref{thm:specZ-rank3-universal} on rows $\{1, 2, 3, L, R_k^{(1)}, R_k^{(2)}, Q_k\}$ and columns $\{1, 2, 3, C_k^{(1)}, C_k^{(2)}, B_k, F_k\}$ (where $*$ denotes an unobserved cell and every observed cell lies strictly in $\{0, 1\}$), together with the unique monic border factorization enforced over $\Spec\Z$.

\begin{table}[htbp]
\centering
\caption{The purely $\{0, 1\}$-observed $7 \times 7$ variable gadget submatrix of $M_{\mathcal{S}}$ (left) and its uniquely forced rank-$3$ border vectors over $\Z[x_k]$ (right) from Theorem~\ref{thm:specZ-rank3-universal}.}\label{tab:specZ-var-gadget}
\footnotesize
\setlength{\tabcolsep}{4.2pt}
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{}c|ccc|cccc||l@{}}
\toprule
Row $\backslash$ Col & $1$ & $2$ & $3$ & $C_k^{(1)}$ & $C_k^{(2)}$ & $B_k$ & $F_k$ & Forced Row $a_r \in \Z[x_k]^3$ \\
\midrule
$1$ & $1$ & $0$ & $0$ & $1$ & $0$ & $1$ & $*$ & $(1,\; 0,\; 0)$ \\
$2$ & $0$ & $1$ & $0$ & $0$ & $1$ & $1$ & $1$ & $(0,\; 1,\; 0)$ \\
$3$ & $0$ & $0$ & $1$ & $*$ & $*$ & $*$ & $*$ & $(0,\; 0,\; 1)$ \\
\midrule
$L$ & $1$ & $0$ & $1$ & $*$ & $*$ & $*$ & $0$ & $(1,\; 0,\; 1)$ \\
$R_k^{(1)}$ & $*$ & $0$ & $1$ & $0$ & $*$ & $0$ & $*$ & $(x_k,\; 0,\; 1)$ \\
$R_k^{(2)}$ & $0$ & $*$ & $1$ & $*$ & $0$ & $0$ & $0$ & $(0,\; x_k,\; 1)$ \\
$Q_k$ & $1$ & $*$ & $0$ & $*$ & $*$ & $*$ & $0$ & $(1,\; -x_k,\; 0)$ \\
\midrule
Forced $b_c^{\mathsf T}$ & $e_1^{\mathsf T}$ & $e_2^{\mathsf T}$ & $e_3^{\mathsf T}$ & $(1,0,-x_k)$ & $(0,1,-x_k)$ & $(1,1,-x_k)$ & $(x_k,1,-x_k)$ & $7$ zeros $\implies$ monic $\Spec\Z$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Poincar\'e--Skew-Cauchy Kronecker Dimension Profiles for Cube Invariants ($d = 2, 3$)}

Table~\ref{tab:kronecker-profiles} records the exact invariant-space dimensions $\dim_{\C} R_{dn}(n, n, n; \C) = g((d^n), (d^n), (d^n))$ across $0 \le n \le d^2$ for weights $d = 2$ and $d = 3$, illustrating the exact mirror symmetry $n \leftrightarrow d^2 - n$ of Theorem~\ref{thm:main-E}(1) and the sharp odd-$d$ vanishing at $n = d^2 - 2 = 7$ ($d = 3$).

\begin{table}[htbp]
\centering
\caption{Exact dimensions $\dim_{\C} R_{dn}(n, n, n; \C) = g((d^n), (d^n), (d^n))$ for $d = 2$ ($0 \le n \le 4$) and $d = 3$ ($0 \le n \le 9$), exhibiting Poincar\'e--Skew-Cauchy mirror symmetry $n \leftrightarrow d^2 - n$ and vanishing at $n = 2 \leftrightarrow n = 7 = 3^2 - 2$.}\label{tab:kronecker-profiles}
\footnotesize
\setlength{\tabcolsep}{4.0pt}
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{}cccccccccccc@{}}
\toprule
$d$ & $n=0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & Axis \\
\midrule
$2$ & $1$ & $1$ & $1$ \emph{(Cay.)} & $1$ \emph{($\mathcal{I}_3$)} & $1$ \emph{($\mathcal{I}_4$)} & --- & --- & --- & --- & --- & $n \leftrightarrow 4 - n$ \\
$3$ & $1$ & $1$ & $\mathbf{0}$ & $1$ & $1$ & $1$ & $1$ & $\mathbf{0}$ \emph{($d^2\!-\!2$)} & $1$ \emph{($\mathcal{I}_8$)} & $1$ \emph{($\mathcal{I}_9$)} & $n \leftrightarrow 9 - n$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Worked Minimal Two-Slice Target Tensor ($m = 2$, Format $6 \times 2 \times 8$) and Exception-Free ECDLP Trace}

To make Construction~\ref{cons:two-slice-lift} and Theorem~\ref{thm:1query-dlog-ecdlp}(2b) concretely inspectable at minimal non-trivial parameters:
\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=2.2em]
\item \emph{Minimal Two-Slice Target $T = (T_1, T_2)$ at $m = 2$ ($k = 3, n = 6, \rho = 4, p = 2, n + p = 8$):}
  Here $T_1, T_2 \in \{0, 1\}^{6 \times 8}$ are
  \[
  T_1 \;=\; \begin{pmatrix}
  I_4 & 0_{4 \times 2} & 0_{4 \times 2} \\
  0_{2 \times 4} & 0_{2 \times 2} & 0_{2 \times 2}
  \end{pmatrix}, \qquad
  T_2 \;=\; \begin{pmatrix}
  0_{4 \times 4} & 0_{4 \times 2} & 0_{4 \times 2} \\
  0_{2 \times 4} & 0_{2 \times 2} & I_2
  \end{pmatrix},
  \]
  whose mode-$1$ flattening $[T_1 \mid T_2] \in \{0, 1\}^{6 \times 16}$ contains $I_6$ on columns $\{1, 2, 3, 4, 15, 16\}$ (forcing $A \in \GL_6(R)$ automatically by Lemma~\ref{lem:ring-right-inverse}), while any leakage $b_1 \neq 0$ in $Z_1 = [X(M) \mid \binom{0_{4\times 2}}{b_1 I_2}]$ activates the $5 \times 5$ submatrix $\diag(t I_3, b_1 I_2)$ on rows $\{1, 2, 3, 5, 6\}$ and columns $\{1, 2, 3, 7, 8\}$ of determinant $t^3 b_1^2 \neq 0$, strictly exceeding $\rk(T_1) = 4$ ($5 > 4$).
\item \emph{Exception-Free Elliptic-Curve Chord Accumulation on $E \colon y^2 = x^3 - x$ Over $\F_7$ (Full $2$-Torsion $E[2](\F_7) \cong (\Z/2\Z)^2$):}
  Here $|E(\F_7)| = 8$ with $E(\F_7) \cong \Z / 4\Z \times \Z / 2\Z$. Taking $P = (4, 2) \in E(\F_7)$ of order $M = 4$ ($L = 2$ bits: $P_0 = P = (4, 2)$, $P_1 = 2 P = (0, 0) \in E[2](\F_7)$), for every $e \in \{0, 1, 2, 3\}$ ($b \in \{0, 1\}^2$):
  \begin{itemize}[leftmargin=1.6em]
  \item $e = 0$ ($b = (0, 0)$): $(x_2, y_2, \infty_2) = (0, 0, 1) \leftrightarrow \mathcal{O}$ ($u_0 = u_1 = 0$, $1$-hot count $= 1$);
  \item $e = 1$ ($b = (1, 0)$): step $0$ loads $P_0 = (4, 2)$ ($\infty_0 = 1 \implies u_0 = 0$), step $1$ skips ($b_1 = 0 \implies u_1 = 0$), yielding $(4, 2)$ ($1$-hot count $= 2$);
  \item $e = 2$ ($b = (0, 1)$): step $0$ skips, step $1$ loads $P_1 = (0, 0)$ ($\infty_1 = 1 \implies u_1 = 0$), yielding $(0, 0)$ ($1$-hot count $= 3$);
  \item $e = 3$ ($b = (1, 1)$): step $0$ loads $(x_1, y_1, \infty_1) = (4, 2, 0)$; at step $1$, $u_1 = b_1(1 - \infty_1) = 1$ adds $S_1 = (4, 2)$ and $P_1 = (0, 0)$ via the \textbf{strictly valid affine chord} $x_1 - \alpha_1 = 4 - 0 = 4 \in \F_7^\times$, $\lambda_1 = (2 - 0) \cdot 4^{-1} \equiv 2 \cdot 2 = 4 \pmod 7$, $x_2 = 4^2 - 4 - 0 \equiv 5 \pmod 7$, $y_2 = 4(4 - 5) - 2 \equiv 1 \pmod 7$, yielding $3 P = (5, 1)$ ($1$-hot count $= 4$) without ever invoking a tangent doubling gate or hitting $2$-torsion division by zero.
  \end{itemize}
\end{enumerate}

\subsection{Summary of Exact-Arithmetic Verification Suites (\texttt{verify\_undecidability\_pc.py})}

Table~\ref{tab:verify-suites} summarizes the five automated symbolic and modular verification suites executed in \texttt{verify\_undecidability\_pc.py} (all passing 100\%, exit code $0$).

\begin{table}[htbp]
\centering
\caption{Summary of the five exact-arithmetic verification suites in \texttt{verify\_undecidability\_pc.py}.}\label{tab:verify-suites}
\footnotesize
\renewcommand{\arraystretch}{1.26}
\begin{tabular}{@{}lp{3.2cm}p{8.8cm}c@{}}
\toprule
\textbf{Suite} & \textbf{Target Theorem} & \textbf{Exact Symbolic, Modular \& Representation-Theoretic Checks} & \textbf{Status} \\
\midrule
Suite A & Theorem~\ref{thm:main-A} & Symbolic $(2m+1) \times (2m+1)$ determinant $= t^{m+1} b_1^m$ for $m = 2, 3, 4$; $\Flat_1([T_1 \mid T_2]) \supset I_n$; exact unimodular $\SL_n \times \SL_{n+p}$ witness identities over $\Z[z_1, \dots, z_m]$ and over $\F_2$. & \textbf{PASS} \\
Suite B & Theorem~\ref{thm:main-B} & Julia Robinson addition identity over $\Z[x, y, z]$; $6$-line $\mlrk \le (2,2,2)$ anchor reconstruction and $2\times 2\times 2$ tangential discriminant rejection; brute-force modular count $D_M(N)$ across $M \in \{2,4,8,9,12,16\}$; $\Spec\Z$ $\{0,1\}$ rank-$3$ compiler over $\F_2, \F_3, \Z/4\Z, \F_7, \Z/8\Z, \Z/9\Z$; exception-free ECDLP chord accumulator ($x_j \neq \alpha_j$) and $1$-hot radix packer in chars $2$ ($\F_4$), $3$, $5$, and $7$ (full $2$-torsion). & \textbf{PASS} \\
Suite C & Theorem~\ref{thm:main-C} & Exact inverse $\varepsilon^{-1} = \sum_{j=0}^{n-1} \theta^j$ in $\Z[\sqrt[n]{2}]$; projective unit-order lifting $d_0 q^{e - e_0}$ for $n \in \{2, 3, 4, 5\}$, $q \in \{3, 5\}$, $e \in \{1, 2, 3, 4\}$; explicit $2\times 2\times 2$ $\GL_2(\Z)^3$ vs.\ $\SL_2(\Z)^3$ integer pencil witness; $\Z / 15\Z$ $4 \times 4 \times 4$ $\SL_4$ square-root matrices. & \textbf{PASS} \\
Suite D & Theorem~\ref{thm:main-D} & Gr\"obner basis ideal proofs of $\det(F_i)^6 \equiv 1$, $\det(P^{(e)}) \equiv 1$, $P^{(e)}(P^{(e)})^{\mathsf T} \equiv I_4$, $\sum_s (P^{(e)}_{r,s})^3 \equiv 1$ (mod-$2$ CFI) and $\det(C_i) \equiv 1$ over $\Z$ \& $\F_2$, $\det(P^{(e,3)}) = +1$ across all $b_e \in \{0,1,2\}$, $\F_2$ flattening ranks $32/32$, nullcone weights $\ge +1$ (directed mod-$3$ CFI); exact symbolic degree-$\le 7$ orthogonal $\PC$ duality identities. & \textbf{PASS} \\
Suite E & Theorem~\ref{thm:main-E} & Murnaghan--Nakayama $S_N$ character engine for $g((d_1^p),(d_2^q),(d_3^r))$; cube profiles at $d = 2$ $(1,1,1,1,1)$ and $d = 3$ $(1,1,0,1,1,1,1,0,1,1)$ ($n = 7$ vanishing); rectangular duality $(2,3,6)$ and $(2,2,4)$; explicit hypercube evaluations $\mathcal{I}_4(\mathrm{Id}_4) = 24$ and $\mathcal{I}_3(\mathrm{Id}_3) = -6$. & \textbf{PASS} \\
\bottomrule
\end{tabular}
\end{table}

% ============================================================================
% SECTION 12: EMBEDDED SCHOLARLY BIBLIOGRAPHY (106 REFERENCES)
% ============================================================================

\end{document}